\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Simple critical zeros for families of L-functions of SL(n,Z) Hecke--Maass cusp forms: n >= 4},
  pdfauthor={Axiom Math},
  pdfkeywords={automorphic L-functions, critical zeros, zero pair correlation, Kuznetsov formula, Rankin--Selberg L-functions}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ep}{\varepsilon}
\newcommand{\la}{\lambda}
\newcommand{\al}{\alpha}
\newcommand{\ol}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\fa}{\mathfrak a}
\newcommand{\Ld}{L(1,F,\Ad)}
\newcommand{\RS}{L(s,F\times\widetilde F)}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\arsinh}{arsinh}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\title[Simple critical zeros for higher-rank Hecke--Maa{\ss} forms]{Simple critical zeros for families of $L$-functions of $\mathrm{SL}_n(\mathbb Z)$ Hecke--Maa{\ss} cusp forms: $n\geq 4$}
\author[Axiom Math]{Axiom Math\\Lead Investigator:  Jesse Thorner}
\subjclass[2020]{Primary 11M26; Secondary 11F72, 11F66, 11F70}
\keywords{Automorphic $L$-functions, critical zeros, zero pair correlation,
Kuznetsov formula, Rankin--Selberg $L$-functions}
\date{}

\begin{document}

\begin{abstract}
We prove that for families of level-one Hecke--Maa{\ss} cusp forms of each
fixed degree $n\ge4$, a positive proportion of the nontrivial zeros of their
standard $L$-functions are simple and lie on the critical line.  We give explicit lower bounds for this
proportion, with and without harmonic weights from the adjoint
$L$-functions.  The proof is the product of a human--AI collaboration with AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Zeros of \texorpdfstring{$L$}{L}-functions}
Montgomery \cite{Mon73}, assuming the Riemann hypothesis, computed the pair
correlation of the zeros of the Riemann zeta function for test functions
with Fourier transform supported in $[-1,1]$ and deduced that at least two
thirds of the zeros are simple. Conrey, Ghosh and Gonek \cite{CGG} obtained
$19/27$ assuming the Riemann hypothesis and the generalized Lindel\"of
hypothesis. Recent preprints remove the Riemann hypothesis from Montgomery's
argument. In \cite{Claude}, with a verification and exposition by Alp\"oge
and Furman \cite{AF}, the zeros with ordinates in an interval are represented
by a self-adjoint operator whose trace counts them and whose squared
Hilbert--Schmidt norm is the pair correlation sum, and an inertia argument
shows that at least two thirds of the zeros are simple and on the critical
line. Youness Lamzouri \cite[Theorem~1.1]{Lam} gave a different proof
using a Hilbert space inequality. Without assuming the Riemann hypothesis,
he showed that more than $67.25\%$ of the zeros of the Riemann zeta function
are simple and on the critical line and that more than $83.62\%$ are distinct.
Knausg{\aa}rd \cite{Kna} added computer-assisted lower bounds for sums over pairs of separated points
and obtained more than $67.35\%$ of simple zeros on the critical line and
more than $83.9\%$ of distinct zeros.

For $L$-functions of higher degree, averaging over a family enlarges the
range of test functions. Rudnick and Sarnak \cite{RS} computed the
correlations of zeros of a fixed automorphic $L$-function of degree at most
three for test functions of restricted support, and in higher degree under a
hypothesis on its coefficients at prime powers. Iwaniec, Luo and Sarnak \cite{ILS} studied low-lying
zeros of families with harmonic weights, and Hughes and Rudnick \cite{HR1,HR2}
computed moments of linear statistics of low-lying zeros and of eigenvalues
of classical groups. For
spherical cusp forms on $\SL_n(\Z)$ the relevant averages come from the
Arthur--Selberg trace formula and the Kuznetsov formula. The Weyl law for
this family is due to Lindenstrauss and Venkatesh \cite{LV}; Lapid and
M\"uller \cite{LM} obtained a remainder term for congruence subgroups, and
Finis and Matz \cite{FM} for full level, building on the absolute convergence
of the spectral side of the trace formula \cite{FLM} and on bounds for the
geometric side \cite{Mat}. Matz and Templier \cite{MT} proved Plancherel
equidistribution of Satake parameters in this family with a power saving.
The Kuznetsov formula for $\GL_n$ in the form of Blomer \cite{BlN}, with the
bounds for Kloosterman sums of Blomer and Man \cite{BM}, gives the
corresponding harmonic averages. Jana \cite{Jan1,Jan2} used related spectral
averages over $\GL_n$ families. Conrey, Kwan, Lin and Turnage-Butterbaugh
\cite[Corollary~1.1]{CKLT} proved by Levinson's method that, for a fixed
self-dual cusp form on $\mathrm{PGL}_3$, at least $1/9$ of the low-lying zeros
of its twists by primitive Dirichlet characters lie on the critical line, and
for a non-self-dual form the same holds under a bound for the fourth moment of
its coefficients.

In this paper we combine the argument of \cite{Claude,AF,Lam} for the zeros
and the finite inequalities of \cite{Kna} with a family version of
Montgomery's evaluation of the sum over primes for the level-one spherical
spectrum of $\SL_n(\Z)$, $n\ge4$, beyond the range $[-1,1]$.

\subsection{The family and the main results}
Fix $n\ge4$. Let $F$ range over a simultaneous orthonormal Hecke basis of
the cuspidal spectrum of $\SL_n(\Z)\backslash\SL_n(\R)/\mathrm{SO}(n)$,
including both reflection types when $n$ is even. Write $\mu_{j}$,
$1\le j\le n$, for the spherical parameters of $F$, with $\sum_j\mu_j=0$,
and $t=(t_j)$ with $t_j=\Im\mu_j$. Let $L(s,F)$ be the standard $L$-function
of $F$ and $L(s,F,\Ad)$ its adjoint $L$-function, so that
$\Ld=\Res_{s=1}\RS$. For $T\ge1$ let $N(T,F)$ be the number of nontrivial
zeros $\beta+\ii\gamma$ of $L(s,F)$ with $|\gamma|\le T$, counted with
multiplicity, $N_0(T,F)$ the number of those which are simple and have
$\beta=1/2$, and $N_{\rm d}(T,F)$ the number of distinct complex numbers
among them.

Let $\Omega$ be a compact permutation-invariant region of positive volume in
the hyperplane $\sum_jt_j=0$ whose boundary has measure zero, and let
$\mathcal F_\Omega(T)$ be the set of $F$ with $t\in T\Omega$. Put
\[
 \kappa_n\coloneqq\liminf_{T\to\infty}
 \frac{\sum_{F\in\mathcal F_\Omega(T)}N_0(T,F)}
      {\sum_{F\in\mathcal F_\Omega(T)}N(T,F)},
\]
let $\kappa_n^{\rm d}$ be the same lower limit with $N_{\rm d}(T,F)$ in
place of $N_0(T,F)$, and let $\kappa_n^{\rm har}$ and $\kappa_n^{\rm d,har}$
be $\kappa_n$ and $\kappa_n^{\rm d}$ with each $F$ weighted by $1/\Ld$.

\begin{theorem}\label{thm:intro}
In percent, $\kappa_n$ and $\kappa_n^{\rm d}$ are at least the entries in
the last two columns below, and, if $\Omega$ lies in the set where the $t_j$
are distinct, $\kappa_n^{\rm har}$ and $\kappa_n^{\rm d,har}$ are at least
those in the first two.
\[
\begin{array}{c|rr|rr}
 n&\kappa_n^{\rm har}&\kappa_n^{\rm d,har}&\kappa_n&\kappa_n^{\rm d}\\ \hline
 4&71.125424&85.762280&28.747331&63.094645\\
 5&73.505953&87.021302&4.805296&36.332568\\
 \ge6&73.889578&87.185787&&
\end{array}
\]
For every $n\ge4$ one has $\kappa_n>0$ and $\kappa_n^{\rm d}>0$.
\end{theorem}

The harmonic entries follow from $c_S(1+\delta_n)$ and
$c_D(1+\delta_n)$ in Theorem~\ref{thm:main}. The natural degree-four
entries use \eqref{eq:four-natural-S} and \eqref{eq:four-natural-D}.
For degree five the simple entry uses the zero-prime term of
\eqref{eq:newnat-7}, and the distinct entry uses \eqref{eq:newnat-8},
both at $\alpha=7/2$; see Section~\ref{sec:profile-numerics}.
The strict positivity statements follow from the positive Dickman
term and the fixed-local lower means in \eqref{eq:profile-5}.

\begin{corollary}\label{cor:rank}
For every fixed integer $n\ge5$,
\[
 \kappa_n>\frac{1}{24}\Big(\frac{4}{n\log n}\Big)^{(n-2)/2},\qquad
 \kappa_n^{\rm d}\ge \frac1{1+0.27\cdot2^{n(n-1)/(2n-3)}},
\]
and for $n\ge64$ also
$\kappa_n\ge n^{-14/5}(112n\log n)^{-5(n+1)/14}$.
\end{corollary}

The first bound is proved in Section~\ref{sec:rankbound}, and the others are
\eqref{eq:newnat-9} and \eqref{eq:newnat-10}. Numerically, the method gives
the following lower bounds for $\kappa_n$ and $\kappa_n^{\rm d}$, in percent.
\[
\begin{array}{c|rr||c|rr}
 n&\kappa_n&\kappa_n^{\rm d}&n&\kappa_n&\kappa_n^{\rm d}\\ \hline
 6&1.784354&28.390682&10&0.033969&8.846819\\
 7&0.678640&21.622157&12&0.003489&4.648529\\
 8&0.257526&16.241141&16&0.000021&1.212090\\
 9&0.095234&12.051349&20&8.59537817\cdot10^{-8}&0.306986\\
 &&&24&2.32708045\cdot10^{-10}&0.077115\\
 &&&32&6.97330238\cdot10^{-16}&0.004837
\end{array}
\]

\subsection{The method}
The arithmetic part of the proof is a one-sided family version of
Montgomery's theorem: the pair correlation sum of the zeros, averaged with
harmonic weights and a nonnegative function of finitely many Satake
parameters, is at most the diagonal value plus an explicit excess, for Fourier
support up to $1+1/16$, $1+32/255$ and $1+1/7$ for $n=4$, $n=5$ and $n\ge6$
(Section~\ref{sec:explicit}). Through the explicit formula this is a mean
value for sums over primes up to $T^{17/4}$, $T^{5+32/51}$ and $T^{8n/7}$, which we obtain from the
Kuznetsov formula of Blomer \cite{BlN} localized in the archimedean
parameters. The Weyl elements other than the identity contribute Kloosterman
terms. These are bounded trivially up to the length $T^n$ of the diagonal, but
not beyond it. In degrees two and three the long Weyl element is the
transposition $w_*=(1\ n)$ of the two ends. Its Kloosterman sums and integral
transforms are explicit for $\GL_2$, as used by Iwaniec, Luo and Sarnak
\cite{ILS}. For $n\ge5$ we use neither the Kloosterman sums nor the integral
transforms of the long Weyl element of $\GL_n$, and for $n=4$ we use only upper
bounds for them (Section~\ref{sec:long}).

What makes every $n\ge5$ accessible is the size of the moduli. A Weyl element
$w$ has a cut at position $i$ if the bottom $i$ rows of $w$ have their ones in
the first $i$ columns. For forms with spectral parameter of size $T$, the
localized test function forces the modulus attached to such a cut to be at
most $T^{-i(n-i)}$ times the size of the indices, by \eqref{eq:cut}. A Weyl element with a cut
$2\le i\le n-2$ therefore contributes only when the indices exceed
$T^{2(n-2)}$, and the two Weyl elements whose only cut is at one end do not
contribute, by the relations between consecutive moduli
(Section~\ref{sec:geometry}). The smallest exponent at an interior cut is
$2(n-2)$, which exceeds the length $n(1+\delta_n)\le8n/7$ of the sums over
primes for $n\ge5$. For $n\ge5$ the identity and $w_*$ are therefore the only
Weyl elements that contribute to the sums over primes up to $T^{n(1+\delta_n)}$,
and for $n\ge4$ the transposition $w_*$ is no longer the long element. In degree
four the exponent $2(n-2)$ equals the length $n$ of the diagonal, so the Weyl
elements with a cut at two contribute throughout the range beyond the diagonal.
Section~\ref{sec:long} bounds them under the condition $4\delta_4<1/4$, and
this is why the support is smaller for $n=4$.

The free entries of the Kloosterman sums of $w_*$ lie in the first row and the
last column, and its moduli $c_1$ and $c_{n-1}$ at the two end cuts are periods
in the two indices. Following the method of Cantillo to separate the diagonal \cite[Theorem~6.2.1 and \S6.4]{Can}, we
subtract from the primes a short sum of Ramanujan sums. The term of $w_*$ for
the difference is then small by the zero theorem for Dirichlet $L$-functions
in the open critical strip \cite[\texttt{LFunction\_eq\_zero\_re}]{Ser}, and the
subtracted sum is estimated on the cuspidal spectrum by the functional equation
(Section~\ref{sec:sieve}). No hypothesis on the zeros of the cusp forms is
used.

The passage from the pair correlation bound to the proportions follows \cite{Claude,AF,Lam} with the inequalities of
\cite[Propositions~3.3 and~5.3]{Kna} (Sections~\ref{sec:finite}
and~\ref{sec:finish}).

With natural weights, the average of a quantity over $\mathcal F_\Omega(T)$ is
its harmonic average with the additional weight $\Ld$, divided by the
harmonic average of $\Ld$. We show that the harmonic second moment of $\Ld$
is bounded (Lemma~\ref{lem:ui}), so the forms on which $\Ld$ is large
contribute little. We then write $\Ld$ as a smoothed sum of the coefficients
of $\RS$ over $m$ beyond $T^{n(n-1)/2}$ (see \eqref{eq:long}) and determine the
limiting distribution of these coefficients on the logarithmic scale. The
contribution of the primes up to $T^3$ for $n=4$ and up to $T^{n-3/2}$ for
$n\ge5$ is given by the Euler product, and that of the larger primes is
controlled by the pair correlation estimate with an additional prime weight
(Section~\ref{sec:extended}). After division by the contribution of the small primes, the limiting distribution is the convolution of the Dickman function with a positive measure that contains the unit point mass at the origin, so lower bounds for the Dickman function give
positive natural proportions for every $n$ (Sections~\ref{sec:transfer}
and~\ref{sec:profiles}).
Section~\ref{sec:statements} fixes conventions and states the precise
results, and Sections~\ref{sec:trace} and~\ref{sec:reduce} contain the
spectral identity and the resulting mean values.

\section{Conventions and the precise statements}\label{sec:statements}
Write $e(x)=\exp(2\pi\ii x)$ and $\wh f(u)=\int_{\R} f(x)e(-ux)\dd x$.
Throughout, $n\ge4$ is fixed, and
\[
 \fa=\begin{cases}3& n=4,\\ n-2& n\ge5,\end{cases}
 \qquad \fa_1=\begin{cases}3&n=4,\\n-\tfrac32&n\ge5.\end{cases}
\]
We use the level-one extension of $F$ to $\GL_n$ with trivial central
character. Put $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$. The archimedean factor
of $L(s,F)$ is $\prod_{j=1}^n\Gamma_{\R}(s+e_F+\mu_j)$, where $e_F\in\{0,1\}$
is the parity; taking the dual changes the sign convention for all the
parameters simultaneously. The finite standard factor is
$\prod_{j=1}^n(1-\al_{j,F}(p)p^{-s})^{-1}$, and $\la_F(p)=\sum_j\al_{j,F}(p)$.
All residues refer to finite $L$-functions. Set $\theta_4=1/16$ and
$\theta_n=1/(n^2+1)$ for $n\ge5$. We use
\begin{equation}\label{eq:sat}
 |\Re\mu_j|\le\tfrac12-\theta_n,\qquad
 |\al_{j,F}(p)|\le p^{1/2-\theta_n}.
\end{equation}
For $n\ge5$ these follow from \cite[Proposition~3.3]{MS}; for $n=4$
use $9/22<7/16$ from \cite[Theorem~1]{BB}. Unitarity permutes
the $\mu_j$ into the $-\bar\mu_j$, so distinct $t_j$ force
$\mu_j=\ii t_j$.

On $\sum_j t_j=0$ we use $\dd t=\dd t_1\cdots\dd t_{n-1}$ and
$\Delta(t)=\prod_{i<j}|t_i-t_j|$. A set of $t$ is regular if the $t_j$ are
distinct on it. Nontrivial zeros are the zeros of the
completed $L$-function.

Let $h$ be a continuous nonnegative permutation-invariant function of
positive integral on the hyperplane $\sum_jt_j=0$, with compact support in
the set where the $t_j$ are distinct. For a function $Z$ of $F$ put
\[
 \E_h Z\coloneqq\frac{\sum_F h(t/T)Z(F)/\Ld}{\sum_F h(t/T)/\Ld},
\]
where $t$ in each summand is the parameter of $F$. Define $\kappa_n(h)$,
$\kappa_n^{\rm d}(h)$, $\kappa_n^{\rm har}(h)$ and $\kappa_n^{\rm d,har}(h)$
as in Section~\ref{sec:intro} with the weight $h(t/T)$ in place
of the indicator function of $\mathcal F_\Omega(T)$. All lower bounds below are independent of $h$.

For the densities $f_S,f_D$ of Section~\ref{sec:windows} we define the
increase $\delta_n$ of the Fourier support and two constants by
\begin{equation}\label{eq:gain}
 (\delta_n,p_n(f_S),p_n(f_D))=
 \begin{cases}
 (1/16,\,0.440,\,0.431)&n=4,\\
 (32/255,\,0.690,\,0.555)&n=5,\\
 (1/7,\,0.738,\,0.648)&n\ge6 .
 \end{cases}
\end{equation}
For $0<b\le1+\delta_n$, either density $f$ and $[x]_+=\max(x,0)$ set
\[
 C_b(f)=b^{-1}\int f(v)^2\dd v+
 b\iint |v-w| f(v)f(w)\dd v\dd w+p_n(f)[b-1]_+^2,
\]
and, for $0<b\le1$, define $C_b(f_b)$ by the same formula for the density
$f_b$ of Section~\ref{sec:explicit}, without the last term. Put
\begin{align}
 c_S(b)&=[2-0.004389b-C_b(f_S)]_+/0.991278,\label{eq:simple}\\
 c_D(b)&=[3.015083-0.037314b-C_b(f_D)]_+/1.960733.\label{eq:distinct}
\end{align}
For $0<b\le1$ put
\[
 q_S(b)=\max\{c_S(b),2-C_b(f_b)\},
 \qquad q_D(b)=\max\{c_D(b),1/C_b(f_b)\},
\]
and $q_S(0)=q_D(0)=0$; here $C_b(f_b)=1/b+b/3-b^3/180-b^5/3780$
(Section~\ref{sec:finish}).

The Dickman function $\rho$ vanishes on $(-\infty,0)$, equals one on $[0,1]$,
and is continuous on $(0,\infty)$ with $t\rho'(t)=-\rho(t-1)$ for $t>1$.
Integration over successive unit intervals gives existence and uniqueness.
Differentiation and the value at one give
$t\rho(t)=\int_{t-1}^t\rho(v)\dd v$. The right side would be positive at a first positive zero of $\rho$,
so there is none, and $\rho$ is positive on $[0,\infty)$ and decreasing on $[1,\infty)$.

\begin{theorem}\label{thm:main}
For every $h$ as above, in each available reflection sector,
\begin{equation}\label{eq:h}
 \kappa_n^{\rm har}(h)\ge c_S(1+\delta_n),\qquad
 \kappa_n^{\rm d,har}(h)\ge c_D(1+\delta_n).
\end{equation}
The natural proportions are both positive. For $n=4$,
\eqref{eq:four-natural-S} and \eqref{eq:four-natural-D} give
$\kappa_4(h)\ge0.28747331$ and $\kappa_4^{\rm d}(h)\ge0.63094645$.
For each $n\ge5$ and each $\alpha\in[\fa,\fa_1]$,
\eqref{eq:newnat-7} holds for both natural proportions, with the stated
H\"older option for distinct zeros, and \eqref{eq:newnat-8} holds for
natural distinct zeros. In particular \eqref{eq:newnat-9} holds for
natural distinct zeros when $n\ge5$, and \eqref{eq:newnat-10} for
natural simple critical-line zeros when $n\ge64$, using
$\alpha=n-3/2$ in each case. At $n=5$, \eqref{eq:newnat-7} and
\eqref{eq:newnat-8} imply $\kappa_5(h)\ge0.04805296$ and
$\kappa_5^{\rm d}(h)\ge0.36332568$, as detailed in
Section~\ref{sec:profile-numerics}.

For each of $N_0(T,F)$ and $N_{\rm d}(T,F)$, the same bound holds
for the lower limit of the weighted mean of its ratio to $N(T,F)$:
use weights $h(t/T)/\Ld$ in a harmonic assertion and $h(t/T)$ in
a natural assertion. In even degree both sectors satisfy the bounds
separately and hence also when pooled; in odd degree use the available
sector. One may take $h=\1_\Omega$ for $\Omega$ as in
Section~\ref{sec:intro}, with regular $\Omega$ for harmonic weights
and without this restriction for natural weights.
\end{theorem}

The proofs use finitely many inequalities between rational numbers,
verified in exact arithmetic. They are the bounds $m_f$ in
Section~\ref{sec:explicit} and the inequalities at the endpoint of the support
after \eqref{eq:wide}; the values of the majorant at the mesh points and the
bounds for $\wh G_f(0)$, $\wh f(\theta)$ and \eqref{eq:C1} in
Section~\ref{sec:finite}; the constants $C_n$ in \eqref{eq:rec-7} and the inequality $c_D(1+\delta_n)>1/C_n$; the lower bounds for the Dickman function and the
rational inequalities in Section~\ref{sec:rankbound}; the degree-five certificate in Section~\ref{sec:profile-numerics}; and the numerical values after
\eqref{eq:four-natural-D}.

In Sections~\ref{sec:long}--\ref{sec:finish}, $\delta_n$ denotes an
arbitrary fixed positive number strictly smaller than the value in
\eqref{eq:gain}, while $p_n(f)$ keeps its value. For a fixed smaller
support first let $T$ tend to infinity, then remove the height taper. Only
then let the bandwidth increase to its stated endpoint by continuity.

\section{The spectral identity and the normalizations}\label{sec:trace}
This section fixes the normalizations, with exact constants, and states the
Kuznetsov formula in the form used.

\subsection{The real and arithmetic quotients}
We work on $\GL_n(\R)/(\R_{>0}\mathrm O(n))$ with the left action of
$\Gamma=\GL_n(\Z)/\{\pm I\}$. For even $n$ the image of $\SL_n(\Z)$ has index
two, and its two eigenspaces for the quotient, one for each parity $e_F$ and called sectors below, correspond to the characters
$(\det\gamma)^{e_F}$ of $\Gamma$. For odd $n$ only the trivial character occurs, since $-I$ makes the
determinant positive. Multiplying by $\sgn(\det g)^{e_F}$ gives the equivalent right convention. We normalize each sector on $\Gamma$ itself; another norm multiplies all
squared coefficients of the sector by one constant.

Let $U$ be the upper unitriangular group, with Lebesgue measure. Write $g=x\iota(y)$ modulo the right group, with $x\in U(\R)$,
$y\in\R_{>0}^{n-1}$ and
\[
 \iota(y)=\diag(d_1,\ldots,d_n),\quad
 d_i=\prod_{k=1}^{n-i}y_k,\quad
 \eta_j=j(n-j)/2,\quad
 \dd^*y=y^{-2\eta}\prod_{j=1}^{n-1}\frac{\dd y_j}{y_j},
\]
where powers of vectors denote products over coordinates, and use the
measure $\dd x\dd^*y$. Denote these Iwasawa coordinates by $x(g),y(g)$, write
$v_p(m)$ for the exponent of $p$ in a positive integer $m$, and put
$q(y)=\det\iota(y)$. For positive integral vectors $M$ let
$\psi_M(x)=e(\sum_{i<n}M_{n-i}x_{i,i+1})$ and $\psi=\psi_{\mathbf 1}$. Let $W_\mu$ be the Jacquet Whittaker function, the analytically continued
integral of the spherical vector of value one over the long Bruhat cell,
with Lebesgue measure, against $\bar\psi$. Archimedean phases of modulus one play no role. For a generic spectral vector $\pi$ write its $\psi_M$ coefficient at
$\iota(y)$ as
\[
 A_\pi(M)M^{-\eta}W_\mu(My),\qquad
 A_\pi(M)=A_\pi(\mathbf1)\chi_M(\pi),
\]
with $My$ the coordinatewise product. By the unramified Whittaker formula, $\chi_M$ is the product over $p$ of the
Schur characters with successive
highest-weight differences $v_p(M_{n-i})$ at the Satake parameters
$\al_\pi(p)=(\al_{j,\pi}(p))_{j=1}^n$; the finite diagonal is $\iota(M)$,
with successive ratios $M_{n-i}$. Equivalently, use the partition with $\lambda_n=0$ and $\lambda_i-\lambda_{i+1}=v_p(M_i)$, evaluated at
$\al_\pi(p)^{-1}$, since dualizing a highest weight reverses its simple differences up to a
trivial power of the determinant; we call this labeling the index of the
partition. In particular $\chi_{(m,1,\ldots,1)}=\ol{\la_\pi(m)}$, with $\la_\pi(m)$ the
standard Dirichlet coefficient, by the Casselman--Shalika formula and
the Fourier expansion \cite[Ch.~5]{Gold}, in the ordering of
\cite[(5.2)--(5.3)]{BlN}. The factor $M^{-\eta}$ is the square root of the finite modulus, and
absolute squares and all arguments below are invariant under
simultaneous dualization.

\subsection{Whittaker measures}
Let $t,u\in\R^n$ satisfy $\sum_j t_j=\sum_j u_j=0$. For any such vector
$v$, put $D(v)=\prod_{i<j}\Gamma_{\R}(1+\ii(v_i-v_j))$. In the
Jacquet normalization, Stade's formula \cite[Theorem~1.1]{Stade}, with the
normalizing factors of \cite[\S2.1, (27)]{BHM}, in the form
\cite[\S2.3, (33)]{BHM} for $|W_\mu|^2$, reads, up to a consistent choice of the phases
of $W$,
\begin{equation}\label{eq:stade}
 \int q(y)^s W_{\ii t}(y)\ol{W_{\ii u}(y)}\dd^*y
 =\frac{2^{1-n}\prod_{i,j}\Gamma_{\R}(s+\ii(t_i-u_j))}
 {\Gamma_{\R}(ns)D(t)\ol{D(u)}}\qquad(s>0).
\end{equation}
The identity extends from far to the right to $\Re s>0$. On the diagonal
split the integral at $q=1$; the part $q\ge1$ converges at every real
exponent. For $q<1$ the integral is a Laplace transform of a positive measure in
$-\log q$, so its Taylor expansion about a point far to the right has nonnegative terms
to the left. The gamma quotient and the part
$q\ge1$ are holomorphic in $\Re s>0$, so the Taylor series and, by monotone convergence, the integral converge at
every positive real point. Cauchy--Schwarz and analytic continuation give the mixed formula.

The local Plancherel measure for $\langle E,W_{\ii t}\rangle$ with respect to
$\dd^*y$ is
\begin{equation}\label{eq:pw}
 \dd\omega(t)=\frac{\dd t}{n!(2\pi)^{n-1}}
 \prod_{i<j}\left|\frac{\Gamma_{\R}(1+\ii(t_i-t_j))}
 {\Gamma_{\R}(\ii(t_i-t_j))}\right|^2 ,
\end{equation}
with inner products linear in the first variable. Write $r=n-1$.
The Whittaker Plancherel theorem in \cite[\S2, p.~370]{OSZ}
for $\Psi^n_{\ii\tau}(x)$ on $\prod_i\dd x_i/x_i$ has spectral measure
\[
 \frac{\dd\tau_1\cdots\dd\tau_n}{n!(2\pi)^n}
 \prod_{i<j}|\Gamma(\ii(\tau_i-\tau_j))|^{-2},
\]
and symmetric image. The forward transform integrates against
$\Psi^n_{\ii\tau}(x)$ without conjugation. Set $X_i=\log x_i$,
$c=n^{-1}\sum_i X_i$, $y_j=\exp((X_{j+1}-X_j)/2)/\pi$,
$\sigma=\sum_i\tau_i$, $\tau^0=\tau-(\sigma/n)\mathbf1$, and $t=2\tau^0$.
We compare the two kernels with their exact scalar factors.

In the Givental recursion \cite[\S2, (2.1)--(2.3)]{OSZ}, the kernel
is symmetric in its parameters and $\Psi^1_\lambda(x)=x^{-\lambda}$.
Writing $X=\prod_{i=1}^n x_i$ and $Z=\prod_{k=1}^r z_k$, the recursion is
\begin{equation}\label{eq:givental-recursion}
 \Psi^n_\lambda(x)=\int_{(0,\infty)^r}
 \Psi^r_{(\lambda_1,\ldots,\lambda_r)}(z)
 (Z/X)^{\lambda_n}
 \exp\!\left(-\sum_{k=1}^r(z_k/x_k+x_{k+1}/z_k)\right)
 \prod_{k=1}^r\frac{\dd z_k}{z_k}.
\end{equation}
A common shift of all parameters by $h$ multiplies $\Psi^n_\lambda(x)$
by $X^{-h}$: this holds in rank one, and in the recursion the additional
factors are $Z^{-h}$ and $(Z/X)^h$.

For a purely imaginary half-parameter $b$ with $\sum_i b_i=0$, define
\[
 \mathcal W_b^{(n)}(v)=y^{-\eta}
  \prod_{i<j}\Gamma_{\R}(1+2(b_i-b_j))\,W_{2b}(y),
 \qquad v_j=d_j/d_{j+1}=y_{n-j}.
\]
This is the completed Jacquet kernel with the half-modulus removed,
in the normalization of \cite[(1.5)]{IS13} and
\cite[(25)--(27)]{BHM}. The equality for either choice of character sign
on the positive diagonal is exact: conjugation of the unipotent variable
by an alternating diagonal sign matrix reverses the character and
preserves entry measure. Moving the signs past the long Weyl representative
only changes diagonal signs on the left and right of the argument of
the spherical height, which does not change its value.
In rank two the radial kernel is $2K_{2b_1}(2\pi v_1)$, with $K$ the
modified Bessel function of the second kind. For $n\ge3$,
apply the centered recurrence in \cite[proof of Proposition~1.2]{IS13}
with Langlands parameter $2b$ and rename the integration variables $t_j$
as $s_j$. This gives
\begin{equation}\label{eq:jacquet-recursion}
 \mathcal W_b^{(n)}(v)=\int_{(0,\infty)^r}
 \mathcal W_\beta^{(r)}
   \bigl((v_{j+1}\sqrt{s_{j+1}/s_j})_{j=1}^{r-1}\bigr)
 \prod_{j=1}^r
 e^{-(\pi v_j)^2s_j-1/s_j}
 (\pi v_j)^{2(n-j)b_1/r}s_j^{nb_1/r}\frac{\dd s_j}{s_j},
\end{equation}
where $\beta=(b_2+b_1/r,\ldots,b_n+b_1/r)$ is centered.

We claim that $\mathcal W_b^{(n)}(v)=\Psi^n_{-b}(x)$ when
$(\pi v_j)^2=x_{n-j+1}/x_{n-j}$, with the positive square root.
For $n=2$, put $z_1=\sqrt{x_1x_2}\,u$ in
\eqref{eq:givental-recursion}, using symmetry to place $-b_1$ last.
This gives
\[
 \int_0^\infty e^{-\pi v_1(u+u^{-1})}u^{-2b_1}\frac{\dd u}{u}
   =2K_{2b_1}(2\pi v_1).
\]
For $n\ge3$, put $s_j=x_{n-j}/z_{n-j}$ in
\eqref{eq:jacquet-recursion}. The product logarithmic measure is preserved,
and $(\pi v_j)^2s_j=x_{n-j+1}/z_{n-j}$ and
$1/s_j=z_{n-j}/x_{n-j}$ give the exponential in
\eqref{eq:givental-recursion}. The lower ratios satisfy
\[
 \left(\pi v_{j+1}\sqrt{s_{j+1}/s_j}\right)^2
   =\frac{z_{n-j}}{z_{n-j-1}} \qquad (1\le j\le r-1),
\]
as required for the rank-$r$ comparison. The two products
\[
 \prod_{k=1}^r(x_{k+1}/x_k)^k=x_n^n/X,
 \qquad \prod_{j=1}^r s_j=X/(x_n Z)
\]
give the combined power $(x_n^n/X)^{b_1/r}(X/(x_n Z))^{nb_1/r}
=X^{b_1}Z^{-nb_1/r}$. By induction and the common-shift formula, the
lower kernel is $\Psi^r_{-\beta}(z)=Z^{b_1/r}\Psi^r_{-(b_2,\ldots,b_n)}(z)$.
The remaining power is $(X/Z)^{b_1}$, exactly the Givental factor for
last parameter $-b_1$. This completes the induction.

Taking $b=\ii\tau^0$ and shifting $-\ii\tau^0$ by $-\ii\sigma/n$
multiplies the kernel by $X^{\ii\sigma/n}=e^{\ii c\sigma}$.
Conjugation of the Givental recursion now gives the exact forward kernel
\begin{equation}\label{eq:givental-forward}
 \Psi^n_{\ii\tau}(x)=e^{-\ii c\sigma}y^{-\eta}
     \overline{D(t) W_{\ii t}(y)}.
\end{equation}

The map $(X_1,\ldots,X_n)\mapsto(c,X_2-X_1,\ldots,X_n-X_{n-1})$ has
absolute determinant one, since replacing its first coordinate by $X_1$
subtracts a linear combination of the differences. Also
$(\sigma,\tau^0_1,\ldots,\tau^0_r)\mapsto\tau$ has absolute
determinant one, as is seen by summing its rows into the last row.
Thus the physical measure is $2^r\dd c\prod_j\dd y_j/y_j$ and
the spectral measure uses $\dd\sigma\dd\tau^0_1\cdots\dd\tau^0_r$.
Apply the full isometry to $a(c)y^{-\eta}E(y)$ with smooth compactly
supported factors. By \eqref{eq:givental-forward} its transform is
$2^r\mathcal F a(\sigma)\overline{D(t)}\wh E(t)$, where
$\mathcal F a(\sigma)=\int a(c)e^{-\ii c\sigma}\dd c$ and
$\wh E(t)=\langle E,W_{\ii t}\rangle$. Ordinary Fourier Plancherel with
$\dd\sigma/(2\pi)$ removes $\|a\|_2^2$ for $a\ne0$. The factor $2^{2r}$ from
the squared transform times $2^{-r}$ from $t=2\tau^0$ cancels
the physical $2^r$. The trace-zero completed density is therefore
\[
 \frac{\dd t}{n!(2\pi)^r}
 \prod_{i<j}|\Gamma_{\R}(\ii(t_i-t_j))|^{-2}.
\]
Here $|\Gamma_{\R}(\ii x)|=|\Gamma(\ii x/2)|$. The squared transform
with kernel $D(t)W_{\ii t}(y)$ contains the factor $|D(t)|^2$;
absorbing this factor into the density gives \eqref{eq:pw} for $W_{\ii t}$.
There is no hypersurface Jacobian in the coordinate measure $\dd t$.
Onto-ness of the radial completed transform follows from the full
onto-ness and the tensor decomposition: a symmetric radial vector
orthogonal to its image would, tensored with a nonzero central vector,
be orthogonal to the transforms of all the separated smooth tensors.
Since those tensors span a dense subspace on the physical side,
the vector must vanish. On an ordered chamber $C$ the
uncompleted density is $m_C(t)\dd t=n!\dd\omega|_C$; the inverse
coefficient of $\int_C b(t)W_{\ii t}\dd t$ is $b/m_C$ and its
squared norm is $\int_C|b(t)|^2/m_C(t)\dd t$ for $b\in C_c^\infty(C)$.
By Stirling's formula, $T^{-(n-1)(n+2)/2}\dd\omega(Tt)$ tends
locally to $\dd\omega_\infty(t)=\Delta(t)\dd t/(n!(2\pi)^{(n-1)(n+2)/2})$.
The rescaled densities are $O((1+\|t\|)^{n(n-1)/2})$ for $T\ge1$.

\subsection{Global constants}
For a cusp form of norm one in its sector, tempered at infinity,
\begin{equation}\label{eq:global}
 |A_F(\mathbf1)|^2=\frac{2^{n-1}}{n\Ld},\qquad
 V_n\coloneqq\vol(\Gamma\backslash\GL_n(\R)/
 (\R_{>0}\mathrm O(n)))=n2^{1-n}\prod_{j=2}^n\Gamma_{\R}(j)\zeta(j).
\end{equation}
For the first formula, the Epstein series
\[
 \frac12\sum_{v\in\Z^n\setminus\{0\}}
 |\det g|^s\|vg\|^{-ns}
\]
has residue $1/(n\Gamma_{\R}(n))$ at $s=1$ by the theta transformation, and
we unfold it against $|F|^2$ for $\Re s>1$. The content of the row gives $\zeta(ns)$, the primitive rows modulo sign the
stabilizer of the last row up to sign, and the unfolded factor is $q(y)^s$. The last
column above the diagonal runs over a torus with the residual action of
$\GL_{n-1}(\Z)$ on the column and the upper block. Integrating over the torus and then the quotient for the upper block
requires a factor $1/2$ for its central sign.

In Parseval's identity on the last column the zero frequency vanishes by
cuspidality. The nonzero row frequencies form the orbits of $m e_{n-1}$,
$m\ge1$, under $\GL_{n-1}(\Z)$, where $e_j$ is the last coordinate row of
length $j$, and both signs occur. Unfolding the orbit cancels the factor $1/2$ and replaces the upper group
by the stabilizer of the row, with upper group $\GL_{n-2}(\Z)$ and integral
last column, and we repeat this on that column. At the step expanding column $k+1$ the acting group is $\GL_k(\Z)$,
and the characters already imposed are on simple roots in rows $>k$ and are
unchanged by this group. A zero frequency averages over every entry in rows
$1,\ldots,k$ and columns $k+1,\ldots,n$ with trivial character. The entries in columns $>k+1$ of this rectangle are already integrated, and
these integrations move inside by unitriangular changes of variables of
Jacobian one on the unipotent quotients. Thus the constant term for the blocks $(k,n-k)$ occurs and vanishes by
cuspidality. Again the central sign and the two signs of the frequencies cancel, and the last step uses
$\GL_1(\Z)=\{\pm1\}$; equivalently, use the Fourier expansion of
\cite[Ch.~5]{Gold} and orthogonality. There remains one term for each positive $M$, integrated in $\dd^*y$; the
substitution $y\mapsto My$ cancels $M^{-2\eta}$
and produces $\prod_i M_i^{-(n-i)s}$, so the sum equals
\[
 |A_F(\mathbf1)|^2 \RS\int q(y)^s|W_{\ii t}(y)|^2\dd^*y .
\]
Indeed the Cauchy identity for Schur functions sums all partitions with last
part zero, of sizes $\sum_i(n-i)v_p(M_i)$ in the root order of the real
diagonal; reversal of the convention dualizes the character without
changing its modulus, and adding a common last part gives the factor
$\zeta(ns)$. The residue may be taken inside the integral by the rapid decay of cusp
forms and the polynomial growth on Siegel sets of the Epstein series minus
its pole. At $s=1$ the integral is $2^{1-n}/\Gamma_{\R}(n)$ by \eqref{eq:stade}.

For the second, apply Siegel's mean value theorem to half the number of
nonzero vectors of length at most one in $|\det g|^{-1/n}\Z^n g$; its integral
is $V_n/(n\Gamma_{\R}(n))$ by the
volume of the ball. By invariance under the extra reflection, its average over our quotient is
the average over unimodular lattices. Unfolding as above, the condition for content $m$ is $q\ge m^n$. In
the variables $q$ and $y_2,\ldots,y_{n-1}$ the quotient measure before the
upper sign factor is the measure of the upper block times Lebesgue measure on
the column times $\dd q/((n-1)q^2)$, by $q=\prod_{j<n}y_j^{n-j}$ and
$2\eta_j-(n-j)=(j-1)(n-j)$. The integral is $V_{n-1}\zeta(n)/(2(n-1))$, and
iteration from $V_1=1$ gives \eqref{eq:global}.

We use the spherical Weyl law of Finis and Matz
\cite[Theorems~1.1--1.2 and Remark~1.3]{FM}. Its hypothesis (TWN+) holds for
both groups below, whose derived groups are isogenous to $\SL_n$
\cite[\S1]{FM}. We use the projective group for the trivial sector and the special linear
group for the full space. The finite maximal compact subgroup gives one class of lattices over $\Q$ by the elementary divisor theorem,
and our real quotient accounts for the center in the Weyl
coefficient. For index two the second sector follows by subtraction.
In either sector
\begin{equation}\label{eq:weyl}
 T^{-(n-1)(n+2)/2}\sum_F h(t/T)\ \longrightarrow\
 V_n\Big(\prod_{j=2}^n\Gamma_{\R}(j)\Big)^{-1}
 \int h\dd\omega_\infty .
\end{equation}
To compute the constant in \eqref{eq:weyl}, use the metric $\tr(B^2)$ on traceless real symmetric
matrices $B$. The differential of the upper triangular coordinates projects an
off-diagonal entry to two half entries, contributing $2^{-n(n-1)/4}$ to the
volume, and the logarithmic diagonal onto the trace-zero hyperplane; for the latter, passing from simple differences to the first $n-1$
trace-zero coordinates has determinant $1/n$ (the Cartan matrix of type
$A_{n-1}$ has determinant $n$), and the Euclidean measure there is $\sqrt n\dd t$.
The local Weyl density per Iwasawa volume is thus
$2^{-n(n-1)/4}n^{-1/2}(2\pi)^{-(n-1)(n+2)/2}$ times the symmetrized pushforward of Euclidean
measure $\dd B$ under the eigenvalue map. Its density is proportional to $\Delta$, since a skew coordinate in the
orbit of a diagonal matrix is multiplied by a difference of eigenvalues. For the Gaussian the matrix integral is $(2\pi)^{(n-1)(n+2)/4}$ and the eigenvalue
integral is
\[
 \int e^{-\|t\|^2/2}\Delta(t)\dd t
 =\frac{(2\pi)^{(n-1)/2}}{\sqrt n}
 \prod_{j=1}^n\frac{\Gamma(1+j/2)}{\Gamma(3/2)}
\]
by the Mehta integral after the scalar direction is separated. Substituting
$\Gamma(1+j/2)=(j/2)\Gamma(j/2)$ gives exactly \eqref{eq:weyl}. Approximation by boxes gives \eqref{eq:weyl} for continuous weights and for indicator functions of bounded Jordan measurable regions.

\subsection{An exact positive identity}
The full spectral integral $\int_{\rm sp}$ is taken over the automorphic spectral
resolution in the chosen sector, its discrete sums included. Only vectors with a nonzero generic coefficient contribute; on the continuous spectrum these are unitary inductions from cusp forms, including characters of
degree one, because a proper residual block is not generic and has zero
Whittaker coefficient by the classification of the residual spectrum
\cite{MW} and genericity under parabolic induction. Globally, unfold the generic coefficient of an Eisenstein series
in its region of convergence. The term of each Bruhat cell with a simple root in the conjugated unipotent radical
vanishes, since it integrates a nontrivial character against an invariant section. On the open cell the generic
coefficients of all inducing blocks are taken before the remaining intertwining
integral. Hence a nongeneric block gives zero, and the identity continues
meromorphically. The generic cuspidal expansion is the full-level Fourier
expansion in \cite[Ch.~5]{Gold}. Sets of continuous parameters of measure zero are ignored. For the
proper unitary inductions at level one, the Satake parameters are the
concatenated lists from the unramified cuspidal blocks with their unitary
scalar twists. At the real place, let $m_1,\ldots,m_b$ be the block sizes
and let $\chi$ be the compact character of the sector on $\mathrm O(n)$,
either trivial or determinant. In the compact model of normalized induction,
a vector of type $\chi$ is determined by its value at the identity. On the
block diagonal compact subgroup $\prod_j\mathrm O(m_j)$ the left inducing
transformation law forces this value to transform by the restriction of
$\chi$, since the parabolic modulus is one there. For the determinant
sector that restriction is the product of the block determinant characters.
Thus each block contains the corresponding determinant type, or the
trivial type in the trivial sector. Twisting each determinant-type block
at infinity by $\sgn\det$ makes it spherical without changing its real
Langlands exponents. After removing the ambient sign in this way, the
spherical parameter lists concatenate by transitivity of normalized
induction from the diagonal. For $2\le m<n$ the gap $1/(m^2+1)$ of
\cite[Proposition~3.3]{MS} is larger than $1/n^2$; degree-one
unitary characters have real exponent zero. The unitary scalar twists change neither
the finite moduli nor the real archimedean exponents, so
\eqref{eq:sat} holds for the proper inductions as well.

For $E$ smooth and compactly supported in positive $y$, periodize
$M^{-\eta}\psi_M(x)E(My)$ from $U(\Z)$ to $\Gamma$, inserting the character
of the sector. Its inner product with a spectral vector unfolds to $A_\pi(M)$ times the
scalar Whittaker transform of $E$. The inner product of two such series is given by
\cite[Lemma~7, (4.1), (4.5), (6.2)--(6.4)]{BlN} at level one; for one test
function, with $E$ on the geometric left,
\[
 \int_{\rm sp}\ol{A_\pi(M)} A_\pi(N)
 |\langle E,W_\mu\rangle|^2\dd\pi
 =\1_{M=N}\|E\|_2^2+\mathcal O_{M,N}(E\otimes\bar E),
\]
or its conjugate in the reversed convention. Here $\mathcal O_{M,N}$, the functional on kernels from the nonidentity
Bruhat cells, has terms
\begin{equation}\label{eq:geom}
 \frac{\pm S_w(M,N;c)}{(\prod c_j)y(B)^\eta}
 \int\!\!\int_{U_w(\R)}
 \Psi(x,y)\mathcal K(y(Bwx\iota(y)),y)\dd x\dd^*y,
 \qquad B=\iota(M)c^*w\iota(N)^{-1}w^{-1}.
\end{equation}
The outer integral is over positive $y$, and
$c^*=\diag(1/c_{n-1},c_{n-1}/c_{n-2},\ldots,c_2/c_1,c_1)$ for
$c\in\mathbb N^{n-1}$. The permutation $w$ has its one in column $w(i)$ of
row $i$, and $U_w=U\cap w^{-1}U^{\rm lower}w$, where $U^{\rm lower}$ is the
lower unitriangular group. The phase $\Psi$ is the product of $\psi(x(Bwx\iota(y)))$ and the conjugate of $\psi$ at $x$, with
signs on its simple coordinates. The Kloosterman sum $S_w$ runs over the
integral unimodular matrices in $U(\Q)c^* w U_w(\Q)$ modulo integral left
and right unipotent matrices in these groups, evaluating the two additive
characters on the two rational factors as in \cite[(4.2)]{BlN}. Column signs modulo a common sign are summed separately and twist the second
character; the sector character is constant on each signed cell, giving the
sign in \eqref{eq:geom}. This follows by unfolding one series, taking the Fourier coefficient of the
other, and changing $y$ by $N$ and $x$ by
conjugation with $\iota(N)$. The diagonal is the identity permutation with all $c_j=1$ and equal signs,
forced by integrality and the matching of the characters.

The other permutations reverse the order of consecutive increasing blocks. We call $i$ a cut if the bottom $i$ rows have their ones
in the first $i$ columns. Inside each block the two characters agree on the
common simple subgroup, which in absolute values gives
\begin{equation}\label{eq:compat}
 M_{n-j}c_{n-j+1}c_{n-j-1}/c_{n-j}^2=N_{n-w(j)}
 \quad\text{if }w(j+1)=w(j)+1,\qquad c_0=c_n=1 ;
\end{equation}
the ratio of adjacent entries of $c^*$ produces the factor involving $c$.

\section{Localization and the geometric estimate}\label{sec:geometry}
In this section we localize the Kuznetsov formula at archimedean parameters
of size $T$ and show that for indices up to $T^{2(n-2)-\ep_0}$ the
nonidentity Bruhat cells contribute at most $T^{\ep}$ times a power of $T$
that tends to zero with the localization exponent.

Fix a small localization exponent $\delta>0$, let $0\le\chi_T\le1$ be a
smooth cutoff supported on the box $T^{1-\delta}\le y_j\le T^{1+\delta}$ and equal to
one on the same set with $\delta/2$ in place of $\delta$, and define
\[
 V_T(y)=T^{-n(n-1)/2}q(y)\chi_T(y),\qquad
 J_T(\mu)=\int V_T(y)^2 |W_\mu(y)|^2\dd^*y.
\]
Let $\mathcal P$ be the set of permutation-invariant entire Fourier
transforms of smooth compactly supported functions on the real trace-zero
hyperplane, with phase $\exp(\ii t\cdot x)$ at $\mu=\ii t$; they are Schwartz
functions on strips of bounded real part. For $g\in\mathcal P$ the spherical Paley--Wiener theorem and inversion
\cite[\S3, Theorem~2]{LV} realize the multiplier $g(\mu/T)$ as radial convolution by a smooth
function $k_g$ supported within distance $O_g(T^{-1})$ of the origin and
bounded by $O_g(T^{(n-1)(n+2)/2})$; the bound follows by integrating the transform against
the spherical Plancherel measure, of growth $O((1+\|t\|)^{n(n-1)/2})$, with spherical
functions of modulus at most one. On $\psi$-equivariant functions the kernel
with respect to $\dd^*z$ is
\[
 k_g^\psi(y,z)=\int_U k_g(\iota(y)^{-1}x\iota(z))\psi(x)\dd x
\]
up to conjugation of the character. Conjugating $x$ by $\iota(y)$ extracts
$y^{2\eta}$, and the new off-diagonal entries and the logarithms of $z_j/y_j$
are $O_g(1/T)$ by the smoothness of the Iwasawa coordinates at the origin.
Hence $|k_g^\psi(y,z)|\ll T^{n-1} y^{2\eta}$.

Apply the identity to the convolutions $E_l$ of $V_Te_l$ with $k_g$, for a smooth orthonormal basis
$(e_l)$ of $L^2(\dd^*y)$ and sum over $l$. The convolution multiplies the Whittaker transform by the spherical
multiplier, by right translation of the spherical vector, and by unitarity the adjoint multiplier is the
conjugate, so Parseval's identity gives
\begin{align}
 &\int_{\rm sp}\ol{A_\pi(M)}A_\pi(N)|g(\mu/T)|^2 J_T(\mu)\dd\pi
 \notag\\
 &\qquad=\1_{M=N}\int |g(\ii t/T)|^2 J_T(\ii t)\dd\omega(t)
       +\mathcal O_{M,N}(\mathcal K_g), \label{eq:localized}\\
 &\mathcal K_g(y',y)=\int k_g^\psi(y',z)\ol{k_g^\psi(y,z)}V_T(z)^2\dd^*z ,
 \notag
\end{align}
where \eqref{eq:pw} applies to the unweighted radial norm of each
$E_l$. The multiplier identity and Parseval give
$\sum_l|\langle V_Te_l,W_{\ii t}\rangle|^2=J_T(\ii t)$, since
$V_T W_{\ii t}$ is square integrable on the compact $y$-box.
Tonelli's theorem gives the displayed identity integral.
The kernel is supported on the
enlarged box with $|\log(y'_j/y_j)|\ll T^{-1}$, and
\begin{equation}\label{eq:kernel}
 |\mathcal K_g(y',y)|\ll T^{n-1+O_n(\delta)}y^{2\eta},
\end{equation}
since $V_T^2\ll T^{n(n-1)\delta}$ and the volume in $z$ is
$O(T^{1-n}y^{-2\eta})$. To justify the summation, fix $T,M,N$. By Bessel's inequality partial kernels are bounded by the geometric mean of
the complete diagonal kernels, and both variables lie in a compact box. Only finitely many moduli occur, and $x$ is bounded by the lower bounds for
row minors in \cite[Lemma~1 and \S6]{BlN}, so dominated
convergence applies before the support condition on the ratio is imposed. On the spectral side use monotone convergence for $M=N$ and Cauchy--Schwarz
otherwise. Different multipliers may be used in the two factors $k_g^\psi$ of $\mathcal K_g$; multiplying one by a fixed invariant exponential sum in
$\mu$ enlarges the spatial support to a fixed radius by the Paley--Wiener
theorem; we use this only for fixed $M,N$.

Uniformly on compact regular sets of $t$,
\begin{equation}\label{eq:J}
 T^{n(n-1)/2} J_T(\ii Tt)\longrightarrow
 j(t)=\frac{2^{1-n}\Gamma_{\R}(2)^n}{\Gamma_{\R}(2n)}
          \frac{\Delta(t)}{(2\pi)^{n(n-1)/2}},
\end{equation}
and the left side is $\ll(1+\|t\|)^{n(n-1)/2}$ on the whole tempered plane. Without the cutoff both follow from \eqref{eq:stade} at $s=2$ and Stirling's
formula. For the tails, note that $W=\psi(x)W_{\ii Tt}(y)$ is a Laplace
eigenfunction with eigenvalue $\lambda_{\rm Lap}=O(1+T^2)$ on
$U(\Z)\backslash\GL_n(\R)/(\R_{>0}\mathrm O(n))$ for bounded $t$. For real compactly supported $v(y)$, integration by parts gives
\[
 \|\nabla(v W)\|_2^2
 =\lambda_{\rm Lap}\|vW\|_2^2+\int|\nabla v|^2|W|^2 .
\]
The simple unipotent directions (right multiplication by elementary
unipotents) differentiate the character by
$2\pi\ii y_j$ and have bounded length in the invariant metric, so the left side dominates a constant times $\int\sum_j y_j^2 |vW|^2$. Take $v=q$ times an expanding smooth cutoff in $\log y$ with bounded first
derivatives, so that $|\nabla v|\ll q$. Fatou's lemma and \eqref{eq:stade} at $s=2$ bound the
relative mass above $\max y_j>T^{1+\beta}$ by $O(T^{-2\beta})$. Otherwise $\min y_j<T^{1-\delta/2}$ implies $q\le T^{n(n-1)(1+\beta)/2-\delta/2}$;
replacing one factor $q$ by this bound and using \eqref{eq:stade} at $s=1$
gives a relative contribution $O(T^{-\delta/2+n(n-1)\beta/2})$ on regular compact
sets. We take $\beta=\delta/(2n(n-1))$.

\subsection{The indices used}
Fix $\ep_0>0$, choose $\delta$ small in terms of $n,\ep_0$, and consider
two kinds of indices.
\begin{enumerate}
\item $M=L(m,1,\ldots,1)$ and $N=L'(m',1,\ldots,1)$, with fixed integral
vectors $L,L'$ multiplied coordinatewise, $m\asymp m'$ and
$m,m'\le T^{2(n-2)-\ep_0}$.
\item $M=N$ is the index of the Schur character of a hook $(j-k,1^k)$ at a
prime $p$, with $0\le k\le\min(j-1,n-1)$ and $p^j\le T^{2(n-2)-\ep_0}$,
after removal of a full column of height $n$ if present, since the
determinant is one.
\end{enumerate}
We claim that
\begin{equation}\label{eq:off}
 \mathcal O_{M,N}(\mathcal K_g)\ll_{g,n,\ep_0,L,L',\ep}
 T^{O_n(\delta)+\ep}.
\end{equation}
For fixed indices the geometric side vanishes for large $T$, also with the
support enlarged by fixed exponential sums.

Write $\mathfrak b_i$ for the entries of $B$ and put $\ell=|\det B|^{1/n}$. The volume spanned by the bottom $i$ rows of $Bwx\iota(y)$ is the product of
the bottom $i$ Iwasawa diagonal entries, including the scalar, hence $\ell^i\prod_{j>n-i}d_j$ times $1+O(T^{-1})$, or up to bounded factors
for convolution of fixed radius. The minor of $wx$ on these rows and the columns $w(j)$, $j>n-i$, has modulus one, so at a
cut
\begin{equation}\label{eq:cut}
 c_i\ll \ell^i\frac{\prod_{j\le i}\iota(N)_{jj}}
                   {\prod_{j>n-i}\iota(M)_{jj}}
 T^{-i(n-i)+O_n(\delta)} ,
\end{equation}
since the bottom product of $c^*$ is $c_i$ and the ratio of the bottom and
top products of the $d_j$ gives the power of $T$. The same calculation at a position $i$ that is not a cut, with the same columns $w(j)$, shows that all $c_i\le T^{O_n(1)}$. At a cut
the factor in front of the power of $T$ is $\ll m'$ for indices of the first
kind, since $\ell\asymp1$. For the second kind the exponent of $M_l$ in the
ratio of the two diagonal products is
$\min(i,n-l)-\max(0,i-l)=\min(i,n-i,l,n-l)\le l$, so the factor is at most
$\prod_l M_l^l\le p^j$, by the size of the hook after removal of a full
column. Thus all cuts $2\le i\le n-2$ are excluded, since
$i(n-i)\ge2(n-2)$, and for fixed indices every cut is excluded.

If the only cut is $1$, then $w=(2,3,\ldots,n,1)$ in row notation, and
iterating \eqref{eq:compat} gives
\[
 c_1=c_{n-1}^{n-1}\prod_{j=2}^{n-1}(N_{j-1}/M_j)^{j-1},
\]
since $c_{j-1}/c_j=(N_{j-1}/M_j)c_j/c_{j+1}$. For the first kind $c_1\gg m'$,
contrary to \eqref{eq:cut}. For the second kind
$c_1=c_{n-1}^{n-1}(\prod_{j=1}^{n-2}M_j)/M_{n-1}^{n-2}$. If $M_{n-1}>1$, then
$M_{n-1}=p$, the hook has $k=n-2$ and $M_{n-2}=1$, and the relation
$c_{n-2}=c_{n-1}^2 M_{n-2}/M_{n-1}$ forces $p\mid c_{n-1}$. Thus $c_1\ge\prod_j M_j$, again impossible by \eqref{eq:cut} at $i=1$. The inverse
cell interchanges $M$ and $N$ and the two permutations with a single cut;
this also follows by interchanging the two Poincar\'e series before
unfolding, which conjugates the contribution of each double coset and takes its
inverse. The only remaining permutation has both end cuts; it is the
transposition $w_*=(1\ n)$ of the two ends.

\subsection{The integral for \texorpdfstring{$w_*$}{w*}}
The free entries of $x$ are in the first row and last column; put
\[
 x_{1i}=d_1v_i/d_i,\quad x_{in}=d_i u_i\ (2\le i<n),\qquad
 x_{1n}=d_1 z ,
\]
with Jacobian $d_1^{n-1}$. After the diagonal factors $\mathfrak b_nd_1$ and $\mathfrak b_i d_i$
are removed, the bottom row is $(1,v_2,\ldots,v_{n-1},z)$ and the middle rows
are the coordinate vectors with last entry $u_i$. The squared volume of rows
$j$ through $n$ after this removal is
\[
 F_j=A_j B_j+C_j^2,\quad
 A_j=1+\sum_{2\le i<j}v_i^2,\quad B_j=1+\sum_{j\le i<n}u_i^2,\quad
 C_j=z-\sum_{j\le i<n}u_i v_i,\qquad 2\le j\le n .
\]
Indeed, subtracting $v_i$ times row $i$ from the bottom row for $i\ge j$
gives the row $e_1+\sum_{2\le i<j}v_i e_i+C_j e_n$, with coordinate rows
$e_i$. Wedging the middle rows with $e_1+\sum_{2\le i<j}v_i e_i$ and with
$C_j e_n$ gives orthogonal exterior products, since only the first
contains an index below $j$. The first vector is orthogonal to all middle
rows, whose Gram matrix is the identity plus the rank-one matrix
$(u_i u_k)_{j\le i,k<n}$, of determinant $B_j$. Hence the squared norms are $A_j B_j$ and $C_j^2$. The support forces
\[
 F_j=R_j\exp(\xi_j),\qquad |\xi_j|\ll T^{-1},\qquad
 R_j=\Big(\frac{\ell^{n-j+1}}{d_1\prod_{i=j}^n \mathfrak b_i}\Big)^2,\qquad
 d_1^{n-1}\prod_{j=2}^n\sqrt{R_j}=y(B)^\eta ,
\]
the last by collecting the exponents $(n+1-2i)/2$ of the $\mathfrak b_i$.

Let
\[
 t_j=v_j/\sqrt{A_{j+1}},\qquad
 s_j=\sqrt{A_{j+1}}u_j-C_{j+1}t_j,\quad 2\le j<n .
\]
Since $A_j=A_{j+1}(1-t_j^2)$, expansion gives
\[
 F_j=F_{j+1}(1-t_j^2)+s_j^2,\qquad
 F_n=\prod_{j=2}^{n-1}(1-t_j^2)^{-1}+z^2 .
\]
The triangular changes from $v$ to $t$ and from $u$ to $s$ contribute
$\prod\sqrt{A_{j+1}}/(1-t_j^2)$ to $\dd v$ and $\prod A_{j+1}^{-1/2}$ to $\dd u$. Put
$h_j=-\log(1-t_j^2)$. Solving for $z^2$ and $s_j^2$ in terms of $F$ and
summing over all signs gives a measure bounded by a constant times
\[
 \prod_{j=2}^n\frac{\dd F_j}{\sqrt{F_j}}\,
 (1-\exp(\textstyle\sum h_j)/F_n)^{-1/2}
 \prod_{j=2}^{n-1}
 \frac{\dd h_j}{\sqrt{(1-e^{-h_j})(1-e^{-h_j}F_{j+1}/F_j)}} ,
\]
with positive radicands; null boundaries are restored by monotone convergence. Here $0<h_j\ll\log T$, since $F_n\le T^{O_n(1)}$. Change to the variables $\xi_j$ at fixed $y$. The product of square roots cancels $y(B)^\eta/d_1^{n-1}$ up to a bounded
factor, and in \eqref{eq:kernel} the factor $y^{2\eta}$ cancels the density of
$\dd^*y$. Replace $\log y_1$ by $\log d_1$. At fixed $\xi,h$
the ratios $F_{j+1}/F_j$ are independent of $d_1$, and $\log F_n$ has slope
$-2$ in $\log d_1$, so the integral of the first singular factor is
$O(1+\log T)$ by $\int_0^X(1-e^{-x})^{-1/2}\dd x\ll1+X$.

For $b=\log(F_{j+1}/F_j)$ each integral in $h_j$ is
$O(1+\log T+\log^+(1/|b|))$, where $\log^+x=\max(\log x,0)$: shift by
$\max(0,b)$ and use $1-e^{-x}\gg\min(x,1)$; on $(0,1)$ the only additional
integral is bounded by a constant times $\int_0^1[x(x+|b|)]^{-1/2}\dd x$ for
$|b|\le1$, split at $|b|$. Now $b$ is a constant plus $\xi_{j+1}-\xi_j$.
Integrating successively in $\xi_2,\ldots,\xi_{n-1}$, each step gives
$O(T^{-1}\log T)$ uniformly in the translate, by integrating the logarithm
over a centered interval, and finally $\xi_n$ contributes $O(T^{-1})$. The
logarithmic intervals in $y$ give powers of $\log T$. Since
the $n-1$ short intervals cancel $T^{n-1}$ in \eqref{eq:kernel}, the integral
in \eqref{eq:geom} divided by $y(B)^\eta$ is $O(T^{O_n(\delta)+\ep})$.

\subsection{Summing the arithmetic factors}
We prove, for every fixed $C>0$,
\begin{equation}\label{eq:arith}
 \sum_{c_j\le T^C}\frac{|S_{w_*}(M,N;c)|}{\prod c_j}\ll T^\ep .
\end{equation}
For each fixed compatible tuple of moduli and each fixed sign class,
Chinese remaindering as in the local double-coset decomposition
below, together with \cite[Theorem~2 and (1.8)]{BM}, writes the sum
as a product of local sums with unit twists of the character
coefficients. We bound these twists by local absolute majorants.
The sharply cut sum over tuples is not factored: multiply each
majorant by $(\prod c_j)^{-\sigma}$ as below and enlarge the sum
of the resulting nonnegative terms before bounding it by its Euler
product. The weight is then removed on $c_j\le T^C$.
Write $l$ for a prime, $r_i$ for the valuations of the moduli in the order
of \cite{BM}, $J=\sum r_i$, and call $l$ good if it divides no index. At good primes \eqref{eq:compat} makes
the $r_i$ an arithmetic progression, whose difference $\delta_0$ we may
assume nonnegative: the inverse transpose conjugated by the order-reversing
permutation preserves the upper unipotent group and $w_*$, reverses the
moduli, reverses and negates the simple characters, and preserves the
normalized absolute bound. We show a saving of $l$ for $J>0$.

We use \cite[Theorem~2 and (1.8)]{BM} for $w_*$, with their
$\GL_{n+1}$ replaced by $\GL_n$, so their rank parameter is $n-1\ge3$. Write $a_j=m_{1j}$, $b_j=m_{j,n-1}$ for $2\le j\le n-1$ in the
second list and $1\le j\le n-1$ in the first. Then
\[
 r_j=\sum_{i\ge j}a_i+\sum_{2\le i\le j}b_i,\qquad
 b_j=a_{j-1}+\delta_0 \quad(2\le j\le n-1).
\]
The variables $u_j=c_{1j}$ and $v_j=c_{j,n-1}$ are taken modulo
$l^{\sum_{i\ge j}a_i}$ and $l^{\sum_{2\le i\le j}b_i}$ respectively, and each
is a unit if its own exponent $a_j$ or $b_j$ is positive. Their unrestricted count is $l^J$. Bars denote modular inverses, set to zero
when the own exponent is zero. With $v_n=1$ the additive phase modulo one
in that formula is
\begin{align*}
 &\frac{\psi_1\bar u_1}{l^{a_1}}+
 \sum_{j=2}^{n-1}\psi_j
 \Big(\frac{u_{j-1}\bar u_j}{l^{a_j}}
      +\frac{v_{j+1}\bar v_j}{l^{a_j+\delta_0}}\Big)
 +\frac{\psi'_1 v_2}{l^{b_2}}
 +\psi'_{n-1}\Big(\frac{u_{n-1}\bar v_{n-1}}{l^{a_{n-1}}}+
              \frac{u_{n-2}}{l^{a_{n-1}-\delta_0}}\Big)
\end{align*}
with unit coefficients $\psi_i,\psi'_i$. The variables summed below have complete ranges.

If $a_1>0$, then $u_1$ occurs only in the inverse term and the term with
$u_1\bar u_2$, since $n-1\ge3$. Its sum is a Kloosterman sum, with
repetitions, to the modulus $l^{\max(a_1,a_2)}$ with at least one primitive
coefficient, and the Weil bound for prime powers \cite[Ch.~11]{IK} saves $l$
up to a polynomial in $1+J$ if the maximum is at least two. Otherwise
$a_1=1$ and $a_2\le1$. With the other variables fixed, the sum over $v_2$ is independent of $u_1$,
with phase
$\psi'_1v_2/l^{1+\delta_0}+\psi_2v_3\bar v_2/l^{a_2+\delta_0}$, whose linear
coefficient is primitive to the full modulus $l^{1+\delta_0}$. Each of the two sums saves at least $l^{1/2}$ up to the same polynomial.

If $a_1=0$ and $j$ is the first index with $a_j>0$, sum over $u_{j-1}$
without restriction; for $j<n-1$ its primitive linear phase gives zero. For $j=n-1$ the coefficient has numerator
$\psi_{n-1}\bar u_{n-1}+l^{\delta_0}\psi'_{n-1}$ over $l^{a_{n-1}}$, which
vanishes modulo $l^{a_{n-1}}$ only when $\delta_0=0$ and $u_{n-1}$ lies in
one unit class; this saves $l^{a_{n-1}}$.

If all $a_j=0$, then $\delta_0\ge1$ and all $b_j=\delta_0$, and the phase is
$(\psi'_1v_2+\sum_{j=2}^{n-1}\psi_jv_{j+1}\bar v_j)/l^{\delta_0}$. For
$\delta_0\ge2$ sum over $v_2$. For $\delta_0=1$ and $n\ge5$ sum the
nonadjacent variables $v_2,v_{n-1}$ separately by the Weil bound. For $n=4$
change variables modulo $l$ to $x=\psi'_1v_2$, $y=\psi_2v_3/v_2$; the phase
becomes $(x+y+\psi'_1\psi_2\psi_3/(xy))/l$. The two free variables run over
$\mathbb F_l^\times$, and the product of the three summands is the nonzero
unit $\psi'_1\psi_2\psi_3$. This is a rank-three hyper-Kloosterman sum, so
Deligne's bound \cite[(7.1.3), p.~219]{Del} gives $3l$ before repetitions.

With at most $(1+J)^{2n-3}$ choices of exponents, division by $l^J$ gives $O_n((1+J)^{O_n(1)}/l)$ at good primes with $J>0$. At other primes the unrestricted count gives
$O_n((1+J)^{2n-3})$ without any progression condition. Weight the absolute sum by $(\prod c_j)^{-\sigma}$, $\sigma>0$ fixed. There are at most
$(1+J)^{n-1}$ exponent vectors for the moduli, so the local series at good
primes are $1+O_{n,\sigma}(l^{-1-\sigma})$, and the other local series are
bounded uniformly in $l$. The product of the latter is $O_{n,\sigma,\ep}(T^{\ep/2})$, since the product of
all indices is polynomial in $T$ and $C_0^{\#\{l\mid m\}}\ll_{\ep',C_0}m^{\ep'}$ for each $\ep'>0$ by
separating the bounded primes. Taking $C(n-1)\sigma<\ep/2$ removes the weight, proving \eqref{eq:arith}
and \eqref{eq:off}.

\section{The trace estimate for squarefree indices in higher rank}\label{sec:extended}
We extend \eqref{eq:off} beyond $T^{2(n-2)}$ for $n\ge5$ and squarefree $m$.

\begin{proposition}\label{prop:extendedtrace}
Suppose $n\ge5$ and fix $0<s<1$. Let $L,L'$ be fixed positive integral
vectors, and let $m\asymp m'$ be squarefree integers with
$m,m'\le T^{2(n-2)+s}$, each coprime to every entry of $L$ and $L'$. For
$M=L(m,1,\ldots,1)$ and $N=L'(m',1,\ldots,1)$, with coordinatewise products,
one has uniformly in $m,m'$, for every $\ep>0$ and sufficiently small
$\delta>0$,
\begin{equation}\label{eq:xt-1}
 T^{1-n}|\mathcal O_{M,N}(\mathcal K_g)|
 \ll T^{-2+2s+O_n(\delta)+\ep}.
\end{equation}
\end{proposition}

\subsection{The two end cuts}
Since $m\asymp m'$, the factor in front of the power
of $T$ in \eqref{eq:cut} is $O(m')$. For $n\ge6$ and $3\le i\le n-3$ we have
$i(n-i)\ge3(n-3)\ge 2(n-2)+1$, so taking $O_n(\delta)$ smaller than $1-s$
excludes these cuts. Only the cuts $1,2,n-2,n-1$ remain (all positions for $n=5$). A modulus at an end cut is bounded by
$T^{n-3+s+O_n(\delta)}$ and a modulus at an interior cut by
$T^{s+O_n(\delta)}$. All moduli are polynomially bounded, as after \eqref{eq:cut}.

We show that both end cuts are present. If the bottom block has size $t>1$, then $t<n$.
For $p\mid m$ set $r_i=v_p(c_i)$, with $r_0=0$. The bottom block has
$w(n-i)=t-i$ for $1\le i<t$, so the valuations of $N_{n-w(n-i)}$ vanish, while
the only nonzero valuation of an entry $M_i$ is one, at $i=1$. By
\eqref{eq:compat}, $r_i=i r_1-(i-1)$ for $1\le i\le t$. Since $r_2\ge0$ we
get $r_1\ge1$, so $r_t\ge1$ and $m\mid c_t$, which contradicts
\eqref{eq:cut} because its factor is $O(m')=O(m)$. For $m=1$ the indices are bounded and there are no cuts for large $T$.
Inverting the cell interchanges $M$ and $N$ and the two end cuts. The cell with exactly these cuts is $w_*$, with normalized contribution
$O(T^{1-n+\ep+O_n(\delta)})$ by Section~\ref{sec:geometry}, since the
integral at $w_*$ and \eqref{eq:arith} require only polynomial bounds.

\subsection{Real Iwasawa rays and the kernel}
For a positive diagonal matrix $D$ write
$\mathfrak d(D)=\prod_{i<j}(D_i/D_j)^{1/2}$, with absolute values for signed
diagonals, and denote the positive Iwasawa diagonal of $g$ by $a(g)$.
\begin{lemma}\label{lem:rays}
The pushforward of the measure $\mathfrak d(a(wx))\dd x$ on $U_w(\R)$ under
$\log a(wx)$ is the convolution, over the row inversions $i<j$, $w(i)>w(j)$,
of the measures $2\dd z/\sqrt{1-e^{-2z}}$ on the rays $z(e_j-e_i)$, $z>0$.
\end{lemma}
\begin{proof}
Induct on the length. For a length-additive decomposition $w=s_jv$,
where $s_j$ swaps adjacent rows and $v(j)<v(j+1)$, the inversion
$(v(j),v(j+1))$ is the unique added root in column coordinates. Thus
$x=v^{-1}(1+tE_{j,j+1})v x_v$ with $x_v\in U_v$, and the Haar measure is
$\dd t\dd x_v$: subtract the entry at that root by left multiplication; the
other entries change by triangular shears of Jacobian one.  Write $vx_v=u a k$. The kernel of
$u\mapsto u_{j,j+1}$ is a subgroup conjugated by $s_j$ into the upper
unipotent group, so all upper unipotent factors except
$1+(t+u_{j,j+1})E_{j,j+1}$ can be removed before applying $s_j$. Put
$\tau=(t+u_{j,j+1})a_{j+1}/a_j$. The two rows exchanged by $s_j$ give the block
$\left(\begin{smallmatrix}0&a_{j+1}\\a_j&(t+u_{j,j+1})a_{j+1}\end{smallmatrix}\right)$,
whose bottom norm is $a_j\sqrt{1+\tau^2}$; the determinant then fixes the
other diagonal entry as $a_{j+1}/\sqrt{1+\tau^2}$. Thus the old logarithmic
diagonal is permuted by $s_j$ and increased by $z(e_{j+1}-e_j)$ with
$z=\tfrac12\log(1+\tau^2)$. The factor $a_j/a_{j+1}$ in $\dd t$ cancels
$\mathfrak d(s_j a s_j^{-1})/\mathfrak d(a)$, the new factor in $\mathfrak d$
is $e^{-z}$, and the remaining measure $\dd\tau/\sqrt{1+\tau^2}$ gives
$2\dd z/\sqrt{1-e^{-2z}}$ after counting both signs. The old rays permute to
the old inversions in row coordinates, and none changes sign because
$(j,j+1)$ was not an inversion of $v$. 
\end{proof}

Put $D=\iota(y)$ and $x'=D^{-1}xD$ in \eqref{eq:geom}. The Jacobian is
$\mathfrak d(D)/\mathfrak d(wDw^{-1})$, by multiplying the ratios $D_i/D_j$
over the inversion coordinates. Since $BwxD=BwDw^{-1}wx'$, its Iwasawa
diagonal is the product of the absolute left diagonal and $a(wx')$. On the
support of the kernel the simple ratios agree with those of $D$ up to
$e^{O(1/T)}$, so $\dd x/\mathfrak d(B)\asymp\mathfrak d(a(wx'))\dd x'$ by the
scalar invariance of $\mathfrak d$. At fixed $y$ the determinant fixes the scalar, so all logarithms of bottom products of $a(wx')$ lie in intervals of
length $O_n(T^{-1})$ around targets of size $O_n(\log T)$. Each ray adds its
nonnegative $z$ to the bottom-product coordinates for a nonempty interval of
indices, without cancellation, so each ray parameter is $O_n(\log T)$. By \eqref{eq:kernel} it remains to show that the target region has mass $\ll T^{1-n}(\log T)^{O_n(1)}$.

Discretize each ray with mesh $1/T$, truncated at $C\log T$, and let $m_k$ be
the masses of the resulting intervals. The density is $O(z^{-1/2})$ on
$(0,1)$ and $O(1)$ above $1$, so $\|m\|_1\ll\log T$ and
$\|m\|_2^2\ll T^{-1}\log T$: the first interval has mass $O(T^{-1/2})$, the
intervals $1\le k<T$ have mass $O((Tk)^{-1/2})$, and the remaining
$O(T\log T)$ intervals have mass $O(T^{-1})$. Rounding all parameters changes
the scaled targets by $O_n(1)$ mesh steps. The inversion graph of $w$ has the rows as vertices and the inversions as edges. For a spanning tree of it, the vectors $e_j-e_i$ of the edges form a basis of the integer lattice of
vectors with coordinate sum zero, by deleting leaves, and the bottom-product coordinates are an integral change of basis. Thus the squared
$\ell^2$ norm of the mass of a tree is $\|m\|_2^{2(n-1)}\ll
T^{1-n}(\log T)^{n-1}$. For a cell with an interior
cut choose rows $1<i<j<n$ separated by that cut. They form an inversion
because the blocks occur in reverse order. Since both end cuts are present, each end row forms an inversion
with every other row, so the two edge-disjoint spanning trees
\[
 \{(1,k):2\le k\le n,\ k\ne i\}\cup\{(i,j)\},\qquad
 \{(k,n):2\le k<n\}\cup\{(1,i)\}
\]
lie in the inversion graph. Cauchy--Schwarz bounds the convolution of the
two tree measures at any target by the product of their $\ell^2$ norms.
Summing the other rays in $\ell^1$ gives this bound.

\subsection{Counts at finite primes and weights at the cuts}
Fix a prime $p$ and put $r_i=v_p(c_i)$. For right representatives modulo
$U_w(\Z_p)$, admissibility means exactly that the maximum norm of a bottom
$i$-row minor of $wx$ is $p^{r_i}$ for each $i$. Indeed multiplication by $c^*$ divides these norms by $p^{r_i}$, so the $p$-adic Iwasawa diagonal of $c^*wx$ consists of units, and
conversely. There is one admissible left class modulo $U(\Z_p)$, obtained by
undoing its Iwasawa unipotent factor; two admissible corrections differ by
an integral upper unipotent matrix, as one sees by multiplying the two
resulting integral unimodular matrices, and right integral multiplication
preserves the norms of the minors. Thus the local count is the Haar measure normalized on $U_w(\Z_p)$. Lemma~\ref{lem:rays} holds locally
by the same induction on root coordinates, with real diagonal entries
replaced by their norms. The bottom norm in rank two is
$|a_j|_p\max(1,|\tau|_p)$, and the change of variables and the permuted
diagonal modulus cancel again, leaving $\dd\tau/\max(1,|\tau|_p)$. Thus at
$z=\log_p\max(1,|\tau|_p)$ the ray has mass $1$ at zero and $1-1/p$ at each
positive integer. Each ray contributes with positive sign to a nonempty
interval of bottom-product coordinates. For the vector $(r_i)$ each ray parameter is at
most $\sum r_i$, and $\mathfrak d(a(wx))=p^{-\sum r_i}$ by the bottom
products. Consequently the number of local classes is at most
\begin{equation}\label{eq:xt-2}
 p^{\sum_i r_i}(1+\textstyle\sum_i r_i)^{n(n-1)/2}.
\end{equation}

The local sums factor the global sum. For a fixed rational signed diagonal and permutation the two
unipotent factors of a matrix $u c^*wx$ are unique, since comparing two such
expressions puts an element in both the upper and the lower unipotent
group. The admissible local right classes are open cosets of $U_w(\Z_p)$,
trivial at primes not dividing the moduli by \eqref{eq:xt-2} or by the ray
identity at zero. Choose rational representatives, simultaneously at all primes dividing the
moduli and integral at the other primes, by rational approximation in
unipotent coordinates with denominators supported on those primes (the
Chinese remainder theorem), and choose the left corrections likewise. The resulting product
is integral at every prime and unimodular, hence an integer matrix. Two
rational representatives of the same local classes differ by globally
integral unipotent factors, since a rational number integral at every prime
is an integer.  The character of a rational simple coordinate is the product of the
standard local additive characters, and the local diagonal units and signs
only twist the two simple characters by units; at a prime dividing no index
all their simple coefficients are units.

Suppose that the only nonzero valuation is $r_{n-j}=1$. Only the ray for
rows $j,j+1$ can contribute, so there are no classes unless $w(j)>w(j+1)$,
and otherwise the ray formula gives exactly $p(1-1/p)=p-1$ classes. Put
$b=w(j)>a=w(j+1)$. The representatives $x=1+(t/p)E_{ab}$,
$t\in\mathbb F_p^\times$, are distinct and admissible by their bottom
minors, so they exhaust the classes. In columns $a,b$ the rows $j,j+1$ of
$c^*wx$ are $(0,u/p)$ and $(pv,vt)$ with fixed units $u,v$, and the other
rows need no correction. The left correction has the entry $-u/(vpt)$ at
$(j,j+1)$. At a prime dividing no index the left phase is a primitive inverse phase in $t$, and the right phase is zero or,
if $b=a+1$, linear with unit coefficient. The Weil bound for prime moduli,
or the evaluation of the Ramanujan sum if the linear coefficient vanishes,
bounds the sum by $2\sqrt p$.

Let $\mathcal C$ be the set of cuts of the cell, and insert the weight
$\prod_{i\in\mathcal C}c_i^{-1/2-\ep'}$ with a fixed small $\ep'>0$. At a
prime dividing no index, \eqref{eq:compat} gives vanishing second
differences at all positions that are not cuts, so the valuations interpolate linearly between
the valuations at the cuts and the boundary values $r_0=r_n=0$. If
$R=\sum_{i\in\mathcal C}r_i=0$, all valuations vanish. If $R=1$, the only
positive cut has value one, and its nearest cuts or endpoints on both sides
must be adjacent, since otherwise linear interpolation produces a
nonintegral valuation; this is exactly the case just treated. For $R\ge2$ we
use \eqref{eq:xt-2} with $\sum_i r_i\ll_n R$; there are polynomially many
choices of the valuations at the cuts with a given total, and interpolation
determines the others. After division by $\prod c_i$ the weighted local
factor at such a prime is therefore $1+O_{n,\ep'}(p^{-1-\ep'})$. At the
primes dividing an index, \eqref{eq:compat} prescribes the second
differences on the intervals between cuts. This recurrence with zero boundary values determines the other valuations, with total $O_n(R+v_p(\prod_i M_iN_i))$: subtract the linear
interpolation and sum the second-difference equation twice, using its two
zero boundary values. By \eqref{eq:xt-2} and the geometric factor in the
weight, the weighted local series is bounded by a polynomial in one plus
this valuation, uniformly in $p$. The product of these polynomials,
including a fixed constant for each such prime, is $O(T^\ep)$ by the divisor
bound for indices of polynomial size, and the other Euler factors converge. Removing the weight loses the square root of each bound for the moduli at cuts, up to $T^{\ep}$.

For a cell with an interior cut, the two end cuts and at most two interior
cuts give the arithmetic factor
\[
 \ll T^{n-3+s+O_n(\delta)+\ep}\,T^{s+O_n(\delta)+\ep},
\]
which includes the adjacent cuts $2,3$ when $n=5$. After division by
$T^{n-1}$ the real integral contributes $O(T^{1-n+O_n(\delta)+\ep})$, so the
combined exponent is $-2+2s+O_n(\delta)+3\ep$. Replacing $\ep$ by $\ep/3$ and
adding the contribution of $w_*$ proves \eqref{eq:xt-1}.

\section{The additional Bruhat cells in degree four}\label{sec:long}
Let $n=4$. We bound the cells with cut two, which \eqref{eq:off} does not cover beyond $T^4$. For the prime sum without an
additional prime weight put $s=4\delta_4<1/4$.
The longer sums of
Section~\ref{sec:reduce}, with $1<s<2$, are treated in Proposition~\ref{prop:weil4}. In this section $\ll_*$ allows a
factor $T^\ep$ for every fixed $\ep>0$, with the localization exponent of
Section~\ref{sec:geometry} and $\ep_1$ chosen sufficiently small afterwards;
all polynomial bounds have fixed exponents. We use a cutoff in the box with
bounded logarithmic derivatives, obtained by scaling fixed cutoffs in
$\log y_j$. Let $T^{4-s}\le X\le2T^{4+s}$ and $J=XT^{-1+\ep_1}$. For fixed
integral vectors $L,L'$ put $M=L(m,1,1)$ and $N=L'(m',1,1)$, and denote by
$E(m,m')$ the terms of \eqref{eq:geom} for $\mathcal K_g$ with cut two, summed
over signs and moduli. For every interval $\mathcal I\subset[X/2,2X]$ of
length $O(J)$ we prove
\begin{equation}\label{eq:longbound}
 \left(\sum_{m,m'\in\mathcal I\cap\Z}|E(m,m')|^2\right)^{1/2}
 \ll_* J T^{-1/2+s}\ll_* T^{3-1/2+2s},
\end{equation}
whose exponent is less than three. This holds for all integer indices, and Cauchy--Schwarz bounds the associated bilinear form by the left side times the two Euclidean norms.

\subsection{The representatives and their two frequencies}
The possible row permutations are $3412,3421,4312,4321$. By \eqref{eq:cut},
$c_2\ll_* T^s$ and $c_i\ll_* T^{1+s}$ at either end cut. The first two
permutations require $M_3c_2=N_1c_3^2$ by \eqref{eq:compat}. For $4312$ the
lower left two by two block is upper triangular with diagonal of absolute
values $c_2/c_1,c_1$, so $c_1\mid c_2$, whereas $N_3c_1^2=M_1c_2$. All three
are impossible, since $m,m'\gg T^{4-s}$ and $c_2\ll_* T^s$, and in the third
case $c_1^2/c_2\le c_2$.

For $4321$ split the left unipotent factor as
$\left(\begin{smallmatrix}I&\Pi_1\\0&I\end{smallmatrix}\right)
 \diag(A_L,B_L)$ and the right one as
$\diag(A_R,B_R)
 \left(\begin{smallmatrix}I&\Pi_2\\0&I\end{smallmatrix}\right)$
in two by two blocks. The integral representative is
\[
 \begin{pmatrix}\Pi_1H&G+\Pi_1H\Pi_2\\H&H\Pi_2\end{pmatrix},\qquad
 H=B_L\begin{pmatrix}0&\pm c_2/c_1\\\pm c_1&0\end{pmatrix}A_R,\quad
 G=A_L\begin{pmatrix}0&\pm1/c_3\\\pm c_3/c_2&0\end{pmatrix}B_R .
\]
Both $H$ and $G_0=c_2G$ are integral of determinant $\pm c_2$, since
$c_2\Pi_1H\Pi_2=(\Pi_1H)(c_2H^{-1})(H\Pi_2)$ is integral. Writing $l=(L)_1$
and $l'=(L')_1$, the coefficients of $m,m'$ in the additive phase modulo one
are
\[
 \theta=\pm l H_{11}/c_1,\qquad
 \theta'=\pm l'(G_0)_{22}/c_3,
\]
coming from the upper entries of $B_L,B_R$; the other phases do not depend
on $m,m'$. By the two determinants, each reduced denominator divides the
corresponding modulus $c_1,c_3$ with quotient at most $lc_2$, $l'c_2$
respectively.

Reduce the four in-block coordinates to $[0,1)$ and $\Pi_1,\Pi_2$ modulo integral matrices by integral translations. Write $h=c_2$. Once $H$ and $G_0$ are fixed, the
possible $\Pi_1$ induce homomorphisms
\[
 \Z^2/H\Z^2\longrightarrow(\Q/\Z)^2,\qquad
 x\longmapsto \Pi_1x\bmod\Z^2,
\]
because $\Pi_1H$ is integral. Their images contain the subgroup generated by
the columns of $G$ modulo $\Z^2$, because $H\Pi_2$ and $G+\Pi_1(H\Pi_2)$ are
integral. This subgroup has order $h$: if $G_0$ has Smith invariants
$g',h/g'$, the columns of $G=G_0/h$ generate a subgroup with invariants
$g',h/g'$. The domain has order $h$, so the maps are isomorphisms onto that
subgroup. Each map determines $\Pi_1$ modulo integral matrices, and the
columns of $H\Pi_2$ modulo $H\Z^2$ as the inverse images of the negatives of
the columns of $G$, so $\Pi_2$ is unique modulo integral matrices.

It follows that $H$ and $G_0$ have the same first Smith invariant $g$, the
gcd of the entries of either matrix, with $g^2\mid h$. The number of
isomorphisms is at most the number of endomorphisms of
$\Z/g\Z\oplus\Z/(h/g)\Z$, which is $g^2h$, since the four homomorphism counts
between the cyclic factors are $g,g,g,h/g$.

Fix the frequencies, with reduced denominators $q_1,q_3$ ($q_i=1$ at zero),
and write $t_i=c_i/q_i$. Then $t_1\mid lh$ and $t_3\mid l'h$ by the
determinant identities, so at fixed $h$ there are $\ll_*1$ choices of the two
moduli. The entries $H_{11}$ and $(G_0)_{22}$ have at most $l$ and $l'$
choices, by the formulas for the frequencies and the chosen unit intervals.
The determinant congruence puts $H_{22}$ in one class modulo
$c_1/\gcd(H_{11},c_1)$, a multiple of $q_1$ and at most $lq_1$, and $H_{22}$
is also divisible by $g$. Its half-open interval has length $c_1$, a multiple
of both moduli, so there are at most
\[
 \frac{c_1}{\lcm(q_1,g)}=t_1\frac{\gcd(g,q_1)}{g}
\]
choices. Similarly there are at most $t_3\gcd(g,q_3)/g$ choices for
$(G_0)_{11}$. The determinants then fix the upper right entries, and the lower left ones are fixed up to sign.

For each representative put $a_c=1/(c_1hc_3)$. At a fixed pair of
frequencies the sum of these weights, including the bounded number of signs,
satisfies
\begin{align*}
 \sum_{c\ {\rm at}\ (\theta,\theta')}a_c
 &\ll_* \frac1{q_1q_3}
 \sum_{h\ll_* T^s}\sum_{g^2\mid h}\gcd(g,q_1)\gcd(g,q_3)
 \ll_* \frac{T^s}{q_1q_3}
 \sum_{g\ge1}\frac{\gcd(g,q_1)\gcd(g,q_3)}{g^2}
 \ll_* \frac{T^s}{q_1q_3}.
\end{align*}
In the last step expand each gcd by the divisor sum of Euler's function; the
sum over $g$ is at most
$\zeta(2)\sum_{d\mid q_1,e\mid q_3}de/\lcm(d,e)^2$, which is bounded by the
divisor bound since every summand is at most one. There are at most $q_1q_3$
pairs of frequencies with given denominators, and summing over
$q_1,q_3\ll_* T^{1+s}$ gives
\begin{equation}\label{eq:fourfreq}
 \sum_{\theta,\theta'}\Big(\sum_{c\ {\rm at}\ (\theta,\theta')}a_c\Big)^2
 \ll_* T^{2s},\qquad \sum_c a_c\ll_* T^{2+3s} .
\end{equation}
The second bound follows by grouping with $l=l'=1$; sums over $c$ count each representative separately.

\subsection{The real integral}
Let $I_c$ be the integral in \eqref{eq:geom} divided by $y(B)^\eta$, with
fixed signs. Set $x=\iota(y)R\iota(y)^{-1}$ and use the shear, of Jacobian
one,
\[
 R=\begin{pmatrix}
 1&a&x_0+a z&y_0+a w_0\\
 0&1&z&w_0\\0&0&1&b\\0&0&0&1
 \end{pmatrix}.
\]
Let $F_i$ be the squared volume of the first $i$ rows of $R$, and put
\begin{align*}
 D&=1+x_0^2+y_0^2+z^2+w_0^2+(x_0w_0-y_0z)^2,\\
 V&=1+z^2+w_0^2,\quad U_0=1+x_0^2+z^2,\quad
 \mathfrak h=x_0z+y_0w_0,\quad \mathfrak k=x_0y_0+zw_0,\\
 u&=(Va+\mathfrak h)/\sqrt D,\qquad v=(U_0b-\mathfrak k)/\sqrt D .
\end{align*}
Subtracting $a$ times the second row from the first gives $F_2=D$ by the sum
of squared minors. The first row has squared length
$Va^2+2\mathfrak ha+1+x_0^2+y_0^2$, and the three-row cofactors give
$F_3=1+b^2+(y_0-bx_0)^2+(w_0-bz)^2$. Completing squares gives $F_1=D(1+u^2)/V$
and $F_3=D(1+v^2)/U_0$.

Put $R_i=\prod_{j>4-i}(\ell d_j/(\mathfrak b_jd_{w(j)}))$ with $\ell,\mathfrak b_j$ as in
\eqref{eq:cut}. The support requires $\sqrt{F_i}=R_i\exp(O(T^{-1}))$, so
$R_2\ll_*T^s/c_2$, $R_i\ll_*T^{1+s}/c_i$ for $i=1,3$, and
$|x_0|,|y_0|,|z|,|w_0|\ll_*T^s/c_2$ by the positive formula for $D$. The
Jacobian of the conjugation times $\prod_i R_i$ equals $y(B)^\eta$: the
Jacobian is $\prod_j d_j^{w^{-1}(j)-j}$, by multiplying the ratios over the
inversions, which cancels the powers of $d_j$ and leaves $\mathfrak b_j$ to the power
$(5-2j)/2$. Since $\dd a\dd b=D\dd u\dd v/(U_0 V)$, the remaining density,
apart from the kernel divided by $y^{2\eta}$, is bounded by a constant times
\[
 \frac{\dd u\dd v\,\dd x_0\dd y_0\dd z\dd w_0\prod_j\dd\log y_j}
 {\sqrt{DU_0V}\sqrt{1+u^2}\sqrt{1+v^2}} .
\]
The first two conditions confine $(\log(y_1y_3),\log y_2)$ to a set of
two-dimensional measure $O(T^{-2})$, since $R_1,R_2$ are proportional to
$(y_1y_3y_2)^{-1}$ and $(y_1y_3y_2^2)^{-1}$. Since $R_3/R_1$ is independent of $y$, also
\[
 |\log(1+u^2)-\log(1+v^2)-\beta|\ll T^{-1},
 \qquad \beta=\log((R_1/R_3)^2 V/U_0).
\]
The weighted area of this set is $O(T^{-1}\log T)$ uniformly. Indeed
$\arsinh u$ and $\arsinh v$ range over intervals of length $O(\log T)$ and
remove the two square roots in $u,v$. Outside the central unit square, in
absolute coordinates, one derivative of $2\log\cosh t$ is bounded away from
zero. Inside it, change each coordinate to $\sgn(t)\sqrt{2\log\cosh t}$, with
bounded inverse derivative; the difference of squares is the product of the
sum and the difference, and integrating first in one factor gives
$O(\min(1,T^{-1}/|t|))$ at a fixed value $t$ of the other. For the four other
variables put
\[
 C=\sqrt{1+z^2},\quad x_0=C\xi,\quad w_0=C\omega,\quad
 A_0=\sqrt{1+\xi^2},\quad B_0=\sqrt{1+\omega^2},\quad
 y_0=z\xi\omega+A_0 B_0 t.
\]
Then $U_0=C^2A_0^2$, $V=C^2 B_0^2$ and $D=C^2A_0^2 B_0^2(1+t^2)$, by the
expansion $(1+z^2)D=U_0 V+((1+z^2)y_0-x_0w_0z)^2$. The Jacobian at fixed $z$ is
$C^2 A_0 B_0$, so
\[
 \frac{\dd x_0\dd y_0\dd z\dd w_0}{\sqrt{DU_0V}}
 =\frac{\dd \xi}{A_0}\frac{\dd\omega}{B_0}
  \frac{\dd z}{C}\frac{\dd t}{\sqrt{1+t^2}} .
\]
All variables have polynomial size, so these measures contribute $O((1+\log T)^4)$, and with the two short conditions, the bound for the weighted area and
\eqref{eq:kernel} the integral with absolute values inside is $\ll_*1$.

\subsection{Oscillation in the remaining radial variable}
Vary $\log y_3$ at fixed $y_1y_3$, $y_2$ and $R$. All ratios
$\lambda_j=y(Bwx\iota(y))_j/y_j$ are then constant, since the ratios of the
volumes of the three lower rows to the corresponding volumes for $\iota(y)$
are $\ell^i\sqrt{F_i}/R_i$ and the ratio of determinants is fixed. Up to an
additive constant the phase is
\[
 y_3(\lambda_3v-\sigma a)+y_1(\lambda_1u-\sigma' b)
\]
with signs $\sigma,\sigma'$, allowing an overall sign on either term. The normalized projection, the simple unipotent coordinate divided by the adjacent diagonal ratio, is in Gram--Schmidt from the bottom up the inner product of the two rows after projecting away the lower
rows, divided by the product of their final orthogonalized lengths. Thus the
normalized projection at $(3,4)$ is the inner product of the first two rows
divided by $\sqrt D$, which is $u$. Projecting the third row away from the
first two gives $r_3^\perp$, whose length and the last orthogonalized length
are $\sqrt{F_3/D}$ and $1/\sqrt{F_3}$. Thus the normalized projection at
$(1,2)$, with $e_4$ the last coordinate row, is
$\sqrt D\langle e_4,r_3^\perp\rangle=(\partial_b F_3)/(2\sqrt D)=v$. The
middle projection is multiplied by the invariant $y_2\lambda_2$.

The normalized kernel and its first derivative in this direction are
$\ll_*T^3$. Indeed, scale both arguments and the variable in \eqref{eq:localized} by
the same diagonal matrix and conjugate the unipotent factors accordingly.
This fixes the arguments of the spherical kernel, and the power factors have
bounded logarithmic derivatives. Differentiating the additive characters
gives a factor $O(\max_j y_j/T)$ by the support of $k_g$, so the bound
follows by the volume estimate in \eqref{eq:kernel}. All density factors other than the normalized
kernel are constant in this logarithmic variable, since $d_1,d_2,d_3$ have
fixed product in the powers coming from the Jacobian of the conjugation, as
also follows from the identity for $\prod R_i$. Write
$D_1=|\lambda_3v-\sigma a|$. The sum and difference of the first and second
derivatives of the phase are twice the individual exponential terms up to
sign, so one of these derivatives has modulus $\gg T^{1-O(\delta)}D_1$. The
interval splits into a bounded number of pieces for the derivative tests,
by the intervals of monotonicity of a linear combination of two
exponentials of opposite slopes; on the pieces for the first derivative test
we also split at the zeros of the second derivative. Van der Corput's estimates and the trivial bound give the additional factor
\[
 \ll_* \min(1,(TD_1)^{-1/2}),
\]
with the value one at $D_1=0$. The amplitude bounds are uniform, and the logarithmic length of the box is $O(\log T)$.

Substitution in the formula for $a$ gives
\[
 Ca=(A_0/B_0)(u\sqrt{1+t^2}-\omega t)-\xi z .
\]
Write $z=\sinh Z$, so that $\dd z/C=\dd Z$, and fix $u,v,\xi,\omega,t$. On the
support $|\lambda_3-1|\ll T^{-1}$, so $D_1\le\eta_0$ requires
\[
 |v\cosh Z+\sigma\xi\sinh Z
 -\sigma(A_0/B_0)(u\sqrt{1+t^2}-\omega t)|
 \ll(\eta_0+|v|/T)\cosh Z .
\]
This condition does not involve the two remaining variables $y$. On $Z\ge0$ multiply by $2\exp(-Z)$; the left side becomes the absolute
value of a quadratic polynomial in $\exp(-Z)$ with constant coefficient
$v+\sigma\xi$. On each interval $j\le Z\le j+1$, $j\ge0$ an integer, rescale
the argument to $\exp(j-Z)\in[e^{-1},1]$ without changing the constant
coefficient. A quadratic polynomial with constant coefficient $c\ne0$ is at
most $\eta$ in absolute value on a set of measure $O(\sqrt{\eta/|c|})$ in this
fixed interval. Indeed, if this set has measure $m>0$, choose three points in it
separated by at least $m/6$, by successively excluding intervals of radius
$m/6$, and interpolation at zero gives $|c|\ll\eta/m^2$. The logarithmic
measure is comparable on this interval. For $Z\le0$ the same argument uses
$v-\sigma\xi$.

For each sign put $\eta_k=2^k(1+|v|)/T$ for $k\ge0$, up to the first $k$ for
which $\eta_k$ exceeds all possible values of $D_1$, which are of polynomial
size. For $D_1\le\eta_0$ use the trivial bound for the radial gain, and on each
range $\eta_{k-1}<D_1\le\eta_k$ multiply the measure bound by
$O((T\eta_k)^{-1/2})$. Summing over the logarithmically many
intervals and dyadic ranges, the integrated gain in $Z$ is bounded, up to
$T^\ep$, by
\[
 T^{-1/2}\sum_{\pm}\sqrt{\frac{1+|v|}{|v\pm\xi|}} ,
\]
and the lines where a denominator vanishes may be ignored. The two logarithmic intervals in $y$ still have measure $O(T^{-2})$, since these conditions do not involve the two logarithms, so their volume
bound applies before the integration in $Z$.

We keep $\xi$ and $v$ fixed when we use the third condition. Since
$V/U_0=(1+\omega^2)/(1+\xi^2)$, it becomes
\[
 \log(1+u^2)-\log(1+\omega^2)
 =2\log(R_1/R_3)+\log(1+v^2)-\log(1+\xi^2)+O(T^{-1}),
\]
so the previous bound for the weighted area in the variables $u,\omega$ gives
$O(T^{-1}\log T)$ uniformly. The measure in $t$ contributes $O(\log T)$.
Finally
\[
 \int_{|\xi|\le T^{C_0}}\frac{\dd\xi}{\sqrt{1+\xi^2}\sqrt{|v\pm\xi|}}
 \ll_{C_0}\frac{\log(2T)}{\sqrt{1+|v|}} .
\]
For $|v|>2$ split at $|v\pm\xi|=|v|/2$; on the nearer part $|\xi|\ge|v|/2$ and
the singularity integrates to $O(\sqrt{|v|})$, and on the farther part we use
the logarithmic mass. For $|v|\le2$ split at distance one instead. The
remaining measure in $v$ is logarithmic. The three conditions and the kernel bound give
\begin{equation}\label{eq:radial}
 |I_c|\ll_* T^{-1/2}.
\end{equation}

\subsection{Summation over the two indices}
Extend $m,m'$ to positive real arguments in $I_c$. For $j\ge0$,
\[
 |\partial_m^j I_c|\ll_* (T^{-2}/c_1)^j ,
\]
and likewise for $m'$ with $c_3$. Indeed only the projection at $(3,4)$
depends on $m$, linearly through $\mathfrak b_3/\mathfrak b_4$, and it has size $\ll_* T R_1$
since $V\le D$; similarly $\mathfrak b_1/\mathfrak b_2$ gives the dependence on $m'$ of the
projection at $(1,2)$. A derivative of the kernel contributes a factor
$O(T/m)$ per order in the absolute bound: derivatives of order $j$ of $k_g$
in smooth local coordinates are $O_j(T^{(n-1)(n+2)/2+j})$ by spherical inversion, since
differentiating the integral over the compact group for a spherical function
gives a factor $O_j((1+\|t\|)^j)$ near the identity; logarithmic
differentiation of the first argument of the kernel in \eqref{eq:localized}
acts by diagonal translation, and the ratios $\lambda_j$ are monomials in $m,m'$.
The same compact support and volume bounds apply to these derivatives. The
factor $y(B)^{-\eta}$ is a monomial as well, and $j$ derivatives contribute
$O_j(m^{-j})$ relative to its size. Now $R_1\ll_* X/(T^3c_1)$ by the first
cut with $m,m'\asymp X$, so $TR_1/m\ll_* T^{-2}/c_1$, and since $R_1\gg1$ on
the support this also bounds $T/m$. The same holds with $R_3$ and $c_3$.

Insert nonnegative smooth functions equal to one on $\mathcal I$, supported
on intervals of length $O(J)$, with derivatives $O_j(J^{-j})$, and expand
the squared norm. If two first frequencies differ, their distance modulo one
is at least $1/(c_1\widetilde c_1)$. Each summation by parts in $m$ gives at
most a factor $\ll_* T^{-1+s}$ by the bounds for the derivatives, since
$\max(c_1,\widetilde c_1)\ll_* T^{1+s}$ and
$J^{-1}\ll_*T^{-2}/\max(c_1,\widetilde c_1)$ by the first cut: each finite
difference is an integral of a derivative over unit shifts, and division by
$|1-e(\theta-\widetilde\theta)|$ is at most a constant times the inverse
distance. If only the other frequencies differ, sum by parts in $m'$. Only moduli possible where $m,m'\asymp X$ are included. Take an integer $k_1$ with $k_1(1-s)>5+4s$.
After $k_1$ steps, \eqref{eq:fourfreq} bounds the terms of the squared norm
with unequal frequencies by
\[
 \ll_* J^2(T^{-1+s})^{k_1}(T^{2+3s})^2
 =J^2 T^{4+6s-k_1(1-s)}\ll J^2T^{-1+2s}.
\]
For equal frequencies apply \eqref{eq:radial} to both factors
and the squared sum in \eqref{eq:fourfreq}, which gives $\ll_*J^2
T^{-1+2s}$. This proves \eqref{eq:longbound}.

\subsection{Refined character sums for the long Weyl element}\label{sec:weil4}

\begin{proposition}\label{prop:weil4}
Let $1<s<2$ and $T^{7/2}\le X\le 2T^{4+s}$. For an
interval $\mathcal I\subset[X/2,2X]$ of length $O(J)$ with $J=XT^{-1+\ep_1}$,
\begin{align}
 \left(\frac1X\sum_{X/2\le m\le 2X}|E(m,m)|^2\right)^{1/2}
 &\ll_* T^{1/2+s}(1+T^{s-1})^{1/2},\label{eq:one4}\\
 \left(\sum_{m,m'\in\mathcal I\cap\Z}|E(m,m')|^2\right)^{1/2}
 &\ll_* J T^{-1/2+s/2}.\label{eq:two4}
\end{align}
\end{proposition}

\subsubsection{Local sums at prescribed frequencies}
Fix all signs. By \eqref{eq:cut}, $c_1,c_3\ll_*T^{1+s}$ and
$h=c_2\ll_*T^s$. The permutations $3412,3421,4312$ are impossible by the
determinant conditions shown above, since $h\ll_* T^s$ and
$m,m'\gg T^{7/2}$. For
$4321$ denote the normalized real integral by $I_c(m,m')$, $c=(c_1,h,c_3)$.
We use
\begin{align}
 |I_c|&\ll_*T^{-1/2},\label{eq:real4}\\
 |\partial_m^j\partial_{m'}^k I_c|
 &\ll_{*,j,k} (T^{-2}/c_1)^j(T^{-2}/c_3)^k
 \qquad(j+k\ge1).\label{eq:der4}
\end{align}
These follow from \eqref{eq:radial} and the differentiation argument above, which need only polynomial bounds. The two end projections depend
separately and linearly on the two indices, with derivatives
$O_*(T^{-2}/c_1)$ and $O_*(T^{-2}/c_3)$. Each logarithmic differentiation of
an argument of the kernel gives a factor $O(T)$ under the absolute bound for
the integral, also for mixed derivatives, by the same formula on the compact
group. The end cuts give $c_i\ll_*X/T^3$ for $i=1,3$, which absorbs $T/X$ in
either bound. Consequently these estimates hold for $1<s<2$.

The integral representative is
\[
 \begin{pmatrix}\Pi_1 H&G+\Pi_1 H \Pi_2\\ H&H \Pi_2\end{pmatrix},\qquad G_0=hG ,
\]
with $H,G_0$ integral two by two matrices of determinant $\pm h$,
$H_{21}=\pm c_1$ and $(G_0)_{21}=\pm c_3$, and with the rational upper
off-block matrices $\Pi_1,\Pi_2$ taken modulo integral matrices. For given
$H,G_0$ the choices are in bijection with the isomorphisms
\[
 \Pi_1:\Z^2/H\Z^2\ \longrightarrow\
 (G\Z^2+\Z^2)/\Z^2,\qquad \Pi_1(H\Pi_2)=-G\bmod\Z^2.
\]
Indeed the congruence and the integrality of $\Pi_1H$ and $H\Pi_2$ force this
map to be surjective, and both groups have order $h$. Conversely, choosing
integral columns of $H\Pi_2$ in the inverse images of the two columns of $-G$
determines $\Pi_2$ modulo integers and satisfies all integrality conditions.
Denote the common first Smith invariant by $g$, so $g^2\mid h$. The number of
isomorphisms is at most $g^2h$, by counting endomorphisms of the domain, of
type $(g,h/g)$.

Choose frequencies $H_{11}/c_1=a_1/q_1$ and $(G_0)_{22}/c_3=a_3/q_3$ modulo
one, in lowest terms, with $q_i=1$ at zero, and put $t_i=c_i/q_i$ for
$i=1,3$. The determinants imply $t_i\mid h$ and $g\mid t_i$. With signs
absorbed into fixed nonzero integers $l_i,d_i,r_i$ the phase is
\begin{equation}\label{eq:ph4}
 e\left(l_1m\frac{a_1}{q_1}+l_3m'\frac{a_3}{q_3}
       +d_1\frac{H_{22}}{c_1}+d_3\frac{(G_0)_{11}}{c_3}
       +r_1(\Pi_1)_{21}+r_3(\Pi_2)_{21}\right),
\end{equation}
because in each two by two block the two in-block coordinates are the upper
left and lower right entries divided by the lower left entry, and the middle
simple roots give the two off-block entries shown. Once the frequencies are
prescribed, $H_{22}/g$ runs through a complete residue system modulo $c_1/g$
subject to
\[
 (H_{11}/g)(H_{22}/g)\equiv \det H/g^2\pmod{c_1/g},
\]
which has at most $t_1/g$ solutions, since $\gcd(H_{11}/g,c_1/g)=t_1/g$. The
other determinant gives at most $t_3/g$ choices, and both upper right entries
are then fixed. Thus after division by $c_1hc_3$ the absolute count at fixed
$g$ is at most $1/(q_1q_3)$.

Write $C=|d_1d_3r_1r_3|$ and $[m]_v=\prod_{p\mid v}p^{v_p(m)}$ for positive
integers $m,v$. Let $B$ be the sum of the exponential of the last four terms
in \eqref{eq:ph4} over the representatives at fixed $h,t_i,a_i,q_i$, divided
by $c_1hc_3$. We prove
\begin{align}
 |B|&\ll_* (q_1q_3)^{-1}
       \left(\frac{[h]_{Cq_1q_3t_1t_3}}h\right)^{1/2},\label{eq:B4a}\\
 |B|&\ll_* (q_1q_3)^{-1} W(h),\qquad
 W(h)=\prod_{\substack{p\parallel h\\p\nmid Cq_1q_3}}p^{-1/2}.
 \label{eq:B4b}
\end{align}

The Chinese remainder theorem separates the determinant congruences and the
primary components of the two finite groups. To see that the sums are local,
note that changing $H_{11}$ by a multiple of $c_1$ is an upper unipotent row
operation on $H$, and changing $H_{22}$ by a multiple of $c_1$ an upper
unipotent column operation, after which the upper right entry changes as the
determinant requires. The same holds for $G_0$ and $c_3$. Over $\Z_p$, for any
such operation $H\mapsto A H B_1$, $G_0\mapsto D G_0 D_1$, the solutions
correspond under $\Pi_1\mapsto D \Pi_1 A^{-1}$, $\Pi_2\mapsto B_1^{-1}\Pi_2 D_1$,
and both lower left coordinates are unchanged. Thus the local sums depend only on the local residues, phases split into primary components, and the counts above hold prime by prime.

If $p^j\parallel h$ and $p\nmid Cc_1c_3$, the $p$-parts of the domain and
the range are cyclic of order $p^j$, generated by $e_1$ and $Ge_1$, because
$H^{-1}e_1$ and $Ge_1$ have second coordinates of exact denominator $p^j$
locally. For an isomorphism with $\Pi_1e_1=xGe_1$ the parameter $x$ runs
through the units modulo $p^j$, and $\Pi_2e_1=-x^{-1}H^{-1}e_1$ modulo integral
vectors locally. The two middle phases give a Kloosterman sum modulo $p^j$
with unit coefficients, and the Weil bound \cite[Corollary~11.12]{IK}
$|S(a,b;c)|\le\sigma_0(c)c^{1/2}(a,b,c)^{1/2}$, where $\sigma_0(c)$ is the number of
divisors, saves $p^{j/2}$ against the local absolute count up to divisor
factors. This proves \eqref{eq:B4a}, including the sum over $g$, since
$g^2\mid h$.

For \eqref{eq:B4b} it suffices to treat $p\parallel h$ with $p\nmid Cq_1q_3$
and $p\mid t_1t_3$; then $p\nmid g$, and $H,G_0$ have rank one modulo $p$.
As the isomorphism varies, $h\Pi_1$ modulo $p$ runs through the nonzero maps
with kernel the column space of $H$ and image the column space of $G_0$, and
$h\Pi_2$ has image the kernel of $H$ and kernel the kernel of $G_0$, since
$\Pi_2$ is obtained by composing $G$ with the inverse isomorphism and then
$-H^{-1}$ on the quotient. Thus the two matrices vary by reciprocal unit
scalars. The lower left entry of $h\Pi_1$ is nonzero exactly when both
bottom rows are nonzero, and that of $h\Pi_2$ exactly when both first columns
are nonzero. If $p\mid t_1$ alone, the first column of $H$ vanishes and the
bottom row of $G_0$ does not. Unless $H_{22}\equiv0\bmod p$, the middle sum is a
sum over units of one nontrivial additive character, of absolute value one.
The exception is one of the $p$ choices of $H_{22}$, since $p\parallel c_1$ and
the determinant condition is automatic modulo $p$, and its absolute count is
at most $p$; this saves a factor $p/2$. If $p\mid t_3$ alone, the bottom row
of $G_0$ vanishes and the first column of $H$ does not, and the same argument
uses $(G_0)_{11}$ and $h\Pi_2$. If $p\mid(t_1,t_3)$, both middle coordinates
vanish locally and all $p$ choices of $H_{22}$ occur with the same
multiplicity (the Smith types are cyclic locally, since $p\parallel h$), and
their sum vanishes by the primitive character with coefficient $d_1$ in
\eqref{eq:ph4}. This proves \eqref{eq:B4b}.

We also use, uniformly for $1\le D\le T^{O(1)}$,
\begin{equation}\label{eq:small4}
 \sum_{d\ll_*T^s}\frac{[d]_D}{d}\ll_*1,\qquad
 \sum_{h\ll_*T^s}W(h)^2\le\sum_{h\ll_*T^s}W(h)\ll_*T^{s/2},
\end{equation}
with ranges enlarged as at the cuts. For every $\ep>0$ the number of integers
up to a fixed power of $T$ supported on the primes dividing $D$ is
$O_\ep(T^\ep)$, by Rankin's trick with a small $\theta>0$: the count is at
most the upper endpoint to the power $\theta$ times
$\prod_{p\mid D}(1-p^{-\theta})^{-1}\ll_\theta D^\theta$, comparing each factor
for large $p$ with $p^\theta$. Separating the part supported on these primes
and summing the reciprocal of the rest gives the first bound. For the
second, write $h$ as the product of its part supported on the primes of
$Cq_1q_3$, a squarefull integer and a squarefree integer; the last factor
contributes its inverse square root, and the sum of $b^{-1/2}$ over
squarefull $b$ of polynomial size is $\ll_*1$, by writing $b=x^2y^3$ with $y$
squarefree.

\subsubsection{Orthogonality in the numerators}
Group the frequencies by dyadic ranges $q_i\asymp R_i$, $1\le R_i\ll_*T^{1+s}$. For
each pair of frequencies put
\[
 F_{a_1,q_1,a_3,q_3}(m,m')
 =\sum_{h,t_1,t_3} B I_c(m,m'),
\]
where $h\ll_*T^s$, $t_i\mid h$, $c_i=q_i t_i\ll_*T^{1+s}$, and the end cuts
$c_i\ll_* X/T^3$ are imposed in the form $c_i\le T^{\ep}X/T^3$, with the factor $T^{\ep}$ large enough for all supports considered. These ranges do not
depend on $m,m'$ or on the numerators $a_1,a_3$. Write
$\sum_{\rm freq}$ for the sum over both denominators in the given dyadic
ranges and their reduced numerators, counting the single class at modulus
one. Pointwise for $m,m'\asymp X$, with $R=\max(R_1,R_3)$ and $r=\min(R_1,R_3)$,
\begin{equation}\label{eq:F4}
 \sum_{\rm freq}|F_{a_1,q_1,a_3,q_3}|^2
 \ll_* T^{-1}\min\left\{T^s,\ \frac{T^{2+2s}}{Rr},\
               \frac{T^{2s}}{R}+\frac{T^{1+3s/2}}{R}\right\}.
\end{equation}
The first bound follows from \eqref{eq:B4b}, \eqref{eq:small4} and
\eqref{eq:real4}, since there are $O_*(1)$ choices of divisors for each $h$
and $O(R_i^2)$ fractions in each range.

Expand the square, with primes on $h',t_i'$ for the second tuple, and put
\[
 D_i=h(t_i')^2-h't_i^2,\qquad q_i'=q_i/[q_i]_{hh'}.
\]
At the primes of $q_1'$ the determinant gives
$H_{22}\equiv \pm(h/t_1)\bar a_1\bmod q_1'$ and the middle phases are trivial,
so the part of the phase with coefficient $d_1$ there is
\[
 e\left(\frac{\pm d_1 h\bar a_1\overline{t_1}^{\,2}
                 \overline{(q_1/q_1')}}{q_1'}\right),
\]
with inverses modulo $q_1'$, and the other end has the same formula with the
index three. By the locality proved above, the remaining local factors do not
depend on the classes $a_i\bmod q_i'$, and the signs on $h$ agree for the two
tuples because all signs were fixed before grouping. Holding the
complementary components fixed, the sum of the product of the phases over
the reduced numerators modulo $q_i'$ is a Ramanujan sum bounded by
$\gcd(q_i',d_i D_i)$. Thus after summing over the numerators and using
\eqref{eq:real4}, the expanded square is bounded by
\begin{equation}\label{eq:Z4}
 \ll_*\frac{T^{-1}}{Rr}
 \sum_{q_1,q_3}\sum_{h,t_1,t_3,h',t_1',t_3'}
 w(h,t_1,t_3)\,w(h',t_1',t_3')
 \prod_{i=1,3}\frac{\gcd(q_i',d_iD_i)}{q_i'},
\end{equation}
where we may take $w=W(h)$ or $w=([h]_{Cq_1q_3t_1t_3}/h)^{1/2}$, by the local
proofs of \eqref{eq:B4a}--\eqref{eq:B4b}; both weights are at most one. When
$D_i\ne0$ the corresponding quotient of gcds sums to $O_*(1)$ over $q_i$ with
the two tuples fixed, since the part of $q_i$ supported on $hh'$ has $O_*(1)$
possibilities and
\[
 \sum_{q\ll_*T^{1+s}}\frac{\gcd(q,d_iD_i)}q
 \le\sum_{b\mid |d_iD_i|}\sum_{j\ll_*T^{1+s}/b}\frac1j\ll_*1 .
\]

For the bound $T^{2+2s}/(Rr)$ we show that the sum after the prefactor in
\eqref{eq:Z4} is $\ll_* T^{2+2s}$. When both differences are nonzero it is
$\ll_* T^{2s}$ by the preceding observation. If exactly one difference
vanishes, $hh'$ is a square, and writing $h=d k^2$, $h'=d(k')^2$ with $d$
squarefree gives $O_*(T^s)$ possibilities by harmonic summation over $d$, so
this part is $\ll_*T^{1+2s}$. When both vanish write instead
\[
 h=d k^2,\qquad h'=d(k')^2,\qquad
 (k,k')=1,\qquad t_i=k u_i,\quad t_i'=k' u_i,
\]
with $d$ arbitrary, by reducing the common ratio $t_i/t_i'$. The bounds at
the cuts allow the insertion of the majorant
$O_*(T^{2+2s}/(q_1 q_3 k k' u_1 u_3))$ for one, by multiplying $q_1t_1\ll_*T^{1+s}$ and
$q_3t_3'\ll_*T^{1+s}$. For the second choice of $w$ the product of weights is at
most $[d]_{Cq_1q_3kk'u_1u_3}/d$, since removing all primes of the subscript
leaves the same part of $d$ in $h$ and $h'$. Applying \eqref{eq:small4} in $d$
and summing the six reciprocal weights proves the second bound in
\eqref{eq:F4}.

For the last bound choose $i$ with $R_i=R$. If $D_i\ne0$ the sum in
\eqref{eq:Z4} after the prefactor is $\ll_*T^{2s}r$, by summing over $q_i$ and
using the trivial bound on the other side. If $D_i=0$, fix both
denominators. Given $h,t_1,t_3$ there are $O_*(T^{1+s}/R)$ choices of $t_i'$, since
$q_i t_i'\ll_*T^{1+s}$, each determining $h'$ and leaving $O_*(1)$ choices of
divisors, and the reverse bound is the same. Taking $w=W(h)$ and using
$2W(h)W(h')\le W(h)^2+W(h')^2$ with \eqref{eq:small4} bounds this contribution
for each pair of denominators by $O_*(T^{1+3s/2}/R)$. Summing over $O(Rr)$
pairs proves \eqref{eq:F4}.

\subsubsection{The two frequency counts}
On the given dyadic block write the sum as
\[
 \sum_{\rm freq}
 e(l_1m a_1/q_1+l_3m'a_3/q_3)
 F_{a_1,q_1,a_3,q_3}(m,m').
\]
For either square insert smooth nonnegative functions of length $O(X)$ and $O(J)$, with derivatives of order $j$ bounded by a constant times the inverse length to the power $j$, on ranges where the variables stay comparable to $X$.
In the two-variable square only pairs whose frequencies in each variable are
within $T^{-2+\ep}/R_i$ modulo one need be kept. In the diagonal square only
combined frequencies $l_1a_1/q_1+l_3a_3/q_3$ within $T^{-2+\ep}/r$ of one
another modulo one need be kept. Indeed, after expanding the amplitudes into
their summands, \eqref{eq:der4} applies to each factor, on the diagonal with
the binomial expansion of $(\partial_m+\partial_{m'})^j$, and the derivatives
of the smooth functions satisfy the same bounds, since $T/X\ll_*T^{-2}/c_i$.
A finite difference is an integral of a derivative over a unit shift, so
summation by parts for a larger difference of frequencies saves a factor
$T^{-\ep}$ per step, apart from the allowed small losses. Since everything is polynomially bounded, enough steps give an error of an arbitrarily small power of $T$. For the pairs kept we
apply $2|F\widetilde F|\le |F|^2+|\widetilde F|^2$ pointwise, so the mean
square is bounded by \eqref{eq:F4} times the largest number of neighbors,
with this error.

For the diagonal enlarge the reduced numerator classes to all
classes. On $(\Z/q_1\Z)\times(\Z/q_3\Z)$ the map to
$l_1a_1/q_1+l_3a_3/q_3$ modulo one is a homomorphism with image
of order $L_0=\lcm(q_1/(q_1,l_1),q_3/(q_3,l_3))$. Each fiber has
size $q_1q_3/L_0\ll_{l_1,l_3}(q_1,q_3)$. Hence an arc of length
$O(T^{-2+\ep}/r)$ contains at most
\[
 O_{L,L'}\big((q_1,q_3)+T^{-2+\ep}q_1q_3/r\big)
\]
of the original pairs.
To see the fiber bound, put $d_i=(q_i,l_i)$. The image is generated by the
two fractions with reduced denominators $q_i/d_i$, and each fiber has size
$d_1d_3(q_1/d_1,q_3/d_3)$. An arc of length $\ell$ meets $O(1+L_0\ell)$
points of the image. Summing the gcd by its divisor expansion bounds the number of
neighbors by $\ll_*Rr(1+T^{s-1})$, and the second bound in \eqref{eq:F4} proves
\eqref{eq:one4}.

For the two-variable square, the fractions at either end are separated by
$\gg R_i^{-2}$ modulo one, and multiplication by a fixed nonzero integer uses
at most a fixed number of arcs of preimages, so the multiplicity is
$\ll_* (1+R/T^2)(1+r/T^2)$. When $R\le T^2$ we use the first bound in
\eqref{eq:F4}. When $r\ge T^2$ the second gives the mean square
$\ll_*T^{-3+2s}\le T^{-1+s}$ up to the allowed loss, because
$s\le 2$. For $r\le T^2\le R$ the last bound gives
\[
 \ll_* T^{-1}(T^{2s-2}+T^{3s/2-1})\ll_* T^{-1+s} .
\]
Multiplying by $J^2$ proves \eqref{eq:two4}. The dyadic decompositions lose only powers of $\log T$.

\subsection{The diagonal for hooks}
Here $s=4\delta_4<1/4$. Let $M=N$ be the index
of the hook $(j-k,1^k)$ at $p$, with $p^j\le2T^{4+s}$. Single end cuts are excluded as after \eqref{eq:cut}, and $w_*$ is treated by the bound for its real integral in Section~\ref{sec:geometry} and
\eqref{eq:arith}, which need only polynomial bounds on the indices and
moduli. At cut two we need
$T^4\ll_* M_1M_2^2M_3$. For $k=0,1,2,3$ the indices are respectively
\[
 (p^j,1,1),\quad(p^{j-2},p,1),\quad(p^{j-3},1,p),\quad(p^{j-4},1,1).
\]
Except for $j=2,k=1$ we have $T\ll_*M_1/M_3$. For $k=1$, $j\ge3$ use
$(j-2)/j\ge1/3$. For $k=2$ use $p^{j-2}\gg T^{4-\ep}$ and $p^j\le2T^{4+s}$,
whence $p^2\ll_*T^s$ and $p^{j-4}\gg T^{4-s-\ep}$ for every fixed small
$\ep>0$ after adjusting the box. The cases $k=0,3$ follow at once from the
middle cut. Thus the same three permutations are excluded as before, since
$c_2\ll_*T^s$. For $4321$ the bounds $R_2\ll_*T^s/c_2$ and $R_i\ll_*T^{1+s}/c_i$
for $i=1,3$ persist by \eqref{eq:cut}. The second bound in
\eqref{eq:fourfreq}, with the formal fractions for $l=l'=1$, and the
absolute bound $\ll_*1$ for the integral give $\ll_*T^{2+3s}=o(T^3)$.

For $j=2$, $k=1$ the end cuts are impossible, since $p\ll T^{2+s}$ and their
factor is $p$. Only $3412$ remains, with $c_1=c_3=t$ and $c_2=t^2$ by
\eqref{eq:compat}. In the block description above $A_R=B_R=I$, and $H,G_0$
are $tB_L,tA_L$ up to column signs. The two left coordinates have at most
$t^2$ choices together, and at most $c_2^2$ choices remain for
$\Pi_1,\Pi_2$ by the argument with isomorphisms, since $g^2\le c_2$; thus
there are at most $c_2^3$ representatives for each sign. The scaled unipotent
matrix is $\left(\begin{smallmatrix}I&Z\\0&I\end{smallmatrix}\right)$ with
$\det(I+ZZ^t)^{1/2}\ll_* T^s/c_2$ by the middle cut, so all four entries are
$\ll_*T^s/c_2$. The same Jacobian identity holds, with the pivot rows for
each volume, all at least one by the pivot minors. At fixed $Z,y_1,y_3$ the
middle condition confines $\log y_2$ to an interval of length $O(T^{-1})$,
since $R_2$ has slope $-2$ in logarithms. With the kernel and the other
logarithmic intervals this gives $\ll_*T^2(T^s/c_2)^4$ for each integral, and
summing with the weight $1/(c_1c_2c_3)=c_2^{-2}$ gives
$\ll_*T^{2+4s}\sum_{t\ge1}t^{-6}=o(T^3)$, since $4s<1$.

The identity term is $O(T^3)$ by \eqref{eq:J}, so, uniformly for these hooks,
\begin{equation}\label{eq:hookwide}
 T^{-3}\int_{\rm sp}|A_\pi(\mathbf1)|^2|\chi_M(\pi)|^2
       |g(\mu/T)|^2J_T(\mu)\dd\pi\ll_g1 .
\end{equation}

\section{Spectral limits and prime sums}\label{sec:reduce}
This section deduces from the localized Kuznetsov formula the limiting
distribution of the family, mean values of prime sums, and the large sieve
in short intervals required by the explicit formula.

\subsection{The full limit and the proper Levi subgroups}
Let $P$ be a polynomial in Schur characters and their conjugates at finitely
many fixed primes. Since conjugation acts by duality, the character ring of $\SU(n)$ makes
$P$ a finite linear combination of characters $\chi_L$. Its constant
coefficient $P_0$ is the integral of $P$ against independent Haar measures on
$\SU(n)$ at these primes. For positivity we require $P\ge0$ on the compact set of possible local parameters
given by \eqref{eq:sat}, unitarity and determinant one. In particular,
at a fixed prime $p$ determinant one and the upper bound in \eqref{eq:sat}
give the lower bound $p^{-(n-1)(1/2-\theta_n)}$ on each modulus.
Squares of absolute values of polynomials qualify.

On the full spectrum put
\[
 \dd\nu_T=T^{1-n}|A_\pi(\mathbf1)|^2 J_T(\mu)\dd\pi.
\]
For each fixed $g\in\mathcal P$,
\begin{equation}\label{eq:full}
 \int P |g(\mu/T)|^2\dd\nu_T\ \longrightarrow\
 P_0\int |g(\ii t)|^2 j(t)\dd\omega_\infty(t),
\end{equation}
by \eqref{eq:localized} for fixed indices, \eqref{eq:J} and
dominated convergence. The mass of $\|\Im\mu\|\le RT$, $R\ge1$, is $O(R^{n^2-1})$
uniformly for large $T$: use $g(\mu/(TR))$ with $g$ bounded away from zero
near the unit imaginary ball, the transform of a nonnegative function of
small support. At index one there are
no other cells even at scale $TR$, since their exclusion used only the box in
$y$ and a bounded spatial radius, and the upper bound in \eqref{eq:J} gives
the growth by scaling. Hence $g(\mu/T)$ may be replaced by $g(\ii\Im\mu/T)$ in
the limit, since the real parts are bounded and the derivatives in the strip
decay rapidly. Polarization and approximation give
\eqref{eq:full} with any invariant continuous compactly supported function
of $\Im\mu/T$ in place of the square. To see this, approximate smooth functions
in the Schwartz topology by smoothly cutting off their Fourier transforms and
symmetrizing. Products of two such approximations, with the other factor
equal to one on the support, give the convergence for smooth compactly supported functions.
The growth bound controls the tails, and continuous functions follow by uniform
approximation. At the
finite primes the character algebra separates unordered sets of parameters
by the elementary symmetric functions and is closed under conjugation, so the
Stone--Weierstrass theorem gives convergence for all continuous local
functions.

To see that the limit in \eqref{eq:full} is carried by the cusp forms,
fix a prime $p$. Let $\xi$ be a nonnegative continuous invariant cutoff
with compact regular support $K$ in the trace-zero hyperplane. Wherever
$\xi(\Im\mu/T)$ is nonzero the parameters are tempered at infinity.
Include the phases $z_j=p^{\mu_j}$, which there lie on the torus
$\mathbb T_0=\{z: |z_j|=1,\ \prod_j z_j=1\}$.
Test with a symmetric sum of Laurent monomials in $z$,
using two different multipliers as after \eqref{eq:kernel}; the extra factor
is an invariant sum of exponentials of fixed type, and for fixed finite
indices all nonidentity cells are absent. In the identity integral a monomial
with exponent vector $m$ contributes the oscillation
$\exp(\ii T\log p\, m\cdot t)$, and the other densities converge in $L^1$ by
\eqref{eq:J} and the Schwartz bound, so the Riemann--Lebesgue lemma removes
this term unless all entries of $m$ are equal, when the monomial is one.
The same approximation applies, since fixed exponentials are bounded on the
strip. The surviving monomials give exactly the Haar integrals on
$\mathbb T_0$.

More precisely, let $\mathcal S$ be a finite set of primes containing $p$
and let $K_q$ be the compact set of tuples at $q\in\mathcal S$ with the
modulus bounds above, product one, and conjugate multiset equal to the
reciprocal multiset. Push forward $\xi(\Im\mu/T)\dd\nu_T$ by the scaled
archimedean coordinates, the phases at $p$, and the finite parameter
multisets to
\begin{equation}\label{eq:joint-quotient}
 (K/S_n)\times(\mathbb T_0/S_n)\times\prod_{q\in\mathcal S}(K_q/S_n),
\end{equation}
where the symmetric group $S_n$ acts separately in each factor.
The tests just considered give convergence on products of invariant
archimedean tests, symmetric Laurent polynomials in $z$, and finite
characters. These product tests span a conjugation-closed algebra
containing constants on the compact product and separating its points,
so the Stone--Weierstrass theorem yields weak convergence there. The limit
is the product of the image of $\xi(t)j(t)\dd\omega_\infty(t)$ on $K/S_n$,
the image of torus Haar measure on $\mathbb T_0/S_n$, and the laws of the
unordered eigenvalues of independent Haar matrices in $\SU(n)$ at the
primes in $\mathcal S$.

For a proper inducing block of size $k$, the product of its $k$ finite
parameters is $p^{\pm\sum_{j\in B}\mu_j}$ for the corresponding block $B$ at
infinity. Indeed, remove the unitary scalar twist so that the archimedean
parameters of the block sum to zero. Its central character is then
trivial on positive reals. The principal-idele relation at a rational
prime $p$ and the unramified character values on units away from $p$
give central value one at $p$ as well. Restoring the twist proves the
block product relation, with the inverse in reciprocal Satake conventions.
Hence all proper inductions lie in the union, over $0<k<n$ and
$k$-element subsets $B,C$, of the closed sets
$\prod_{l\in C}\al_l(p)=(\prod_{j\in B}z_j)^{\pm1}$. For fixed finite
parameters each has measure zero on the torus, since a proper nonempty subset
defines a nontrivial character. The union is invariant under separate
permutations, so its image is a closed set in \eqref{eq:joint-quotient} and
has limiting measure zero by the product law. The closed-set upper bound
for this weak convergence shows that the proper inductions have mass $o(1)$
on any compact regular set, by choosing $\xi\ge1$ there.

Using \eqref{eq:global}, \eqref{eq:J} and $h/j$, bounded and continuous on
the regular support, we obtain in each sector
\begin{align}
 T^{-(n-1)(n+2)/2}\sum_F h(t/T)P(F)/\Ld
 &\longrightarrow n2^{1-n}P_0\int h\dd\omega_\infty,\label{eq:harm}\\
 \E_h P&\longrightarrow P_0,\qquad
 \E_h \Ld\longrightarrow \zeta(2)\cdots\zeta(n),\label{eq:mass}
\end{align}
the last by dividing \eqref{eq:weyl} by \eqref{eq:harm} at $P=1$; the same
holds after adding the sectors.

\subsection{Prime weights and a variance}
For fixed $0<u<v$ put
\[
 B_\pi(u,v)=\sum_{T^u<p\le T^v}\frac{|\la_\pi(p)|^2}{p}.
\]
Uniformly on the whole contributing spectrum,
\begin{equation}\label{eq:det}
 B_\pi(u,v)\ll_{n,u,v}1+\frac{\log(2+\|\Im\mu\|)}{\log T}.
\end{equation}
For a proper induction write its inducing data as unitary scalar twists
of centered unitary cuspidal blocks $\pi_j$. For a cuspidal term $F$ take
$F$ itself as the single centered block of degree $n$. At each prime the
scalar twists act on the block traces by factors of modulus one, so
Cauchy--Schwarz gives $|\la_\pi(p)|^2\le n\sum_j|\la_{\pi_j}(p)|^2$.
Centering subtracts the mean of the imaginary parts in a block, as an
imaginary scalar, leaving the real exponents unchanged and giving
imaginary parts $O_n(1+\|\Im\mu\|)$.

Let $R_j(s)=L(s,\pi_j\times\widetilde\pi_j)$ be the finite self-pair of a
centered block. For every real $1<\sigma\le2$ we have
\begin{equation}\label{eq:block-logderivative}
\begin{aligned}
 0\le -\frac{R_j'}{R_j}(\sigma)
 &=\sum_p\sum_{k\ge1}(\log p)p^{-k\sigma}
     \left|\sum_\ell\alpha_{\ell,\pi_j}(p)^k\right|^2\\
 &\le (\sigma-1)^{-1}+\sigma^{-1}+O_n(\log(2+\|\Im\mu\|)).
\end{aligned}
\end{equation}
Unitarity makes the dual Satake multiset the conjugate multiset. The
absolutely convergent Euler logarithm for $\Re s>1$ has coefficients
$|\sum_\ell\alpha_{\ell,\pi_j}(p)^k|^2/k$ at $p^k$, so differentiation
gives the nonnegative series in \eqref{eq:block-logderivative}. Let $G_j(s)$
be the archimedean factor of $R_j(s)$; its finite conductor is one. The
function $s(s-1)G_j(s)R_j(s)$ is entire of order at most one, with the
conjugated functional equation about $1/2$ and all zeros in the closed
strip $0\le\Re s\le1$. These are the diagonal cuspidal properties in
\cite[\S0 and \S\S8--9]{JPSS}, \cite[Theorem~(5.3)]{JS81}, and
\cite[\S3.2, (3.5)--(3.11)]{HT}.
To compute its real logarithmic derivative at $\sigma>1$, center the
Hadamard product at $1/2$ and remove the central zero. The functional
equation makes the real part of the linear coefficient in the exponential
zero. For a shifted noncentral zero $z$, the real parts of the compensating
terms $1/z$ converge absolutely since $|\Re z|\le1/2$ and
$\sum_{|z|>1}|z|^{-2}<\infty$. They cancel in pairs under $z\mapsto-\bar z$.
Reinserting the central zero, the real derivative is the sum of
$\Re(\sigma-\rho)^{-1}$ over the zeros $\rho$ in the original coordinates,
and is nonnegative. Undoing the two pole factors and the completion gives
the upper bound $(\sigma-1)^{-1}+\sigma^{-1}+\Re(G_j'/G_j)(\sigma)$.
Each tensor $\Gamma_{\R}$ argument adds to $\sigma$ two inducing exponents,
one from the block and one from its dual, and a nonnegative parity shift.
Its real part is at least $\sigma-1+2\theta_n$ by \eqref{eq:sat} and is
bounded above for $\sigma\le2$. Its imaginary part is
$O_n(1+\|\Im\mu\|)$, so Stirling's formula, and continuity on compact sets
in the right half-plane, give the error term in \eqref{eq:block-logderivative}.
For a degree-one unitary block the self-pair is $\zeta(s)$ and the same
argument uses its pole-removed completion.

To prove \eqref{eq:det}, take only the $k=1$ terms of
\eqref{eq:block-logderivative} at $\sigma=1+1/\log T$. On the given primes
$p^{1-\sigma}\ge e^{-v}$ and $\log p\ge u\log T$; the blockwise bound and
Cauchy--Schwarz give the claim.

Fix $g\in\mathcal P$, positive integral vectors $L,L'$ and $0<w<2\fa_1$. Below, $\sum'$ restricts $m$ to squarefree integers coprime to all entries of
$L$ and $L'$. For a sufficiently small
localization exponent there is $\eta>0$ such that
\begin{equation}\label{eq:avdiag}
 \frac1{T^{n-1}}\sum_{m\le T^w}'
 \frac{\left|\mathcal O_{L(m,1,\ldots,1),\,L'(m,1,\ldots,1)}
                 (\mathcal K_g)\right|}{m}\ll T^{-\eta}.
\end{equation}
For $n\ge5$ take $\max(0,w-2\fa)<s<1$ in
Proposition~\ref{prop:extendedtrace}; the reciprocal weights sum to
$O(\log T)$. For $n=4$ use \eqref{eq:off} for
$m\le T^{7/2}$. Above it the single end cuts are excluded as in the proof of \eqref{eq:off},
and $w_*$ still contributes $O(T^{O_n(\delta)+\ep})$ for each term, since its
treatment requires only polynomial bounds. It remains to bound $E(m,m)$ by Proposition~\ref{prop:weil4}. If $w>7/2$ fix
$\max(1,w-4)<s<2$, which is possible since $w<6$. Partition
$T^{7/2}<m\le T^w$ into $O(\log T)$ dyadic blocks $(X,2X]$, $X=2^j T^{7/2}$,
$j\ge0$, truncating the last one. By Cauchy--Schwarz and \eqref{eq:one4} each block contributes at most
\[
 T^{-3}\left(\sum_{m\asymp X}m^{-2}\right)^{1/2}
 \left(\sum_{m\asymp X}|E(m,m)|^2\right)^{1/2}
 \ll_* T^{-5/2+s}(1+T^{s-1})^{1/2}
 \ll_* T^{-3+3s/2},
\]
with a negative exponent. Choosing $\eta$ small enough for this, the other
cells, the allowed loss and the number of blocks proves \eqref{eq:avdiag}.

For $v<2\fa_1$, with $\delta$ sufficiently small in terms of $2\fa_1-v$,
\begin{equation}\label{eq:tilt}
 \E_h P B_F(u,v)\longrightarrow P_0\log(v/u).
\end{equation}
Indeed, for each such prime insert $\ol{\chi_L}|\la_\pi(p)|^2$ into
\eqref{eq:localized}, with indices $L(p,1,\ldots,1)$ and $(p,1,\ldots,1)$.
The diagonal occurs only for $L=\mathbf1$, since for large $T$ these primes
avoid the fixed indices. By \eqref{eq:avdiag} with $w=v$ and $L'=\mathbf1$
the total normalized error with weights $1/p$ is $O(T^{-\eta})$ for each fixed
$L$, and Mertens' theorem sums the diagonal. The extension of \eqref{eq:full} to $h/j$ still applies by \eqref{eq:det} and
polynomial growth, and the continuous spectrum contributes $o(1)$ by
\eqref{eq:det} and its vanishing mass.

For $0<\alpha<\fa_1$ and complex $b_p$ with $|b_p|\le1$ we also have
\begin{equation}\label{eq:var}
 \lim_{y\to\infty}\limsup_{T\to\infty}\sup_{|b_p|\le1}\E_h
 \left|\sum_{y<p\le T^\alpha}
 b_p\frac{|\la_F(p)|^2-1}{p}\right|^2=0 .
\end{equation}
Use one fixed $|g|^2$ bounded below on the scaled support and the full
positive measure, which dominates the harmonic average up to a constant by
\eqref{eq:J} and \eqref{eq:harm}. For $p\ne q$ we have
$|\la_\pi(p)\la_\pi(q)|^2=|\la_\pi(pq)|^2$ with $pq\le T^{2\alpha}$. In the
centered product the four identity terms cancel, and after multiplication by
$b_p\ol{b_q}/(pq)$ and summation the error from the product term is $O(T^{-\eta})$ by \eqref{eq:avdiag} with $w=2\alpha$ and
$L=L'=\mathbf1$, since each $m=pq$ is squarefree and occurs at most twice.
For the terms with one prime we have the pointwise estimate
\[
 \int |\la_\pi(p)|^2|g(\mu/T)|^2\dd\nu_T
 =T^{1-n}\int |g(\ii t/T)|^2J_T(\ii t)\dd\omega(t)
  +O(T^{1-n+O_n(\delta)+\ep}),
\]
because $p\le T^\alpha$ and $\alpha<\fa_1<2(n-2)$, so that \eqref{eq:off}
applies with $M=N=(p,1,\ldots,1)$. These errors sum to
$O(T^{1-n+O_n(\delta)+\ep}(1+\log\log T)^2)=o(1)$, and the constant term has
no error. For $p=q$ the pointwise estimate and
\eqref{eq:J} give a uniform bound for the full integral of $|\la_\pi(p)|^2$
with weight $|g|^2$. By \eqref{eq:sat} the fourth power is at most
$n^2p^{1-2\theta_n}|\la_\pi(p)|^2$, so its contribution and the constant
terms are $O_{n,g}(\sum_{p>y}p^{-1-2\theta_n})$. This proves \eqref{eq:var}.

\subsection{The large sieve in short intervals}
Let $Q_F=P(F)$ or $Q_F=P(F)B_F(u,v)$ with $\fa<u<v<2\fa_1$ in the latter
case. Assume $P\ge0$ and $P_0>0$, and write $\E_{h,Q} Z=\E_h(Q Z)/\E_h Q$ for a statistic $Z$.
Set $B=1$ in the first case, and in the second require
\[
 B=B_n(u,v)\coloneqq
 \begin{cases}
 (4+u/3-v)/4&n=4,\\
 X(v)/n&n\ge5
 \end{cases}
 \quad >0 ,
\]
where, for $n\ge5$ and $\fa<v<2\fa_1$, with $y=2\fa-v$,
\begin{equation}\label{eq:envelope}
 X(v)=\begin{cases}
 y&y\ge3,\\
 1+2y/3&0\le y\le3,\\
 1+y&-1<y<0.
 \end{cases}
\end{equation}
For $n=4$, $4B\le2\fa-v$, and for $n\ge5$, $X(v)\le\fa$; so $nb'<u$ with the
additional prime weight. For $0<b'<B$
choose $\ep>0$ sufficiently small in terms of $B-b'$ and, in the second case,
of $u-\fa$ and, when $n=4$, of the distances from $s$ to its bounds in the choice below.
For primes $p\le T^{nb'}$ outside the fixed set of primes of $P$, supported
in an interval of logarithmic length $O(T^{-1+\ep})$, we claim that uniformly in the
complex coefficients $z_p$
\begin{equation}\label{eq:short}
 \E_{h,Q}\left|\sum_p z_p\la_F(p)\right|^2
 \le(1+o(1))\sum_p|z_p|^2 .
\end{equation}
Since $\chi_{(p,1,\ldots,1)}=\ol{\la_F(p)}$, it suffices to prove this with
$\chi_{(p,1,\ldots,1)}$ and conjugated $z_p$.

For the square integrated over the full spectrum with weight $|g|^2$, expand $P$ in the characters $\ol{\chi_L}$. In the first case take $m=1$, and in
the second sum over primes $T^u<m\le T^v$ with weight $1/m$, so that $m>p$
since $nb'<u$. The two indices are $L(mp,1,\ldots,1)$ and
$(mp',1,\ldots,1)$, and the diagonal requires $p=p'$ and $L=\mathbf1$,
because the primes of $P$ are excluded. If $m=1$, then $p,p'\le T^{nb'}$
with $nb'<n\le2(n-2)$. For $n\ge5$ with a prime weight,
$mp,mp'\le T^{v+nb'}$; when $v+nb'<2\fa$ the first part of \eqref{eq:off}
applies, and the other terms are treated below by
Proposition~\ref{prop:extendedtrace}. For $n=4$ with a prime weight the same holds for the terms without cut two,
since the single end cuts remain impossible and $w_*$ needs only polynomial
size. For these terms apply
$2|z_pz_{p'}|\le|z_p|^2+|z_{p'}|^2$. Each row and column contains
$O(1+T^{nb'-1+\ep})$ primes by the support condition, and the sum of the
weights $1/m$ is bounded. After division by $T^{n-1}$ the relative error is
\[
 \ll T^{1-n+O_n(\delta)+\ep}(1+T^{nb'-1+\ep})=o(1),
\]
since $b'<1$, for small enough exponents.

For the remaining terms with a prime weight in rank $n\ge5$, write $x=nb'$
and $y=2\fa-v$. The case $x<y$ was just treated. If $x\ge y$, the condition
$x<X(v)$ implies
\[
 2(x-y)+(x-1)_+<2 ,
\]
since for $x\le1$ this reads $x<1+y$ and for $x\ge1$ it reads $x<1+2y/3$,
as \eqref{eq:envelope} shows (when $y\ge3$, $x\ge y$ cannot
occur). Choose $s$ with $\max(0,x-y)<s<1$ and $2s+(x-1)_+<2$. Since $m>p,p'$ and the three primes avoid the
fixed primes, $mp$ and $mp'$ are squarefree, coprime to the fixed indices,
comparable by the short interval, and at most $T^{2\fa+s}$. The bound \eqref{eq:xt-1},
the row bound above and the bounded sum of $1/m$ give the normalized error
\[
 O\left(T^{-2+2s+(x-1)_++O_n(\delta)+O(\ep)}\right)=o(1).
\]

Consider now the terms with cut two for $n=4$ with the prime weight. Since
$3<u<v<6$ and $b'<B_4(u,v)$, we can fix
\[
 \max(1,v+4b'-4)<s<u/3<2,
\]
because $u/3>1$ and $v+4b'<4+u/3$; thus $mp\le T^{v+4b'}<T^{4+s}$. Partition
the primes $m$ into $O(T\log T)$ intervals of logarithmic length at most
$1/T$; for $m$ in one of them all products $mp$ lie in an interval of
logarithmic length $O(T^{-1+\ep})$. If its largest product is at most
$T^{7/2}$, the middle cut is impossible by \eqref{eq:cut}. Otherwise choose a
product $X_0>T^{7/2}$ in the block; all products lie in an interval
of length $O(X_0T^{-1+\ep})$ in $[X_0/2,2X_0]$, so \eqref{eq:two4} applies
with $X_0$ in place of $X$, the chosen $s$, $L'=\mathbf1$ and $\ep_1=\ep$.
Write
\[
 H_m=\Big(\sum_{p,p'}|E(mp,mp')|^2\Big)^{1/2},
\]
over the support of the coefficients. The map
$(m,p,p')\mapsto(mp,mp')$ is injective, since $m$ is the larger prime factor
of both $mp$ and $mp'$, so for each block $\sum_m H_m^2\ll_* T^{5+3s}$ by
\eqref{eq:two4}, with the sum restricted to the block. For each $m$,
Cauchy--Schwarz bounds its quadratic form by $H_m\sum_p|z_p|^2$, and
Cauchy--Schwarz in $m$ bounds the total normalized error relative to
$\sum_p |z_p|^2$ by
\[
 T^{-3}\sum_m\frac{H_m}{m}
 \ll_* T^{-3}(T\log T)^{1/2}T^{5/2+3s/2}
           \Big(\sum_{m>T^u}m^{-2}\Big)^{1/2}
 \ll_* T^{(3s-u)/2}=o(1).
\]
Here the power loss is below $(u-3s)/2$, and the localization exponent and
$\ep$ are then taken small, also for the row bound.

The full diagonal is the integral in \eqref{eq:full} with constant $P_0$,
multiplied in the second case by $\log(v/u)+o(1)$, times $\sum |z_p|^2$. For
the leading constant after restriction to cusp forms, choose $g$ with
$|g(\ii t)|^2\ge h(t)/j(t)$ on the support of $h$ and
$\int |g(\ii t)|^2 j(t)\dd\omega_\infty(t)\le\int h\dd\omega_\infty+\eta'$
for a given $\eta'>0$: approximate $\sqrt{h/j}$ uniformly by a smooth
compactly supported function, add twice the error times a smooth function
equal to one on the support, and approximate in the Schwartz topology by a
Fourier cutoff, symmetrizing at each stage. Positivity on the full spectrum and \eqref{eq:J} bound the
cuspidal numerator, up to a factor $1+o(1)$, by this full quadratic form in
the normalization of \eqref{eq:harm}. Dividing by \eqref{eq:mass} or
\eqref{eq:tilt} and letting $\eta'\downarrow0$ proves \eqref{eq:short}.

For $j\ge2$ and $p^j\le 2T^{n(1+\delta_n)}$ we need
\begin{equation}\label{eq:hook}
 \E_{h,Q}\left|\sum_{l=1}^n\al_{l,F}(p)^j\right|^2\ll1 .
\end{equation}
By the Murnaghan--Nakayama rule for a single cycle, the power sum is the
alternating sum $\sum_{k}(-1)^k s_{(j-k,1^k)}$ over $0\le k\le\min(n-1,j-1)$,
and by unitarity each
character is the complex conjugate of the corresponding $\chi_M$. For
$n\ge5$, $n(1+\delta_n)\le 8n/7<2(n-2)$, so for large $T$ all these hooks are
of the second kind in \eqref{eq:off} for a fixed $\ep_0$ with $0<\ep_0<2(n-2)-8n/7$. For $n=4$
use \eqref{eq:hookwide}. A fixed majorant on the full spectrum bounds the harmonic second moment of each of the at
most $n$ characters. The factor $Q_F$ is bounded on the cuspidal support by
\eqref{eq:det} and compactness, and its expectation has a positive limit. This proves \eqref{eq:hook}.

\section{A sieve-weighted prime sum and its dual}\label{sec:sieve}
Following the method of Cantillo to separate the diagonal
\cite[Theorem~6.2.1 and \S6.4]{Can}, we subtract from the primes a short
sum of Ramanujan sums, estimate the contribution of $w_*$ to the difference
by the Riemann hypothesis for Dirichlet $L$-functions, and estimate the
subtracted sum by the functional equation.

Let $\tau=n\delta_n$ and $R=T^{9\tau/8}$, so that $\tau< n/7$. Here
$\ll_*$ allows a factor $T^\ep$ for every fixed $\ep>0$, with the localization
exponent and the exponent $\ep_1$ of the Fourier cutoff chosen small after
$\ep$ (and as in Section~\ref{sec:long} when $n=4$); these choices may depend
on $n$ but absorb no fixed power of $R$. Let $P\ge0$, $P_0>0$, be as in Section~\ref{sec:reduce}. Let $D$ be the product of the fixed
primes of $P$ ($D=1$ if there are none) and $w=D/\varphi(D)$, with $\varphi$
Euler's function. Let $c_d(m)=\sum_{j\bmod d,\ (j,d)=1}e(jm/d)$ be the
Ramanujan sum and $\mu$ the M\"obius function in divisor sums. Put
\begin{equation}\label{eq:sievemodel}
 \mathfrak s(m)=w\1_{(m,D)=1}\sum_{\substack{d\le R\\(d,D)=1}}
 \frac{\mu(d)c_d(m)}{\varphi(d)},\qquad
 \vartheta(m)=\1_{m\ {\rm prime}}\log m-\mathfrak s(m).
\end{equation}
By the Chinese remainder theorem $c_d$ is multiplicative in $d$, and
$c_p(m)=p\1_{p\mid m}-1$. For $m$ of polynomial size $\mathfrak s(m)\ll_*1$,
since $|c_d(m)|\le(d,m)$ for squarefree $d$ and
$\sum_{d\le R}(d,m)/d\le\sum_{l\mid m}\sum_{k\le R/l}1/k$. Also
\begin{equation}\label{eq:phisum}
 \sum_{\substack{d\le Y\\(d,D)=1}}\frac{\mu^2(d)}{\varphi(d)}
 =w^{-1}\log Y+O_D(1)\qquad(Y\ge1).
\end{equation}
Indeed the Dirichlet series is $\zeta(1+z)$ without the Euler factors at
primes of $D$, times the product over $p\nmid D$
of $1+(p^{-z}-p^{-2z})/(p(p-1))$, which is one at zero and converges
absolutely for $\Re z>-1/2$. Convolution with
$\sum_{m\le Y,(m,D)=1}1/m=w^{-1}\log Y+O_D(1)$ gives the claim, since the other
coefficients are absolutely summable with a logarithmic weight.

\subsection{The contribution of \texorpdfstring{$w_*$}{w*} to the prime sum}
Take $T^{n-\tau/16}\le X\le2T^{n+\tau}$ and put $H=X/T$. For fixed positive
integral vectors $L_0,L'_0$ put $M=L_0(m,1,\ldots,1)$ and
$N=L'_0(m',1,\ldots,1)$, and let $E_{w_*}(m,m')$ be the sum of the terms
of \eqref{eq:geom} for $w_*$ and $\mathcal K_g$ over all moduli and signs. We
prove
\begin{equation}\label{eq:center}
 \left|\sum_{m,m'\ge1}\vartheta(m)\vartheta(m')f(m)\ol{f(m')}\,
                E_{w_*}(m,m')\right|
 \ll H^2 T^{-33\tau/32}
\end{equation}
for continuously differentiable $f$ supported on
$|\log(m/X)|\le T^{-1+\ep_1}$ with $|f|\le1$ and $|mf'(m)|\le T^{1+\ep_1}$.

\subsubsection{Periods and nonunit coefficients}
Fix the signs. In $\gamma=x c^*w_*z$ the entries $\gamma_{n-1,1}=c_1x_{n-1,n}$
and $(\gamma^{-1})_{n-1,1}=-c_{n-1} z_{n-1,n}$ are integral, so $C=c_1$ and
$C'=c_{n-1}$ are periods of $S_{w_*}$ in $m$ and in $m'$. The matching
conditions involve only the middle simple roots and do not depend on $m,m'$.
Put $G_C(u)=\gcd(u,\rad C)^{1/2}$, where $\rad C$
is the product of the distinct primes dividing $C$. We claim that for some
nonnegative $\mathcal W(c)$ independent of $m,m'$,
\begin{equation}\label{eq:nonunit}
 \frac{|S_{w_*}(M,N;c)|}{\prod c_j}
 \le \mathcal W(c)G_C(m)G_{C'}(m'),\qquad
 \sum_{c_j\le T^{C_0}} \mathcal W(c)\ll_*1
\end{equation}
for each fixed $C_0$. At $l\nmid C$ one may replace $m$ by a unit, by the same calculation over
$\Z_l$, and likewise for $m'$ at $l\nmid C'$. At primes dividing the fixed indices use the unrestricted count
from the proof of \eqref{eq:arith}. At the other primes the valuations still form a progression. Set
$\mathcal W(c)=0$ on incompatible tuples; on compatible tuples use a local
factor $O_n((1+J)^{O_n(1)}/l)$ for $J>0$ and one for $J=0$. The weighted Euler
product in the proof of \eqref{eq:arith} gives the summability. With two
nonunit coefficients the two factors $G$ compensate for the unrestricted count, and
with none the earlier argument applies.

For exactly one nonunit coefficient we need a saving of $l^{1/2}$. In the
notation of \cite[Theorem~2 and (1.8)]{BM} used above, after a possible
reversal only one of $\psi_1,\psi'_1,\psi_{n-1},\psi'_{n-1}$ is a nonunit. If
$a_1>0$, the phase in $u_1$ is
$\psi_1\bar u_1/l^{a_1}+\psi_2 u_1\bar u_2/l^{a_2}$, which has a primitive
coefficient at the larger modulus unless $\psi_1$ is a nonunit and
$a_2<a_1$. In that case use the sum over $v_2$ with phase
\[
 \psi'_1 v_2/l^{a_1+\delta_0}
       +\psi_2 v_3\bar v_2/l^{a_2+\delta_0},
\]
whose first coefficient is primitive to its full modulus. In each case the
chosen complete sum, with repetitions, gives the saving by the Weil bound. If
$a_1=0$ and $j$ is the first index with $a_j>0$, unrestricted summation over
$u_{j-1}$ gives zero for $j<n-1$, since $\psi_j$ is a unit. For $j=n-1$ it
requires $\psi_{n-1}\bar u_{n-1}+l^{\delta_0}\psi'_{n-1}\equiv0\bmod
l^{a_{n-1}}$. If $\psi_{n-1}$ is a unit there is at most one such $u_{n-1}$,
and if it is a nonunit and $\delta_0=0$ there is none. In the remaining case
$a_2=0$, $b_2=b_3=\delta_0>0$, and the displayed sum over $v_2$ has a
primitive linear coefficient. Finally, if all $a_j=0$, then
$b_2=b_3=\delta_0>0$ and the inverse coefficient $\psi_2v_3$ is primitive.
This proves \eqref{eq:nonunit}.

\subsubsection{Differentiating the real integral}
Let $I_c(m,m')$ be the integral in \eqref{eq:geom} divided by $y(B)^\eta$,
extended to positive real indices in the given range. The bounds after \eqref{eq:cut} give
$c_j\le T^{O_n(1)}$, the end cuts give $C,C'\ll_* T^{1+\tau}$, and the volume
argument at $w_*$ gives
\[
 |I_c|\ll_*1,\qquad
 |m\partial_m I_c|\ll_* T^{2+\tau}/C,\qquad
 |m'\partial_{m'} I_c|\ll_* T^{2+\tau}/C'.
\]
A logarithmic derivative in the first variable of the kernel gives at most
a factor $T$ in \eqref{eq:kernel}: spherical inversion
bounds one spatial derivative of $k_g$ near the identity by $O_g(T^{(n-1)(n+2)/2+1})$,
since differentiating the integral over the compact group for a spherical
function gives a factor $O(1+\|t\|)$ there by the smoothness of the Iwasawa
projection, and in $k_g^\psi$ left diagonal differentiation at fixed $x,z$ acts by
such a derivative on the argument. The support volumes are unchanged, the logarithmic derivatives of
$y(B)^\eta$ are bounded, and differentiation under the integral is legitimate
by compact support.

At fixed $x,y$, changing $m$ scales all rows but the bottom one by the same
factor, and changing $m'$ scales only the top row after a common scalar is
removed. Thus the logarithmic Iwasawa diagonal coordinates of $Bw_*x\iota(y)$ have bounded
derivatives. In the first case the only varying simple phase coordinate is
the one at $(n-1,n)$, whose derivative equals itself, and whose modulus is
at most the ratio of the norms of the last two rows, hence at most
\[
 \frac{\mathfrak b_{n-1}d_{n-1}\sqrt{F_{n-1}}}{\mathfrak b_nd_1\sqrt{F_n}}
 \ll d_{n-1}\sqrt{F_n}\ll_* T^{2+\tau}/C ,
\]
since $1+u_{n-1}^2\le F_{n-1}$, $\sqrt{F_j}\asymp\sqrt{R_j}$ and
$\mathfrak b_n=C/\iota(N)_{11}$. In the second case the coordinate at $(1,2)$ is
bounded by the norm $\mathfrak b_1$ of the first row divided by the orthogonalized
length $\asymp\ell d_2$ of the second, which is $O_*(T^{2+\tau}/C')$ since
$\mathfrak b_1=\iota(M)_{11}/C'$. The same volume bound applied to these derivatives proves the estimates.

\subsubsection{Replacement in one variable}
Freeze the other variable and write $F(x)$ for $I_c$ times the corresponding
$f$ or $\bar f$. In either variable, with $C$ the arithmetic period, put
$U=T^{2+\tau}/C$ and $h_0=T^{-1+\ep_1}$. Then $|F|\ll_*1$ and
$|xF'(x)|\ll_* U$, since $T\ll_* U$. We show
\[
 \sum_{u\bmod C}G_C(u)
 \left|\sum_{m\equiv u\bmod C}\vartheta(m)F(m)
                 -b_C(u)\int_0^\infty F(x)\dd x\right|
 \ll_* HT^{-17\tau/16},
\]
with $b_C$ determined below.

The main coefficient for primes is $\1_{(u,C)=1}/\varphi(C)$. For the primitive character inducing $\xi$ we use the open-strip
zero theorem \cite[\texttt{LFunction\_eq\_zero\_re}]{Ser},
including the conductor-one character. For a fixed smooth cutoff
$\chi$ supported in $(1/2,2)$ and equal to one near one, the explicit
formula \cite[Theorem~5.11]{IK} gives for each character
$\xi\bmod C$ and real $t$
\begin{align*}
 &\sum_p(\log p)\xi(p)\chi(p/X)(p/X)^{\ii t}\\
 &\quad=\1_{\xi\ {\rm principal}}
 \int_0^\infty\chi(x/X)(x/X)^{\ii t}\dd x
 +O\big(\sqrt X\log^2(2CX(2+|t|))\big).
\end{align*}
Apply it first to the primitive character inducing $\xi$. A zero with ordinate $\gamma$ contributes $O(\sqrt X(1+|\gamma+t|)^{-3})$ by integration by parts, and each
unit interval contains $O(\log(2C(2+|\gamma|)))$ zeros. The left line of the contour shift can be at $-1/2$, where the functional
equation gives logarithmic growth, and the residue at zero is bounded. Prime powers contribute $O(\sqrt X\log^2 X)$, and primes dividing $C$
contribute $O(\log(2C))$.

For $V(v)=F(Xe^v)$ Fourier inversion superposes these. By Plancherel the
Fourier transform of $V$ (phase $-\ii tv$) has $L^2$ norm $\ll_* h_0^{1/2}$,
and $\ll_* Uh_0^{1/2}$ after multiplication by $t$, so Cauchy--Schwarz with the
weight $1+(t/(U+h_0^{-1}))^2$ bounds its $L^1$ norm weighted by the squared
logarithm above by $\ll_* (1+h_0U)^{1/2}$. Orthogonality bounds the Euclidean
norm of the errors over unit classes by the maximal error for a character. All primes in the range exceed $C$, and
$G_C=1$ on units, so the sum over classes is at most
\[
 \ll_* \sqrt{CX(1+h_0U)}
 \ll_* H T^{-n/2+3/2+17\tau/32}\ll_* H T^{-17\tau/16},
\]
because $C(1+h_0U)\ll_*T^{1+\tau}$ and $X\ge T^{n-\tau/16}$, and
$51\tau/32<(n-3)/2$ by the convention on $\delta_n$: for $n=4$ use $\tau<1/4$,
for $n=5$ use $\tau<32/51$, and for $n\ge6$ the difference is at least
$(61n-336)/224>0$.

For $\mathfrak s$, each summand indexed by $d$ has period $\lcm(D,d,C)$ after
restriction to a class, and modulus at most $w$, since
$|c_d(m)|\le\varphi(d)$. Euler summation in each class modulo $\lcm(D,d,C)$
replaces the sum of $F$ by $\int F/\lcm(D,d,C)$ with error $\ll_*1+h_0U$, and the mean of $G_C$
over the period is at most $\prod_{p\mid C}(1+p^{-1/2})\ll_*1$. Thus the total
weighted error is $\ll_* DR^2 C(1+h_0U)\ll_* HT^{-n+2+53\tau/16}$, which is
$\ll_* H T^{-17\tau/16}$ since $(70/16)\tau<n-2$: for $n\ge6$ use
$(70/16)\tau<5n/8<n-2$, and for $n=4,5$ use $\tau<1/4$ and $\tau<32/51$. In the
mean, a prime dividing $d$ but not $C$ gives zero by the zero mean of its
Ramanujan sum and $(d,D)=1$, and the factors from primes of $D$ not dividing
$C$ have mean one with their normalizations. Completing the remaining sum over
divisors gives exactly the coefficient of the primes, since
$1-c_p(u)/(p-1)=p\1_{p\nmid u}/(p-1)$. Hence the difference is
\[
 b_C(u)=\frac1C\prod_{p\mid(C,D)}
 \frac{p\1_{p\nmid u}}{p-1}
 \sum_{\substack{d\mid\rad C,\ (d,D)=1\\d>R}}
 \frac{\mu(d)c_d(u)}{\varphi(d)} .
\]
In its weighted absolute mean each $p\mid d$ contributes $p^{-1/2}+p^{-1}$, by
separating $p\mid u$ and $p\nmid u$, and each other factor at most
$1+p^{-1/2}$, so $\sum_u G_C(u)|b_C(u)|\ll_*R^{-1/2}$ by the divisor bound.

\subsubsection{Combining the replacements}
On the range of summation $|\vartheta(m)|\ll_*1$, since $|c_d(m)|\le(d,m)$ for
squarefree $d$ and $\sum_{d\le R}(d,m)/\varphi(d)\ll_*\sum_{k\mid m}1\ll_*1$,
by expanding $(d,m)=\sum_{k\mid(d,m)}\varphi(k)$ and using $d/\varphi(d)\ll_*1$.
Its $G_C$-weighted absolute mass on the range is $\ll_* H$ by periodicity,
since $C\ll H$, and that of the replacing measure is $\ll_* HR^{-1/2}$. We replace the first variable
with the second still discrete, and then the second at each fixed real value
of the first and each residue class of the first. Periodicity and
\eqref{eq:nonunit} bound the sum of both errors at these moduli by
$\ll_* \mathcal W(c)H^2T^{-17\tau/16}$, and the twice replaced integral is
$\ll_* \mathcal W(c)H^2R^{-1}$ by the two bounds for the weighted means and
$|I_c|\ll_*1$. Summing \eqref{eq:nonunit} and keeping the total loss below
$T^{\tau/32}$ proves \eqref{eq:center}.

\subsection{The diagonal of the sieve-weighted sum}
Let $\mathcal M=nT\log T/(2\pi)$, and take the cutoff $H_T$ of
Section~\ref{sec:explicit} for a smooth real $H$ with compact support. Put
$B_m(u)=T\wh H_T(T(\log m-un\log T)/(2\pi))/(2\pi)$ and
$\mathcal J=[1-\delta_n/16,1+\delta_n]$. For every fixed nonnegative
continuous weight $W$ on $\mathcal J$ we prove
\begin{align}
 &\limsup_T\frac1{\mathcal M}\E_{h,P}\int_{\mathcal J}W(u)
 \left|\sum_m \frac{\vartheta(m)\la_F(m)}{\sqrt m}B_m(u)\right|^2\dd u
 \notag\\
 &\qquad\le\|H\|_2^2\int_{\mathcal J}(u-9\delta_n/8)W(u)\dd u .\label{eq:centdiag}
\end{align}
For fixed $u$ put $X=T^{nu}$. The weight $f(m)=\sqrt{X/m}\,B_m(u)/T$ is bounded, supported in
$|\log(m/X)|\le4\pi T^{-1+\ep_1}$, with logarithmic derivative $O(T)$; after
division by a fixed constant and a slight enlargement of $\ep_1$ it satisfies
the conditions of \eqref{eq:center}. Apply
\eqref{eq:localized} with the positive majorant of Section~\ref{sec:reduce},
expanding $P$ in the fixed characters; all $m,m'$ with nonzero coefficients
are coprime to $D$ for large $T$. As in \eqref{eq:short} the terms have
indices $L_0(m,1,\ldots,1)$ and $(m',1,\ldots,1)$, and the diagonal requires
$m=m'$ and $L_0=\mathbf1$; complex conjugation of the coefficients accounts
for the reversed convention for the indices. The single end cuts are
impossible as in Section~\ref{sec:geometry}. Interior cuts
are excluded for $n\ge5$, since $n+\tau<2(n-2)$, and for $n=4$
\eqref{eq:longbound} gives $o(T^3)$, with a power saving, times the squared
norm of the coefficients, which is $\ll_*T$ for the coefficients
$\vartheta(m)B_m(u)/\sqrt m$ because $|\vartheta(m)|\ll_*1$. The normalized
error from $w_*$ is at most
\[
 \ll \frac{T^2}{X T^{n-1}}
 (X/T)^2 T^{-33\tau/32}\ll T^{1-\tau/32}
\]
by \eqref{eq:center}, so the errors divided by $\mathcal M$ tend to zero. As for
\eqref{eq:short} the majorant may be taken arbitrarily close, so the bound is
the scalar diagonal divided by $\mathcal M$, up to a vanishing error.

By Plancherel $\int |B_m|^2\dd u/\mathcal M=\|H_T\|_2^2/(n\log T)^2$, and it suffices
to sum over $T^{n-\tau/16}/2\le m\le 2T^{n+\tau}$. For primes in this range
$\mathfrak s(p)=\log R+O_D(1)$ by \eqref{eq:sievemodel} and \eqref{eq:phisum}.
We use the identity
\[
 \vartheta(m)^2=\1_{m\ {\rm prime}}\big(\log^2m-2\mathfrak s(m)\log m\big)+\mathfrak s(m)^2 .
\]
For a subinterval $[u_1,u_2]$ of $\mathcal J$ the support of $B_m$ restricts
$m$ to $[T^{nu_1}/2,2T^{nu_2}]$. We bound the integral of $|B_m|^2$ by the full Plancherel integral against
$\vartheta(m)^2\ge0$ before expanding the square on the enlarged range. By the prime number theorem and partial summation the prime
terms with weight $1/(m(n\log T)^2)$ contribute
\[
 \tfrac12(u_2^2-u_1^2)-2(\log R/(n\log T))(u_2-u_1)+o(1),
\]
since the sums of $\log^2p/p$ and of $\log p/p$ up to $x$ are asymptotic to
$\frac12\log^2 x$ and $\log x$. For $\mathfrak s(m)^2$, the mean of the
square over complete periods is $w\sum_{d\le R,(d,D)=1}\mu^2(d)/\varphi(d)$,
since $c_d$ and $c_e$ are orthogonal with mean product $\1_{d=e}\varphi(d)$ by
orthogonality of additive characters. For each pair the period divides $Dde$ and the summand before division by
$m$ is $O_D(1)$, so replacing the sum by its mean times the logarithmic length
gives an error
$O_D(R^4/T^{n-\tau/16})=o(1)$ before division by $(n\log T)^2$, by partial
summation of the periodic discrepancy. By \eqref{eq:phisum} the main term is
\[
 (\log R+O_D(1))((u_2-u_1)n\log T+O(1))/(n\log T)^2
 =(9\delta_n/8)(u_2-u_1)+o(1).
\]
Applying these estimates with $W$ bounded by its supremum on each interval of a fixed partition, letting
$T\to\infty$ and then the mesh tend to zero proves \eqref{eq:centdiag}.

\subsection{The dual sum}
Keep $B_m(u)$ and $X=T^{nu}$, with $0<\ep_1<1/4$. We claim
\begin{equation}\label{eq:dual}
 \limsup_{T\to\infty}\frac1{\mathcal M}\E_{h,P}
 \int_{\mathcal J}
 \left|\sum_{m\ge1}\frac{\mathfrak s(m)\la_F(m)}{\sqrt m}B_m(u)\right|^2\dd u
 \le \tfrac{99}{128}\delta_n^2\|H\|_2^2 .
\end{equation}

Write $L_p(s,F)$ for the finite local factor at $p$ and $L^D(s,F)$ for the
product over $p\nmid D$. Since $c_p(m)=p\1_{p\mid m}-1$, multiplicativity in
the squarefree modulus gives, for $\Re s>2$,
\[
 \sum_m \mathfrak s(m)\la_F(m)m^{-s}
 = w L^D(s,F)\sum_{\substack{d\le R\\(d,D)=1}}\mu^2(d)
 \prod_{p\mid d}\Big(\frac p{p-1}L_p(s,F)^{-1}-1\Big),
\]
because the terms with $p\mid m$ give the proportion $1-L_p(s,F)^{-1}$ of the
local series before the Ramanujan factor.

\subsubsection{Removal of large prime powers in the multiplier}
Let $\lambda_{\rm L}$ be Liouville's function, $\lambda_{\rm L}(q)\coloneqq(-1)^r$ when
$q$ has $r$ prime factors counted with multiplicity, and let $e_k(p)$ be the elementary symmetric
polynomial of degree $k$ in the Satake parameters of $F$ at $p$. Put
\[
 E_q(F)=\prod_{p^k\parallel q}e_k(p),\qquad
 \Sigma_j=\sum_{\substack{d\le R,\ j\mid d\\(d,D)=1}}
       \frac{\mu^2(d)j}{\varphi(d)}.
\]
The multiplier of $wL^D(s,F)$ above is
\[
 \sum_q \lambda_{\rm L}(q) \Sigma_{\rad q}E_q(F)q^{-s},
\]
over $q$ with $(q,D)=1$, $\rad q\le R$ and $v_p(q)\le n$, because the constant
term of the local factor for $p\mid d$ is $1/(p-1)$ and the coefficient of
$p^{-ks}$ for $1\le k\le n$ is $(-1)^ke_k(p)p/(p-1)$. For $j\le R$, $\Sigma_j\ll_*1$ by $d/\varphi(d)\ll_*1$ and harmonic summation,
and there are $\ll_*R$ values of $q$, at most $n^{\#\{p:p\mid j\}}\ll_*1$ for
each radical $j$.

By the convention on $\delta_n$,
\[
 9\tau/8<9n/56,\qquad 2(9n/28+5\tau/4)<n ,
\]
since $\tau<n/7$; the first inequality controls the omitted coefficients and
the second will exclude all cuts in the dual sum. We first omit $q>T^{9n/28}$ in
the multiplier. When $n=4$ nothing is omitted, since
$q\le R^4=T^{9\tau/2}\le T^{9/8}<T^{9n/28}$. Let $n\ge5$. For an omitted $q$ set
\[
 V_q(F,u)=\sum_{(m,D)=1}\frac{\la_F(m)}{\sqrt m} B_{qm}(u).
\]
On $\mathcal J$ the support forces $m\le2T^{19n/28+\tau}<T^{0.83n}$, since
$1+1/7-9/28=23/28$. We bound the square of $E_qV_q$ directly.

At $p^k\parallel q$ let $j=v_p(m)$ and let $h_j$ be the complete symmetric
polynomial of degree $j$ in the same parameters as $e_k$. For $1\le k<n$,
Pieri's rule for adding a vertical strip to one row gives
\[
 e_k h_j=s_{(j+1,1^{k-1})}+\1_{j\ge1}s_{(j,1^k)} ,
\]
where the first term adds a box to the first row and the second leaves it
unchanged; a full column of height $n$ is removed if present. For $k=n$ we
have $e_nh_j=h_j$. Choose one of the two terms at every $p\mid q$, and let $d$
be the product of the primes where the second is chosen; this term is
present only for $d\mid m$. There are at most $2^{\#\{p:p\mid q\}}\ll_*1$
choices. For a fixed choice the product character is $\ol{\chi_{M(m)}}$ with
\[
 M(m)=J(m/d,1,\ldots,1),\qquad
 \prod_i J_i\mid\rad q,\qquad
 \prod_i M_i(m)^i\le mq .
\]
To see this, place $p$ in coordinate $k$ of $J$ for the first choice and in coordinate
$k+1$ for the second, omitting it if that coordinate is $n$; there is no
insertion for $k=n$, and the first coordinate also contains the row of
length $j$ or $j-1$ through $m/d$. This gives the index and its injectivity in $m$; the size inequality holds
because each removed column reduces the degree by $n$.

The estimates for the Bruhat cells hold uniformly in these varying $J$. For $M=M(m)$ and
$N=M(m')$ in the same choice at fixed $u$ we have $M_i=N_i$ for $i\ge2$ and
$M_1\asymp N_1$, so $\ell\asymp1$, and the factor in front of the power of $T$
in \eqref{eq:cut} is
\[
 \ll_n \prod_l N_l^{\min(i,n-i,l,n-l)}
 \le \prod_l N_l^l\le m'q\le2T^{n+\tau},
\]
and replacing $M$ by $N$ loses a bounded factor. The interior cuts are impossible since $n+\tau<2(n-2)$. With
only the cut one, \eqref{eq:compat} and its iteration in
Section~\ref{sec:geometry} give
\[
 c_{n-2}=c_{n-1}^2 J_{n-2}/J_{n-1},\qquad
 c_1=(c_{n-1}/J_{n-1})^{n-1}\prod_l N_l.
\]
Since $J_{n-1}$ is squarefree and coprime to $J_{n-2}$, the first identity
gives $J_{n-1}\mid c_{n-1}$, and the second contradicts \eqref{eq:cut} at
$i=1$. Inversion excludes the opposite single cut. For $w_*$ the volume
argument and \eqref{eq:arith} hold uniformly, since they used only polynomial
bounds, with the primes of all indices treated, as in \eqref{eq:arith}, like
primes dividing an index.

With the positive majorant on the full spectrum for $P=1$, the diagonal terms have $m=m'$, since $m\mapsto M(m)$ is injective for a fixed choice. The normalized absolute error for
each row is
\[
 \ll_* T^{1-n}(1+T^{0.83n-1+\ep_1})=o(1),
\]
by counting the integers with $|\log(mq/X)|\le4\pi T^{-1+\ep_1}$. Thus for
each choice the integral of the square with respect to $\E_h$ and $\dd u/\mathcal M$ is
$\ll_H (\log T)^{-2}\sum_{m\le T^{0.83n}}m^{-1}\ll_H1/\log T$ by Plancherel.
The triangle inequality over the choices gives
$\|E_q V_q\|_{L^2(\E_h\,\dd u/\mathcal M)}\ll_*(\log T)^{-1/2}$ on $\mathcal J$, and likewise with $\E_{h,P}$, since $P$ is bounded with positive limiting
mean. The omitted sum in \eqref{eq:dual} is
$w\sum_{q>T^{9n/28}}\lambda_{\rm L}(q)\Sigma_{\rad q} E_qV_q/\sqrt q$, and the
triangle inequality bounds its norm by
\[
 \ll_* (\log T)^{-1/2}R/T^{9n/56}\ll_* T^{9\tau/8-9n/56}=o(1),
\]
by the first inequality above.

\subsubsection{The dual expansion}
Write $L^D(s,F)=U_F(s)L^D(1-s,\widetilde F)$, where $U_F$ is the root number times the quotient of the dual gamma
factor at $1-s$ by the original one at $s$, times
$\prod_{p\mid D}L_p(1-s,\widetilde F)/L_p(s,F)$. It has modulus one on
$\Re s=1/2$ by unitarity, is holomorphic on $\Re s\le1/2$ by \eqref{eq:sat},
and satisfies
\[
 |U_F(1/2-A'+\ii t)|\ll_{A',D,h}
 T^{nA'}(1+|t|/T)^{nA'}\qquad(A'\ge0)
\]
by Stirling's formula and the boundedness of the finite factors. The
reflected gamma arguments have real parts at least $\theta_n$ and the
reflected finite Euler ratios have moduli at most $p^{-\theta_n}$,
while the original gamma and finite factors occur inversely.

At a prime $p\nmid D$ put $x=p^{-s}$ and $y=p^{s-1}$, and let $e_k$ and $h_j$ be
the elementary and complete symmetric polynomials in its Satake parameters.
For $0\le k<n$ and $j\ge0$ let $\mathcal X_{k,j}$ be the irreducible character of
highest weight $\omega_k+j\omega_{n-1}$, where the $\omega_i$ are the
fundamental weights of $\SU(n)$ and $\omega_0=0$, evaluated as Laurent
polynomials. Pieri's rule gives $e_k\ol{h_j}=\mathcal X_{k,j}+\mathcal X_{k-1,j-1}$ for $k<n$,
with terms of negative index equal to zero: multiply the rectangle
$(j^{n-1})$ by a vertical strip of size $k$, which either avoids the last
row or uses it, in which case one column of the determinant is removed.
Also $e_n=1$, so $e_n\ol{h_j}=\mathcal X_{n-1,j-1}$ for $j\ge1$ and $e_n\ol{h_0}=1$.
Since $xy=1/p$, this gives
\[
 \Big(\frac p{p-1}L_p(s,F)^{-1}-1\Big)L_p(1-s,\widetilde F)
 =\sum_{k=1}^{n-1}\sum_{j\ge0}(-1)^k \mathcal X_{k,j}x^ky^j
    +(-1)^n\frac p{p-1}x^n ,
\]
since the coefficient $1/(p-1)$ at $k=0$ cancels against $-pxy/(p-1)$ and
the intermediate coefficients use $p(1-xy)/(p-1)=1$.

Thus at $s=1/2+z$ far to the left, the transformed Dirichlet series divided
by $wU_F(s)$ is
\[
 \sum_{b,l}\frac{\lambda_{\rm L}(b)\gamma_b \mathcal X_{b,l}(F)}{\sqrt{bl}}
 (l/b)^z ,
\]
where $\rad b\le R$, $v_p(b)\le n$, $(bl,D)=1$, $D_b=\prod_{p^n\parallel b}p$,
$\gamma_b=D_b/\varphi(D_b)$ and $(l,D_b)=1$, and where the product character
$\mathcal X_{b,l}$ has local character $\mathcal X_{k,j}$ at $k=v_p(b)$, $j=v_p(l)$, with
$\mathcal X_{n,0}=1$.

For the truncated multiplier impose
$b\le T^{9n/28}$ and replace $\gamma_b$ by
\[
 \gamma_b^{(*)}=
 \sum_{\substack{d\ {\rm squarefree},\ (d,DD_b)=1\\
     \rad(bd)\le R,\ bd\le T^{9n/28}}}
       \frac{\mu(d)}{d}\Sigma_{\rad(bd)} .
\]
Indeed, apply Pieri's rule to $E_q$ times the dual
coefficient of index $l'$, and let $d$ be the product of the primes where the
second term is taken, including the forced second term for $k=n$, $j\ge1$.
Then $q=bd$, $l'=ld$, $l'/q=l/b$, and the square root gains the factor $1/d$. Conversely, a second term arises by increasing both local exponents by
one exactly when the exponent of $b$ is below $n$, and with the first term at
exponent $n$ only $j=0$ is possible. This gives exactly the stated
conditions and sign. If $b\le T^{9n/28}/R$, then $d\le R$ makes $bd\le T^{9n/28}$
automatic, and the local cancellation above, before equal characters are
identified, gives $\gamma_b^{(*)}=\gamma_b$. In all cases
$|\gamma_b^{(*)}|\ll_*1$ by the harmonic sum over $d$.

\subsubsection{Contour shift and mean square}
For each integer $m$, Fourier inversion represents $B_m(u)$ as the integral of
$H_T(z/(\ii T))(X/m)^z\dd z/(2\pi\ii)$ over $\Re z=0$. Moving to $\Re z=2$ and summing with the coefficients of the truncated series
divided by $\sqrt m$ gives the integral of that series at $1/2+z$
times $H_T(z/(\ii T))X^z\dd z/(2\pi\ii)$. One can shift to $\Re z=-A'$ for any
large fixed $A'$, since the cuspidal $L$-function is entire with polynomial
growth in fixed strips and the other Euler factors in the original series
are polynomials. The cutoff there is $O_{A',B,H}((1+|\Im z|/T)^{-B})$ for
every $B$, by integration by parts in its compact Fourier integral. Use the
transformed expansion and discard the terms with $l/b>T^{\tau/8}$. By
\eqref{eq:sat}, $|\gamma_b^{(*)} \mathcal X_{b,l}|/\sqrt{bl}\ll_*1$, since the dimensions
of the characters are bounded by a fixed power of the divisor function of
$bl$ by the tensor product above. Each weight in a local factor at $p$ of
exponents $k$ for $b$ and $j$ for $l$ contributes at most
$p^{(k+j)(1/2-\theta_n)}$ by \eqref{eq:sat}. Hence after division by
$\sqrt{bl}$ the dimension factor is absorbed by $(bl)^{-\theta_n}$. The discarded integral is therefore
\[
 \ll_* T^{1+\tau/8+9n/14-A'\tau/16}
       (T^{n-\tau/16}/X)^{A'},
\]
using $\sum_{l>bT^{\tau/8}}(l/b)^{-A'}\ll b T^{(\tau/8)(1-A')}$ and $b\le T^{9n/28}$,
and its squared integral over $X\ge T^{n-\tau/16}$ is smaller than any power
of $T$ for $A'$ large. Return the remaining finite sum to $\Re z=0$ by holomorphy of $U_F$, and extend
its squared integral in $u$ to $\R$.
Plancherel removes $U_F$ and gives, after division by $\mathcal M$, the upper bound
\[
 \frac{w^2}{T(n\log T)^2}\int_{\R}|H_T(t/T)|^2\E_{h,P}
 \left|\sum_{\substack{b\le T^{9n/28}\\l/b\le T^{\tau/8}}}
 \frac{\lambda_{\rm L}(b)\gamma_b^{(*)} \mathcal X_{b,l}(F)}{\sqrt{bl}}
 (l/b)^{\ii t}\right|^2\dd t
\]
for the contribution kept.

In the reversed convention of Section~\ref{sec:trace},
$\mathcal X_{b,l}=\ol{\chi_{M(b,l)}}$, where $v_p(M(b,l)_i)$ is the coefficient of
$\omega_i$ in the highest weight of the local factor of $\mathcal X_{b,l}$. Use the
positive majorant on the full spectrum as in \eqref{eq:short}. Every index has product of
coordinates at most $(\rad b)l\le RT^{9n/28+\tau/8}=T^{9n/28+5\tau/4}$, since a
fundamental weight contributes one prime and $j\omega_{n-1}$ contributes
$p^j$, and the characters of $P$ lose a bounded factor. In \eqref{eq:cut} the exponents of the two index coordinates at
position $k$ are $i(n-k)/n-\max(i-k,0)$ and $\min(i,n-k)-i(n-k)/n$, each at
most $i(n-i)/n$. Since $2(9n/28+5\tau/4)<n$, every cut is impossible for a
sufficiently small localization exponent, so \eqref{eq:localized} gives
exactly the Haar quadratic form times the full spectral mass. The factor $P_0$ cancels, the primes being disjoint from those of $P$, and the
majorant argument after \eqref{eq:short} allows an arbitrarily small excess.

By Haar orthogonality only equal characters matter. The only
coincidences between the local characters for distinct pairs $(k,j)$ are $\mathcal X_{n-1,j}=\mathcal X_{0,j+1}$ and
$\mathcal X_{n,0}=\mathcal X_{0,0}$, by the highest weights, and in each case changing to the
pair with $k=0$ increases $j-k$ by $n$. Thus $(l/b)d_b^n$, with $d_b=\prod_{p:\,v_p(b)\in\{n-1,n\}}p$, depends only on
the character. For equal characters with distinct ratios the logarithms of
the ratios differ by at least a constant times $T^{-9n/(28(n-1))}$, since they
differ by $n$ times the difference of the logarithms of distinct integers at
most $T^{9n/(28(n-1))}$. The Fourier transform of $|H_T(t/T)|^2$ is supported in
$[-4T^{-1+\ep_1},4T^{-1+\ep_1}]$ and $9n/(28(n-1))\le3/7<1-\ep_1$, so the
frequency given by the difference of the logarithms divided by $2\pi$ lies
outside this support. Equal ratios with equal characters give identical pairs.

Only the diagonal remains. The part $T^{9n/28}/R<b\le T^{9n/28}$ of the
diagonal sum before division by $(n\log T)^2$ is $\ll_*R^2/T^{9n/28}=o(1)$, since
there are $\ll_*R$ possible $b$, $1/b<R/T^{9n/28}$, $|\gamma_b^{(*)}|\ll_*1$ and the
sum over $l$ is logarithmic. In the rest $\gamma_b^{(*)}=\gamma_b$, and enlarging the positive sum to all
$b$ bounds the limit by
\[
 \frac{w^2(\|H\|_2^2+o(1))}{(n\log T)^2}
 \sum_b\frac{\gamma_b^2}{b}
 \sum_{\substack{l\le bT^{\tau/8}\\(l,DD_b)=1}}\frac1l+o(1).
\]
For $q=DD_b$ and $Y=bT^{\tau/8}$ the inner sum equals
\[
 \frac{\varphi(q)}q
 \Big(\log Y+\gamma_{\rm E}+\sum_{p\mid q}\frac{\log p}{p-1}\Big)
 +O\Big(\frac{\sum_{d\mid q}1}{Y}\Big)
\]
by inclusion--exclusion and the harmonic sum (valid also for $Y/d<1$ with
error $O(d/Y)$), $\gamma_{\rm E}$ being Euler's constant. For squarefree $d$ coprime to $D$,
\[
 \sum_{\rad b=d}\frac{\gamma_b^2}{b}
 \frac{\varphi(D_b)}{D_b}
 =\prod_{p\mid d}\Big(\sum_{k=1}^{n-1}p^{-k}
                  +\frac{p^{1-n}}{p-1}\Big)=\frac1{\varphi(d)} .
\]
The terms $\log(b/d)$ and $\sum_{p\mid D_b}\log p/(p-1)$ contribute
$O_n(1+\log R)$ after summation: marking a single prime requires exponent at
least two in the first term and exponent $n$ in the second, so its local sum
is $O_n((\log p)/p^2)$, which is summable over primes, and the remaining
primes contribute $O(1+\log R)$ by \eqref{eq:phisum} with $D=1$. The divisor
error is $O_{D,n}(1+\log R)$, since $D_b\le b$ and
$\gamma_b\ll_n\sum_{d\mid b}1\ll b^{1/4}$, which gives a convergent sum of
$b^{-2+3/4}$ after the same divisor bound for $D_b$. Finally
\eqref{eq:phisum} and partial summation give
\[
 w^2\sum_b\frac{\gamma_b^2}{b}
 \sum_{\substack{l\le bT^{\tau/8}\\(l,DD_b)=1}}\frac1l
 =\tfrac12\log^2 R+(\tau/8)\log T\log R+O_{D,n}(1+\log T).
\]
Since $\log R=(9\tau/8)\log T$, division by $(n\log T)^2$ gives the constant
$\tfrac12(9/8)^2+(1/8)(9/8)=99/128$ times $\delta_n^2$. Restoring the omitted
part by the triangle inequality proves \eqref{eq:dual}.

\section{The family pair correlation estimate}\label{sec:explicit}
We deduce the pair correlation bound \eqref{eq:pair} from
Sections~\ref{sec:reduce} and~\ref{sec:sieve}, with $Q,B$ as there and
$\mathcal M=nT\log T/(2\pi)$. For each nontrivial
zero $\rho$ put $z_\rho=(\rho-1/2)/\ii$, so that $\Re z_\rho=\Im\rho$ and
$|\Im z_\rho|\le1/2$. The functional equation
$\Lambda_F(s)=\ep_F\Lambda_{\widetilde F}(1-s)
=\ep_F\overline{\Lambda_F(1-\bar s)}$ preserves the multiset of zeros under
$\rho\mapsto1-\bar\rho$, which acts by $z\mapsto\bar z$, also when $F$ is not
self-dual.

\subsection{Uniform zero counting}
Nonvanishing on $\Re s=1$ \cite[Theorem~(1.3)]{JS}, absolute convergence
to its right and the functional equation put the zeros of the completed
function in the open strip. Let $G_F(s)$ be the archimedean factor of
Section~\ref{sec:statements}. Up to a constant $\Lambda_F(s)=G_F(s)L(s,F)$,
with no finite conductor. The entireness, order-one property and functional
equation of the cuspidal completion are the standard Godement--Jacquet
properties as collected in \cite[\S2.2]{RS}. For real $t$ and $\sigma\ge1/2$ put
$\mathcal D_F(t;\sigma)=2\Re(G_F'/G_F)(\sigma+\ii t)$. For $\sigma=1/2,2$
Stirling's formula gives uniformly
\[
 \mathcal D_F(t;\sigma)=
 \sum_{j=1}^n\log(2+|t+t_j|)+O(1),
\]
and in particular
\begin{equation}\label{eq:gamma}
 \int_{-T}^{T}|\mathcal D_F(t;\sigma)-n\log T|^2\dd t\ll T.
\end{equation}
Indeed, after scaling $t=Tv$ the difference is a sum of terms
$\log(2/T+|v+t_j/T|)+O(1)$, with squared integrals over $[-1,1]$ uniformly
bounded since $\log^2x$ is integrable and the scaled shifts are bounded.

For $\rho=\beta+\ii\gamma$ the real part of the logarithmic derivative at
$2+\ii t$ is
\[
 \sum_\rho\frac{2-\beta}{(2-\beta)^2+(t-\gamma)^2}
  =\tfrac12 \mathcal D_F(t;2)+O(1).
\]
Take the Hadamard product in $s-1/2$ after removing the central zero; the
logarithmic derivative of the remaining function at the center is purely imaginary by the conjugated functional equation, and
the real parts of the compensating terms for the shifted zeros cancel under
$\rho\mapsto1-\bar\rho$, with absolutely convergent real parts outside a
bounded set because the order is one; then reinsert the central term. The
Euler logarithmic derivative at real part two is bounded by
$n\sum_p(\log p)\sum_{j\ge1}p^{-j(3/2+\theta_n)}=O_n(1)$ by \eqref{eq:sat}.
Each zero with $|\gamma-t|\le1$ contributes $\gg1$, so each interval
$[t-1,t+1]$ contains $O(\log(2+T+|t|))$ zeros.

The arctangent formula gives integral $\pi$ over $\R$ for each summand.
Integrate the identity over $[a_-,a_+]$, where $-T\le a_-\le a_+\le T$.
For $\gamma\in[a_-,a_+]$ the integral of the summand differs from $\pi$
by the two omitted tails, of total size
$O((1+|\gamma-a_-|)^{-1}+(1+|\gamma-a_+|)^{-1})$. For
$\gamma\notin[a_-,a_+]$ the integral over the interval differs from zero
by at most the same bound, and by at most $O(T/(1+|\gamma|)^2)$ for
$|\gamma|>4T$. The unit count and harmonic sum give an error $O(\log^2(2T))$ up to
height $4T$ and $O(T\sum_{l\ge 4T-1}\log(2+T+l)/(1+l)^2)=O(\log(2T))$ beyond,
and either convention at the endpoints is absorbed. By \eqref{eq:gamma} and
Cauchy--Schwarz,
\begin{equation}\label{eq:count}
 \#\{\rho:a_-\le\Im\rho\le a_+\}
 =\frac{(a_+-a_-)n\log T}{2\pi}+O(T),\qquad N(T,F)=2\mathcal M+O(T)
\end{equation}
for large $T$, uniformly in $a_-,a_+$.

\subsection{The test function in the height and the weights of the zeros}
Let $f=f_S$ or $f_D$ be as in Section~\ref{sec:windows}. For $Q=P$ we take
$b=1+\delta_n$. For $Q=P B_F(u_0,v_0)$ we take $0<b<B=B_n(u_0,v_0)$ as in
Section~\ref{sec:reduce}, and then also allow the density
\[
 f_b(t)=1+b^2(1/12-t^2)\quad (|t|\le1/2),\qquad
 f_b(t)=0\quad (|t|>1/2),
\]
which is nonnegative and has integral one. Define
\[
  g(u)=b^{-1}f(u/b),\qquad W(u)=\int_{\R}g(v)g(v-u)\dd v .
\]
Then $W$ is nonnegative, even, continuous (translation is continuous in
$L^2$) and supported in $[-b,b]$, and a
change of variables gives $W(0)+\int |u|W(u)\dd u=C_b(f)-p_n(f)[b-1]_+^2$.

Fix $0<\xi<1/4$ and $H\in C_c^\infty((-1,1))$ with $0\le H\le1$ and $H=1$ on
$[-1+2\xi,1-2\xi]$. In the case $Q=P$ put $b_0=1-\delta_n/16$ and
$b''=1-\delta_n/32$; with the additional prime weight put $b_0=b$ and fix
$b<b''<B$. Choose $0<\ep=\ep_1<1/4$ sufficiently small for \eqref{eq:short}
at $b''$ and for the estimates of Section~\ref{sec:sieve}. With a real even
smooth cutoff $\chi$ equal to one near zero and supported in $[-2,2]$, define
the entire function
\[
 H_T(z)=\int_{\R}\wh H(v)\chi(v/T^\ep)e(vz)\dd v ,
\]
so that $\wh H_T=\wh H\chi(\cdot/T^\ep)$ on real frequencies and
$H_T(\bar z)=\ol{H_T(z)}$. For $z=x+\ii y$ with $|y|\le1/2$ and integers
$j_0,A_0\ge1$,
\begin{equation}\label{eq:taylor}
 H_T(z/T)=\sum_{j<j_0}\frac{(\ii y/T)^j}{j!}H^{(j)}(x/T)
       +O_{j_0,A_0,H}(T^{-j_0}(1+|x|/T)^{-A_0}).
\end{equation}
Expand $\exp(-2\pi vy/T)$ in the integral by Taylor's formula; the remainder is $(vy/T)^{j_0}$ times a smooth function with bounded
derivatives for $|v|\le2T^\ep$, so its product with the cutoff and $\wh H$, and
each of the first $A_0$ derivatives in $v$, have $L^1$ norm $O(T^{-j_0})$ by
the product rule and Schwartz decay. Removing the cutoff in each polynomial term gives an error $O_A(T^{-A})$ in the same
norms, and integration by parts $A_0$ times for $|x|\ge T$ gives the display.

Sums over $z$ run over the points $z_\rho$ with $|\Re z_\rho|\le T$, with
multiplicity unless stated otherwise, and unrestricted sums over $\rho$ run over all nontrivial zeros. Give a nonreal
point $z$ the weight $w_z=H_T(z/T)$. At real points with $|z|\le(1-2\xi)T$
set $w_z=1$, and at the other real points let $w_z$ be the number in $[0,1]$
closest to $H_T(z/T)$. Then
\begin{equation}\label{eq:trace}
 \sum_z w_z=\mathcal M\int H(t)\dd t+o(\mathcal M)
\end{equation}
uniformly, since the change from $H(\Re z/T)$ is $O_H(1/T)$ for each point by
\eqref{eq:taylor}, and partial summation with \eqref{eq:count} gives an
error $O_H(T)$. Uniformly for $|u|\le b$,
\begin{equation}\label{eq:extension}
 \sum_z w_z\exp(\ii (n\log T)uz)
  =\sum_{\rho}H_T(z_\rho/T)\exp(\ii (n\log T)u z_\rho)+O_A(T^{-A}).
\end{equation}
Real-axis changes are rapidly small by \eqref{eq:taylor} with $y=0$, since
$0\le H\le1$. At the points $z_\rho$ with $|\Re z_\rho|>T$,
real or not, all derivatives of $H$ vanish, so only the remainder in
\eqref{eq:taylor} is left. By the unit count these remainders sum to
$O(T\log T)$ before the factor $T^{-j_0}$ when $A_0>2$, and since
$|\exp(\ii (n\log T)uz)|\le T^{nb/2}$, taking $j_0$ large gives the error in
\eqref{eq:extension}.

\subsection{The explicit formula and the pair correlation bound}
We prove for every $Q$ of Section~\ref{sec:reduce} that
\begin{equation}\label{eq:pair}
 \limsup_T\frac1{\mathcal M}\E_{h,Q}\int_{\R}W(u)
   \Big|\sum_z w_z\exp(\ii (n\log T)uz)\Big|^2\dd u
 \le \|H\|_2^2 C_b(f).
\end{equation}
All squares and integrals below carry the weight $W$. For $Q=P$ the term of $C_b(f)$ with $p_n(f)$ bounds the excess on
$1-\delta_n/16\le|u|\le1+\delta_n$.

Apply \eqref{eq:extension} with $\phi(t)=H_T(t/T)\exp(\ii (n\log T)ut)$ in the
explicit formula \cite[Proposition~2.1, (2.16)]{RS}, which in our normalization
reads
\begin{align}
 \sum_\rho\phi(z_\rho)
 &=\frac1{2\pi}\int_{\R}\phi(t)\mathcal D_F(t;1/2)\dd t \notag\\
 &\quad-\frac1{2\pi}\sum_{p}\sum_{j\ge1}\frac{\log p}{p^{j/2}}
 \Big(\varpi_F(p^j)\wh\phi\Big(\frac{j\log p}{2\pi}\Big)
     +\ol{\varpi_F(p^j)}\wh\phi\Big(-\frac{j\log p}{2\pi}\Big)\Big), \label{eq:weil}
\end{align}
Here $\varpi_F(p^j)=\sum_{l=1}^n\al_{l,F}(p)^j$.
In Proposition~2.1 of \cite{RS} the compactly supported smooth
Fourier density of the present test is
$a\mapsto\wh\phi(a/(2\pi))/(2\pi)$. Indeed $H_T(t/T)$ has a
smooth compactly supported Fourier transform, and modulation
translates its support. No evenness or reality hypothesis on this
test is needed. The completion is entire and the conductor is one,
so there are no pole or conductor terms. On the regular support the
gamma shifts have real parts $e_F\ge0$, and by unitarity the dual
shifts are their complex conjugates as a multiset. Thus the gamma terms on the
center line combine to $2\Re(G'_F/G_F)(1/2+\ii t)$ against
$\phi(t)\dd t/(2\pi)$. The standard and dual logarithmic coefficients
are $(\log p)\varpi_F(p^j)$ and $(\log p)\overline{\varpi_F(p^j)}$.
In the formula their arguments are respectively $j\log p$ and
$-j\log p$ in the angular-frequency density, and both factors are
weighted by $p^{-j/2}$. Substitution of the density above gives
\eqref{eq:weil} with the stated Fourier convention.

By Plancherel, the squared $L^2(\dd u)$ error in replacing the gamma term of
\eqref{eq:weil} by $\mathcal M\wh H_T(-u\mathcal M)$ equals
\[
 \frac1{2\pi n\log T}\int_{\R}|H_T(t/T)|^2|\mathcal D_F(t;1/2)-n\log T|^2\dd t
 \ll_H \frac{T}{\log T},
\]
by \eqref{eq:gamma} on $[-T,T]$ and the rapid decay of $H_T-H$ in all real
Schwartz seminorms outside it. For the main term, $v=-u\mathcal M$ and dominated convergence give
\[
 \frac1{\mathcal M}\int W(u)|\mathcal M\wh H_T(-u\mathcal M)|^2\dd u
 \longrightarrow W(0)\|H\|_2^2 .
\]
For the sign $\sigma=\pm1$ the transform in the sum over primes, including
the factor $1/(2\pi)$, is
\[
 \Theta_{\sigma,p^j}(u)=\frac{T}{2\pi}
       \wh H_T\Big(\frac{T}{2\pi}(\sigma j\log p-un\log T)\Big),\qquad
 \int_{\R}|\Theta_{\sigma,p^j}(u)|^2\dd u
     =\frac{T}{2\pi n\log T}\|H_T\|_2^2 .
\]
Its support forces $|\sigma j\log p-un\log T|\le 4\pi T^{-1+\ep}$, so
$p^j\le2T^{n(1+\delta_n)}$ on the support of $W$ for large $T$, and
$p^j\le T^{nb''}$ on $|u|\le b_0$. The two signs and the gamma term have disjoint supports since $\log2>0$.

For fixed $j\ge2$ and given $u$, at most $O(1+pT^{-1+\ep})$ primes occur if $p$
is one of them, by exponentiating the support interval divided by $j$. Apply Cauchy--Schwarz in these primes and integrate. By \eqref{eq:hook},
for either choice of $Q$, the mean square for each sign with weight $W$,
divided by $\mathcal M$, is
\[
 \ll \frac{1}{(\log T)^2}\sum_{p^j\le 2T^{n(1+\delta_n)}}
 (1+pT^{-1+\ep})\frac{\log^2 p}{p^j}.
\]
The part with $1$ is $O(2^{2-j}/(\log T)^2)$ by comparison with
$\sum_{m\ge2}(\log m)^2/m^2$. For $j=2$ the other part is
$O(T^{-1+\ep}\log^3 T/(\log T)^2)$, by comparison with the integral of
$(\log x)^2/x$, and for $j\ge3$ it is $O(2^{3-j}T^{-1+\ep}/(\log T)^2)$. The square roots sum to $o(1)$ in the normalized norm. The excluded primes of $P$ at exponent one contribute $O(1/\log T)$ by
\eqref{eq:sat}.

For $j=1$, at each $|u|\le b_0$ apply \eqref{eq:short} to
$z_p=(\log p)\Theta_{\sigma,p}(u)/\sqrt p$. For one sign the normalized integral
over this interval is at most
\[
 \frac{(1+o(1))\|H_T\|_2^2}{(n\log T)^2}
 \sum_{\log p\le b_0n\log T+4\pi T^{-1+\ep}}
 \frac{\log^2p}{p}\Big(W\Big(\frac{\sigma\log p}{n\log T}\Big)+o(1)\Big),
\]
by the support radius and uniform continuity of $W$. The extra portion at
the upper endpoint has vanishing limiting mass. The
prime number theorem and partial summation give
$\sum_{p\le x}(\log p)^2/p\sim(\log x)^2/2$: integrate $(\log v)/v$ against
$\sum_{p\le v}\log p=v+o(v)$, first cutting at a large fixed lower endpoint.
So the measures $(n\log T)^{-2}\sum_p (\log p)^2p^{-1}\delta_{\log p/(n\log T)}$
on $[0,b'']$ converge to $v\dd v$, by their distribution functions, and the
two signs on this interval contribute at most
$\|H\|_2^2\int_{|u|\le b_0}|u|W(u)\dd u+o(1)$.

For $Q=P$ and $u\in\mathcal J$ the sum over primes with $\log p$ is the sum of the two Dirichlet polynomials in
\eqref{eq:centdiag} and \eqref{eq:dual}. Apply the triangle inequality in
the joint $L^2$ norm in $u$ and in the probability $\E_{h,Q}$, keeping the
weight in \eqref{eq:centdiag} and using its maximum for \eqref{eq:dual}.
Since $H$ is real, conjugation and $u\mapsto-u$ treat $-u\in\mathcal J$. For $f_S,f_D$ the upper limit of the normalized contribution of the primes
under $\E_{h,P}$, divided by $\|H\|_2^2$, is therefore at most
\begin{align}
 &\int_{|u|\le1-\delta_n/16}|u|W(u)\dd u
 +2\Big(\sqrt{A_W}+\sqrt{B_W}\Big)^2,\label{eq:wide}\\
 & A_W=\int_{\mathcal J}(u-9\delta_n/8)W(u)\dd u,\qquad
 B_W=\tfrac{99}{128}\delta_n^2\max_{\mathcal J} W.\notag
\end{align}

Let $\delta_*$ be the value in \eqref{eq:gain}. For $u\in\mathcal J$ the
arguments in the overlap defining $W(u)$ lie within
$(b-u)/b\le17\delta_n/(16b)\le h_*$ of opposite endpoints, where
$h_*=17\delta_*/(16(1+\delta_*))$. On $0\le t\le h_*$ we use the following
upper bounds $m_f$ for $f(\pm(1/2-t))$:
\[
 \begin{array}{c|ccc}
 n&h_*&m_{f_S}&m_{f_D}\\ \hline
 4&1/16&0.839&0.831\\
 5&34/287&0.929&0.833\\
 \ge6&17/128&0.943&0.884
 \end{array}
\]
To prove them, let $t_k=kh_*/128$, $0\le k\le128$, let $\pi_0=3141592653589793/10^{15}$ and
$M_2=40\sum_j j^2|a_j|$, with the coefficients $a_j$ of
Section~\ref{sec:windows}. For each of the six bounds,
\[
 1+\max_k\sum_j(-1)^j a_j
 10^{-18}\Big\lfloor10^{18}\sum_{l=0}^{24}\frac{(-1)^l(2\pi_0jt_k)^{2l}}{(2l)!}\Big\rfloor
 +10^{-14}+\frac{M_2}{8}(h_*/128)^2<m_f.
\]
The arguments are below nine, so the Taylor remainder is below
$9^{50}/50!<10^{-16}$; the change of argument from $|\pi-\pi_0|<10^{-15}$ is
less than $3\cdot10^{-15}$, and $\sum|a_j|<1$, so these errors and the
flooring are less than $10^{-14}$ in total. Linear interpolation between the points $t_k$ errs by at most the last term, by
the bound $M_2$ for the second derivative.

We have $W(u)\le(m_f/b)^2(b-u)$ on $\mathcal J$. Put
$x=(b/m_f)^2\delta_n^{-2}\int_{\mathcal J}W(u)\dd u$. Integration of the linear bound
gives $0\le x\le289/512$. Consequently $A_W\le(m_f/b)^2\delta_n^2x$, since
$u-9\delta_n/8\le1$, and $B_W\le\frac{1683}{2048}(m_f/b)^2\delta_n^3$, where
$\frac{1683}{2048}=\frac{99}{128}\cdot\frac{17}{16}$. Subtracting
$\int |u|W(u)\dd u$ from \eqref{eq:wide}, the excess divided by $\delta_n^2$ is
at most
\[
 2\Big(\frac{m_f}{b}\Big)^2\Big(\tfrac{1683}{2048}\delta_n+2\sqrt{\tfrac{1683}{2048}x\delta_n}
                     -\tfrac98x\delta_n\Big)<p_n(f).
\]
This expression increases in $x$ up to $289/512$, since
$\frac{1683}{2048}>(9/8)^2\frac{289}{512}\delta_n$. With $x=289/512$ it is
increasing in $\delta_n$, since $\frac{1683}{2048}-\frac98\cdot\frac{289}{512}>0$
and both $t/(1+t)^2$ and $\sqrt t/(1+t)^2$ increase on $(0,1/3)$. In the
six cases, at the endpoint $b=1+\delta_*$,
$p_n(f)(1+\delta_*)^2/(2m_f^2)-(\frac{1683}{2048}-\frac98\cdot\frac{289}{512})\delta_*>0$, and
the square of this quantity exceeds
$4\cdot\frac{289}{512}\cdot\frac{1683}{2048}\delta_*$. Thus the term $p_n(f)[b-1]_+^2$ of $C_b(f)$ bounds the excess
without any assumption on the pair density above one. The main gamma term adds $\|H\|_2^2W(0)+o(1)$ by disjointness, the errors
have vanishing normalized norm, and the triangle inequality proves
\eqref{eq:pair}.

\section{Finite inequalities for the zeros}\label{sec:finite}
We convert \eqref{eq:pair} into lower bounds for the two counts using the
operator method of \cite{Claude,AF} and the inequalities of \cite{Kna}.
For a finite multiset of complex numbers invariant under conjugation,
Lamzouri \cite[Proposition~2.1]{Lam} bounds the numbers of simple real
points and distinct points in terms of a sum over pairs. His inequalities
count each point with its multiplicity in the pair sum. Here the zeros also
carry the weights $w_z$, which need not be real, so we give the weighted
argument below. We write $\mathcal A^*$ for the adjoint. All operators
except identities vanish off a finite-dimensional subspace.

\subsection{A self-adjoint operator}
On $L^2(\R,\dd u)$ let $v_z(u)=\sqrt{g(u)}\exp(\ii (n\log T)uz)$ and put
\[
 \mathcal A=\sum_z w_z v_z v_{\bar z}^*,
\]
summed as in \eqref{eq:trace}, where $xy^*$ is the rank-one operator
$\langle\,\cdot\,,y\rangle x$ for the inner product of $L^2(\R,\dd u)$. Since $w_{\bar z}=\ol{w_z}$, adjoints permute
the terms, so $\mathcal A$ is self-adjoint. The individual traces are $w_z\int g=w_z$, and
the integral kernel of $\mathcal A$ is
\[
 \sqrt{g(u)g(v)}\sum_z w_z\exp(\ii (n\log T)(u-v)z).
\]
Hence
\begin{equation}\label{eq:operator}
 \tr \mathcal A=\sum_z w_z,\qquad
 \tr \mathcal A^2=\int_{\R} W(u)\Big|\sum_z w_z\exp(\ii (n\log T)uz)\Big|^2\dd u
\end{equation}
by integrating the squared kernel in the difference variable.

Select some distinct real points $z_i$ in the interval where $w_{z_i}=1$,
with their full multiplicities $m_i$. Let
$A_1=\sum_i m_i v_{z_i}v_{z_i}^*$ and $A_2=\mathcal A-A_1$, and let $n_+$ be
the number of positive eigenvalues of $A_2$, with multiplicity. For $c>0$ let
$\phi_c(t)=t^2-(t-c)_+^2$ for $t\ge0$. Substituting $u=bv$ shows that the Gram matrix of the vectors $\sqrt{m_i}v_{z_i}$ is
\[
 G_{ij}=\sqrt{m_i m_j}\,\wh f(y_i-y_j),\qquad
 y_i=\frac{b(n\log T)z_i}{2\pi},
\]
and its nonzero eigenvalues are those of $A_1$, since the two are $V^*V$ and
$VV^*$ for the map $V$ sending the $i$th basis vector to $\sqrt{m_i}v_{z_i}$.
Since $|z_i|\le T$, we have $\max_iy_i-\min_iy_i\le 2b\mathcal M$.

We claim
\begin{equation}\label{eq:inertia}
 \tr \mathcal A^2\ge 2c\tr \mathcal A-c^2n_+-2c\tr A_1+\tr\phi_c(G).
\end{equation}
Write $A_2=Q_+-Q_-$ with positive and negative parts, so that $Q_+Q_-=0$. In the square drop $2\tr(A_1Q_+)\ge0$ and use $\tr Q_+^2\ge2c\tr Q_+-c^2n_+$,
from $(t-c)^2\ge0$ on the positive eigenvalues. Since
$\tr Q_+=\tr \mathcal A-\tr A_1+\tr Q_-$, it remains to bound
$\tr(A_1-Q_-)^2+2c\tr Q_-$ from below. If $p_i$ and $n_i$ are the eigenvalues
of $A_1$ and $Q_-$ in decreasing order, padded with zeros, then
$\tr(A_1Q_-)\le\sum_i p_i n_i$, because the squared overlaps of the two
orthonormal eigenbases form a doubly stochastic matrix and the rearrangement
inequality maximizes the sum of products when both sequences are in the same
order. The remaining expression is at least $\sum_i((p_i-n_i)^2+2cn_i)$, whose
minimum over $n_i\ge0$ is attained at
$n_i=(p_i-c)_+$ and equals $\sum_i\phi_c(p_i)=\tr\phi_c(G)$.

A distinct real point left in $A_2$ gives at most one positive direction. A nonreal conjugate pair of points, both of multiplicity $j$,
contributes the image under the two-column map of
$\left(\begin{smallmatrix}0&jw_z\\j\ol{w_z}&0\end{smallmatrix}\right)$, by
congruence, whose positive index is at most one. The positive index is
subadditive, because intersecting subspaces on which the summands are
nonpositive gives a subspace of codimension at most the sum of their positive
indices. This holds also when a weight vanishes.

\subsection{The two densities and the computer-assisted inequalities}\label{sec:windows}
On $|u|\le1/2$ let $f(u)=1+\sum_{j} a_j\cos(2\pi j u)$, and let $f=0$
elsewhere. We use two densities from \cite[\S\S3, 5]{Kna}: $f_D$ (row~D) for
distinct zeros, with $1\le j\le6$, and $f_S$ (row~S) for simple zeros on the
critical line, with $1\le j\le10$, where
\begin{align*}
 {\rm D}:\quad 10^6(a_j)_{j=1}^6
  &=(193305,-23105,29166,13952,-21009,41052),\\
 {\rm S}:\quad 10^6(a_j)_{j=1}^{10}
  &=(122290,-45012,16241,1887,2711,3731,-5307,2982,-5153,5358).
\end{align*}
Both have integral one and are positive on $[-1/2,1/2]$, since
$\sum|a_j|<1$. Put $\theta=17/20$; the last three columns of the following
table are in units of $10^{-6}$.
\[
 \begin{array}{c|cccc|rrr}
 &c&\text{allowed multiplicities }m_i&k_0&\gamma_0&\alpha&x_1&x_2\\ \hline
 {\rm D}&67/20&1,2&6&607/1000&6219&54350&69433\\
 {\rm S}&2&1&7&13/20&627&8722&\text{--}
 \end{array}
\]
We use the following computer-assisted results of Knausg{\aa}rd
\cite[Propositions~3.3 and~5.3, Appendix~A]{Kna}, in the form stated here.
For the row in question there are nonnegative weights $W_{ij}^{mm'}$ for
$0\le i<j\le k_0$, nonnegative numbers $x_{i,m}$ and bounded real functions
$B_r^{mm'}$ for $0\le r<k_0$, with
\[
 \sum_{i=0}^{k_0-s} W_{i,i+s}^{mm'}\le 2mm'\quad(1\le s\le k_0),\qquad
 \sum_{i=0}^{k_0}x_{i,m}=x_m,\qquad
 \sum_{r=0}^{k_0-1}B_r^{mm'}(t)=0 ,
\]
such that for every ordered list $y_0<\cdots<y_{k_0}$ with gaps at least
$\theta$ and allowed multiplicities $m_0,\dots,m_{k_0}$,
\begin{equation}\label{eq:cert}
 \alpha(y_{k_0}-y_0)+
 \sum_{0\le i<j\le k_0} W_{ij}^{m_im_j}\wh f(y_j-y_i)^2
 +\sum_{r=0}^{k_0-1} B_r^{m_rm_{r+1}}(y_{r+1}-y_r)
 \ \ge\ \sum_{i=0}^{k_0}x_{i,m_i}.
\end{equation}
In row~S all multiplicities are one. The rational data are
\cite[Tables~7--9]{Kna} for row~D and \cite[Tables~10--11]{Kna} for row~S.
We invoke \eqref{eq:cert} as a theorem. The seven-point computation for
row~D is described in \cite[\S4]{Kna}; the eight-point computation for row~S
is described in \cite[\S5, proof of Proposition~5.3]{Kna}.

\subsection{Auxiliary bounds for the two densities}
Let $\sinc(t)=\sin(\pi t)/(\pi t)$, with $\sinc(0)=1$. We use the majorant
\[
 G_f(u)=\gamma_0\big(\sinc(\theta(u-1/2))+\sinc(\theta(u+1/2))\big)^2
 \ge f(u).
\]
Its Fourier transform, $\gamma_0$ times the self-convolution of
$(2/\theta)\cos(\pi v)\1_{|v|\le\theta/2}$, is continuous, vanishes for
$|v|\ge\theta$, and
\[
 \wh G_f(0)=\frac{2\gamma_0}{\theta}(1+\sinc(\theta))
 <\begin{cases}1.672&({\rm D}),\\1.790&({\rm S}).\end{cases}
\]
Moreover $\wh f$ decreases on $[0,\theta]$, because its derivative is
$-4\pi\int_0^{1/2}u f(u)\sin(2\pi t u)\dd u\le0$, and integrating the cosine
polynomials gives
\[
 \wh f(\theta)=\sinc(\theta)
       \Big(1+\sum_j\frac{(-1)^ja_j\theta^2}{\theta^2-j^2}\Big)
 >\begin{cases}0.256&({\rm D}),\\0.226&({\rm S}).\end{cases}
\]
Hence $\wh f(t)^2\ge0.06$ for $|t|\le\theta$ in row~D and $\wh f(t)^2\ge0.05$
in row~S.

Let $\pi_0=3141592653589793/10^{15}$, so that $\pi_0<\pi<\pi_0+10^{-15}$. For
$|t|\le1$ the sums $\widetilde\cos(t)$ and $\widetilde\sinc(t)$ of
$(-1)^j(\pi_0 t)^{2j}/(2j)!$ and $(-1)^j(\pi_0 t)^{2j}/(2j+1)!$ over
$0\le j\le22$ approximate $\cos(\pi t)$ and $\sinc(t)$. The Taylor error at
$\pi_0t$ is below $4^{46}/46!<10^{-29}$, and replacing $\pi$ by $\pi_0$ changes
the cosine and the sinc function by at most $10^{-15}$, by the representation
$\sinc(t)=\int_0^1\cos(\pi vt)\dd v$. With $\widetilde\sinc(\theta)$ in the two
formulas above, the first values lie in $(1.6710,1.6711)$ and
$(1.7894,1.7895)$, and the second in $(0.2565,0.2566)$ and
$(0.2260,0.2261)$.

For the majorant on $[0,1/2]$, at each mesh point $u=i/1000$, $0\le i\le500$,
the rational number
\[
 \gamma_0\big(\widetilde\sinc(\theta(u-1/2))+\widetilde\sinc(\theta(u+1/2))\big)^2
 -1-\sum_j a_j\widetilde\cos_j(u)
\]
exceeds $5/10000$ in row~D and $51/1000$ in row~S, where
$\widetilde\cos_0=1$, $\widetilde\cos_1(u)=\widetilde\cos(2u)$ and
$\widetilde\cos_j=2\widetilde\cos_1\widetilde\cos_{j-1}-\widetilde\cos_{j-2}$
for $j\ge2$ approximate $\cos(2\pi ju)$ by the recurrence
$\cos((j+1)t)=2\cos(t)\cos(jt)-\cos((j-1)t)$. The recurrence errs by less than $10^{-9}$, since the initial error is at most
$2\cdot10^{-15}$ and the error $E_j$ satisfies
$E_j\le(2+10^{-13})E_{j-1}+E_{j-2}+4\cdot10^{-15}$, which gives the bound for
$j\le10$ by iteration. The errors in the sinc functions change the majorant
by less than $10^{-12}$. On this interval $f$ is given by its smooth formula
from inside, and the second derivative of $G_f-f$ has absolute value below
$500$, because $|\sinc^{(j)}|\le\pi^j$ by the integral representation,
$\gamma_0\le0.65$, and $\sum j^2|a_j|\le10\sum j|a_j|<7.4$. Linear interpolation therefore errs by at most $500/(8\cdot10^6)$, so the
majorant holds
on $[0,1/2]$, hence on $[-1/2,1/2]$ by evenness, and elsewhere by
nonnegativity.

We also need $C_b(f)$ at $b=1$. By orthogonality $\int f^2=1+\frac12\sum
a_j^2$. On $[-1/2,1/2]$ the function $\int |v-w|f(w)\dd w$ is even with second
derivative $2f$, so it equals
\[
 v^2+\frac14+\sum_j\frac{(-1)^ja_j}{2\pi^2j^2}
 -\sum_{j}\frac{a_j\cos(2\pi jv)}{2\pi^2j^2},
\]
the constant being fixed by its value $1/2$ at $v=1/2$. Since $\int_{-1/2}^{1/2}v^2\cos(2\pi j v)\dd v=(-1)^j/(2\pi^2j^2)$ by parts,
integrating against $f$ and adding $\int f^2$ yields
\begin{equation}\label{eq:C1}
 C_1(f)=\frac43+\frac12\sum_j a_j^2+
 \frac1{\pi^2}\sum_j\frac{(-1)^ja_j-a_j^2/4}{j^2}.
\end{equation}
The sums of squares are $0.041072622695$ (row D) and $0.017361843122$ (row S),
and the last sums before division by $\pi^2$ lie between $-0.208887083$ and
$-0.208887082$, and between $-0.138835548$ and $-0.138835547$; the upper
endpoint for $\pi$ is used in the negative term.

\subsection{From separated lists to all Gram matrices}
Let $Y$ be a finite set of points $y_i$ with multiplicities $m_i$ allowed for
the row in question. We claim that
\begin{equation}\label{eq:gram}
 \tr\phi_c(G)\ge
 \sum_i m_i^2+\sum_i x_{m_i}
       -k_0\alpha\,(\max Y-\min Y)-O(1),
 \qquad G_{ij}=\sqrt{m_i m_j}\wh f(y_i-y_j),
\end{equation}
with a constant independent of $Y$. First let $Y$ be $\theta$-separated. For complex scalars $a_i'$,
\[
 \sum_{i,j}a_i'\ol{a_j'}\wh f(y_i-y_j)
 =\int f(u)\Big|\sum_i a_i'e(-uy_i)\Big|^2\dd u
 \le\wh G_f(0)\sum_i|a_i'|^2,
\]
by the majorant and the support of its Fourier transform. Replacing $a_i'$ by
$\sqrt{m_i}a_i'$ bounds the largest eigenvalue of $G$ by $2\cdot1.672<67/20$
in row~D and by $1.790<2$ in row~S. Hence on this set
$\tr\phi_c(G)=\tr G^2=\sum_i m_i^2+2\sum_{i<j}m_im_j \wh f(y_i-y_j)^2$.

Add \eqref{eq:cert} over all lists of $k_0+1$ consecutive points. For at most $k_0$ points the bounded sum of the $x_{m_i}$ is absorbed in
$O(1)$. Otherwise a pair at index distance
$s\le k_0$ occurs in at most one list for each position $(i,i+s)$, so its
total coefficient is at most twice the product of its multiplicities, and no
other pair occurs. Each gap is counted at most $k_0$ times. At each of the
$k_0+1$ positions all but $k_0$ points occur, so the right sides add up to at
least $\sum_i x_{m_i}-O(1)$. A gap that occurs at every position contributes
zero to the correction terms, because the adjacent multiplicities do not
change and $\sum_r B_r^{mm'}=0$. Only the first and last $k_0$ gaps can fail to, and they total $O(1)$. This proves
\eqref{eq:gram} for separated sets.

For an arbitrary set choose successively disjoint pairs at distance less than
$\theta$ until no further pair can be chosen; the remaining set is separated.
Compress $G$ to the partition formed by the pairs and the remaining set. The
sum of $\tr\phi_c$ over these principal blocks is at most $\tr\phi_c(G)$:
in the union of orthonormal eigenbases of the blocks, the diagonal entries of
$G$ are the block eigenvalues, each is a convex combination of the
eigenvalues of $G$ with the squared overlaps as coefficients, and Jensen's
inequality for the convex function $\phi_c$ gives the claim after summation.

A pair with multiplicities $m,m'$ has diagonal entries $m,m'$ and an
off-diagonal entry of absolute value $t\sqrt{mm'}$ with $t=|\wh f(y_i-y_j)|$,
where $t^2\ge0.06$ in row~D and $t^2\ge0.05$ in row~S. Its eigenvalues are
$(m+m'\pm\sqrt{(m-m')^2+4mm't^2})/2$, and by convexity the sum of their $\phi_c$-values is nondecreasing in $t$,
their sum being fixed and their difference increasing. At $t^2=0.06$ in row~D and $t^2=0.05$ in row~S the
larger eigenvalue is at most $2+2\sqrt{0.06}<67/20$ and $1+\sqrt{0.05}<2$
respectively, so the pair contributes at least $m^2+(m')^2+0.12\,mm'$ in
row~D and $m^2+(m')^2+0.10\,mm'$ in row~S. In row~D the three possible extra
contributions $0.12$, $0.24$, $0.48$ exceed $2x_1$, $x_1+x_2$, $2x_2$, and in
row~S the extra contribution $0.10$ exceeds $2x_1$. Adding these estimates to
the separated estimate for the remaining set, whose diameter is at most that
of $Y$, proves \eqref{eq:gram}.

\section{The harmonic proportions}\label{sec:finish}
We deduce the harmonic lower bounds from \eqref{eq:pair} and
\eqref{eq:gram}. Fix $Q$ in \eqref{eq:pair} and $H,b$ as in Section~\ref{sec:explicit}. The central interval is
$[-(1-2\xi)T,(1-2\xi)T]$. By \eqref{eq:count} applied to the two end
intervals, $O(\xi \mathcal M+T)$ points $z_\rho$ with real part in $[-T,T]$ lie
outside the central interval, with an absolute implied constant for fixed
$n$ and spectral support.

\subsection{Simple zeros on the critical line}
Use row~S with $c=2$, select all simple real points of the central interval,
and let $s$ be their number. Then $\tr A_1=s$,
$n_+\le(N(T,F)-s)/2+O(\xi \mathcal M)+O(T)$, since each other real point in the central interval and each nonreal pair
carries at least two zeros counted with multiplicity, and the exceptions at
the ends were just bounded.
By \eqref{eq:inertia} and \eqref{eq:gram},
\begin{align*}
 \tr \mathcal A^2
 &\ge4\tr \mathcal A-2(N(T,F)-s)-4s+(1+x_1)s-14\alpha b\mathcal M-O(\xi \mathcal M+T)\\
 &\ge4\tr \mathcal A-2N(T,F)-(1-x_1)N_0(T,F)-14\alpha b\mathcal M-O(\xi \mathcal M+T),
\end{align*}
where the second line uses $s\le N_0(T,F)$ and $1-x_1>0$. Average and divide by
$2\mathcal M$. By \eqref{eq:count}, $N(T,F)/(2\mathcal M)=1+o(1)$ uniformly, and by
\eqref{eq:trace}, \eqref{eq:operator} and \eqref{eq:pair},
\[
 (1-x_1)\liminf_T\E_{h,Q}\frac{N_0(T,F)}{N(T,F)}
  \ge \frac{4\int H-\|H\|_2^2 C_b(f)}{2}-2-7\alpha b-O(\xi).
\]
Let $\xi\to0$, so that $\int H/2$ and $\|H\|_2^2/2$, which lie in $[1-2\xi,1]$,
tend to one. As $7\alpha=0.004389$ and $1-x_1=0.991278$, this gives
the right side of \eqref{eq:simple} at $b$, using also nonnegativity.

\subsection{Distinct zeros}
Use row~D with $c=67/20$ and select the real points of the central interval
of multiplicity one or two. In \eqref{eq:inertia} and \eqref{eq:gram} the
quantity subtracted from $2c\tr \mathcal A$ for a selected point of
multiplicity $m$ is $2cm-m^2-x_m=3.684917\,m+1.960733$ for $m=1,2$, where
$3.684917=2c-3+x_1-x_2$ and $1.960733=2-2x_1+x_2$. For a remaining real point
or nonreal pair it is at most $c^2=11.2225$ by the bound for the positive
index. For $m\ge3$ we have $3.684917\,m+1.960733\ge13.015484>c^2$, and for a
nonreal pair of multiplicity $m\ge1$ each,
$2(3.684917\,m+1.960733)\ge11.291300>c^2$. The exceptions at the ends contribute at most a constant times their number,
so the total subtracted is at most $3.684917\,N(T,F)+1.960733\,N_{\rm d}(T,F)+O(\xi \mathcal M+T)$, and
\[
 \tr \mathcal A^2\ge 2c\tr \mathcal A-3.684917\,N(T,F)-1.960733\,N_{\rm d}(T,F)
                    -12\alpha b\mathcal M-O(\xi \mathcal M+T).
\]
Dividing by $2\mathcal M$ as before gives
\[
 1.960733\liminf_T\E_{h,Q}\frac{N_{\rm d}(T,F)}{N(T,F)}\ge
  \frac{2c\int H-\|H\|_2^2 C_b(f)}{2}-3.684917-6\alpha b-O(\xi).
\]
Let $\xi\to0$. Since $2c-3.684917=3+x_2-x_1=3.015083$ and $6\alpha=0.037314$,
this gives the right side of \eqref{eq:distinct} at $b$, using also
nonnegativity.

\subsection{Further bounds for small support}
For $Q=P B_F(u_0,v_0)$ use the density $f_b$ of Section~\ref{sec:explicit}.
Write $p(t)=1/12-t^2$; all integrals in the next calculation are over
$[-1/2,1/2]$ in each variable. We have $\int p=0$, $\int p^2=1/180$ and
\[
 \iint |t-v|p(t)\dd t\dd v
 =\int(t^2+1/4)p(t)\dd t=-1/180 .
\]
The function $p_1(t)=t/12-t^3/3$ satisfies $p_1'=p$ and $p_1(\pm1/2)=0$, so
integration by parts first in $t$ gives
\[
 \iint |t-v|p(t)p(v)\dd t\dd v
 =-\int p_1(t)\left(\int\sgn(t-v)p(v)\dd v\right)\dd t
 =-2\int p_1^2=-1/3780 .
\]
As $\iint |t-v|\dd t\dd v=1/3$, expanding gives
\[
 C_b(f_b)=b^{-1}(1+b^4/180)+b(1/3-2b^2/180-b^4/3780)
 =\frac1b+\frac b3-\frac{b^3}{180}-\frac{b^5}{3780}.
\]

For the simple count select the same $s$ points as before. The Gram matrix has trace and size $s$, so Jensen's inequality for the
convex $\phi_2$ gives $\tr\phi_2(G)\ge s\phi_2(1)=s$ for $s>0$, and
trivially for $s=0$. Thus \eqref{eq:inertia} gives
\[
 \tr \mathcal A^2\ge4\tr \mathcal A-2N(T,F)-N_0(T,F)-O(\xi \mathcal M+T).
\]
Averaging, dividing by $2\mathcal M$ and applying \eqref{eq:trace},
\eqref{eq:operator}, \eqref{eq:pair} and $\xi\to0$ gives the lower bound
$2-C_b(f_b)$ for the average of $N_0(T,F)/N(T,F)$.

\subsection{The reciprocal of the distinct proportion}
With the additional prime weight choose $f=f_b$; for $Q=P$ and $n\ge5$ choose
$f=f_D$ and $b=1+\delta_n$. The image of $\mathcal A$ lies in the span of the vectors indexed by the
distinct points, both members of each nonreal pair included, so $\rank\mathcal A\le N_{\rm d}(T,F)$, and
Cauchy--Schwarz on the nonzero eigenvalues gives
$|\tr \mathcal A|^2\le N_{\rm d}(T,F)\tr \mathcal A^2$. By \eqref{eq:count} and
\eqref{eq:trace}, $N(T,F)/\mathcal M=2+o(1)$ and $\tr \mathcal A/\mathcal M=\int H+o(1)$ uniformly.
Hence
\[
 \frac{N(T,F)}{N_{\rm d}(T,F)}\le (1+o(1))\frac{2}{(\int H)^2}\frac{\tr \mathcal A^2}{\mathcal M}.
\]
Applying \eqref{eq:operator} and \eqref{eq:pair} and letting $\xi\to0$, so
that $\int H$ and $\|H\|_2^2$ tend to two, gives
\begin{equation}\label{eq:reciprocal}
 \limsup_T \E_{h,Q}\frac{N(T,F)}{N_{\rm d}(T,F)}\le C_b(f).
\end{equation}
With the additional prime weight, Cauchy--Schwarz bounds
$\E_{h,Q}[N_{\rm d}(T,F)/N(T,F)]$ below by the reciprocal of
$\E_{h,Q}[N(T,F)/N_{\rm d}(T,F)]$, so the lower limit is at least $1/C_b(f_b)$.

\subsection{The weighted bounds at the endpoints of the support}
For $Q=P$ the bounds for $f_S$ and $f_D$ hold with $b=1+\delta_n$ for every
fixed $\delta_n$ below the value in \eqref{eq:gain}. We let $\delta_n$ tend to this value after the lower limit in $T$ (the upper
limit for \eqref{eq:reciprocal}), and with the additional prime weight we
let $b\uparrow B_n(u_0,v_0)$. With $\delta_n$ now equal to its value in
\eqref{eq:gain}, continuity gives
\begin{equation}\label{eq:weightedzero}
 \liminf_T\E_h\Big[Q_F\frac{N_0(T,F)}{N(T,F)}\Big]
 \ge \left(\lim_T\E_h Q_F\right)
 \begin{cases}
 c_S(1+\delta_n),&Q=P,\\
 q_S(B_n(u_0,v_0)),&Q=P B_F(u_0,v_0),
 \end{cases}
\end{equation}
and the same holds with $N_{\rm d}(T,F)$, $c_D$ and $q_D$ in place of
$N_0(T,F)$, $c_S$ and $q_S$. For $P=1$ without a prime weight this and
Section~\ref{sec:regions} give \eqref{eq:h}. The inequality extends to continuous nonnegative $P$ on the fixed compact
sets of local parameters. Approximate $\sqrt P$ uniformly by polynomials in
the characters and take absolute squares; both averages change by
$O(\|P-P_{\rm approx}\|_\infty)$ by \eqref{eq:det}, since the proportions lie in $[0,1]$.
For $n\ge5$ the same approximation extends the fixed-local endpoint of
\eqref{eq:reciprocal} with $Q=P$ to these continuous weights:
\[
 \limsup_T\E_h\Big[P\frac{N(T,F)}{N_{\rm d}(T,F)}\Big]
 \le C_{1+\delta_n}(f_D)\lim_T\E_hP,
\]
where $\delta_n$ has the value in \eqref{eq:gain}. The approximation is
valid because the bound with $P=1$ controls
$\limsup_T\E_h[N(T,F)/N_{\rm d}(T,F)]$.

\section{Transfer to natural weights}\label{sec:transfer}
We transfer the harmonic bounds to natural weights. The natural average of a
function $Z$ of $F$ is $\E_h(\Ld Z)/\E_h \Ld$, so for the proportions a lower
bound for the numerator suffices.

\subsection{A long positive sum}
Write $\RS=\sum_{m\ge1} r_F(m)m^{-s}$. The coefficients are nonnegative,
since
\[
 \log L_p(s,F\times\widetilde F)=\sum_{l\ge1}
 \frac{|\sum_j\al_{j,F}(p)^l|^2}{l p^{ls}} .
\]
For smooth nonnegative $V$ with compact support in $(n(n-1)/2,\infty)$ and
$\int V=1$, uniformly on the cuspidal support,
\begin{equation}\label{eq:long}
 \frac1{\log T}\sum_m\frac{r_F(m)}m V\Big(\frac{\log m}{\log T}\Big)
 =\Ld+o(1).
\end{equation}
The Mellin integral over $\Re z=1$ has integrand
$L(1+z,F\times\widetilde F)\int V(t)T^{tz}\dd t$ with measure
$\dd z/(2\pi\ii)$. Shifting to $\Re z=-1/2$ crosses only the pole at zero,
with the stated residue. At $1/2+\ii v$ the analytic conductor is
$\ll T^{n(n-1)}(2+|v|)^{n^2}$, since the $n$ diagonal gamma shifts are zero and
the other $n(n-1)$ are $O(T)$. Convexity for the Rankin--Selberg
function with its pole removed gives $\ll_\ep T^{n(n-1)/4+\ep}(2+|v|)^{O_n(1)}$
there, by Li's bound near the line $\Re s=1$ \cite[Theorem~2]{LiC} and the
functional equation (absolute convergence at $1+\ep'$ with Li's bound,
Stirling's formula at $-\ep'$, interpolation after multiplying by
$(s-1)/(s+1)$, with $\ep'$ small). If $V$ is supported above $n(n-1)/2+\xi$, $\xi>0$, the inner integral on the new
line is
$\ll_{V,m'} T^{-n(n-1)/4-\xi/2}(1+|v|)^{-m'}$ for each integer $m'\ge0$, by
integration by parts in $t$ against $T^{tz}$. Taking $m'$ large and $\ep<\xi/2$ justifies the shift.

\subsection{The contribution of small primes}
Fix $0<\beta<\fa_1$ and $y\ge2$, and put
\[
 P_y(F)=\prod_{p\le y}(1-1/p)L_p(1,F\times\widetilde F).
\]
The local factors are continuous and positive on the compact sets of
local parameters: the ratios in the self-pair Euler factors at one have
moduli at most $p^{-2\theta_n}$ by \eqref{eq:sat}, and their Euler
logarithms have nonnegative real coefficients. Define a positive finite measure
$\sigma_{F,T,y}$ on $[0,\infty)$ by keeping all local terms for $p\le y$ and
only the exponential of the linear term of the local logarithm for
$y<p\le T^\beta$: its Laplace transform at $z\ge0$ is
\begin{equation}\label{eq:sigma}
 \frac1{\log T}\prod_{p\le y}L_p(1+z/\log T,F\times\widetilde F)
 \exp\Big(\sum_{y<p\le T^\beta}
       \frac{|\la_F(p)|^2}{p}\exp(-z\log p/\log T)\Big),
\end{equation}
with the mass for an integer $m$ placed at $\log m/\log T$.
For every fixed $0<\beta<\fa_1$, every continuous compactly supported
$V$ on $[0,\infty)$ and every $\eta>0$, we have
\begin{equation}\label{eq:smooth}
 \lim_{y\to\infty}\limsup_{T\to\infty}\mathbb P_h\!\left(
 \left|\int V(t)\dd\sigma_{F,T,y}(t)
 -P_y(F)\int_0^\infty V(t)\rho(t/\beta)\dd t\right|>\eta\right)=0.
\end{equation}
Here $\mathbb P_h$ denotes the normalized harmonic law at height $T$.
No convergence to this density at a fixed cutoff $y$ is asserted.

Under independent Haar measures at the primes, with expectation $\E_0$,
\begin{equation}\label{eq:local}
 \E_0 P_y\to \zeta(2)\cdots\zeta(n),\qquad \sup_y\E_0 P_y^2<\infty .
\end{equation}
The Cauchy identity and orthogonality give
$\E_0 L_p(1,F\times\widetilde F)=\prod_{j=1}^n(1-p^{-j})^{-1}$, since every partition character has mean square one and the partitions of
length at most $n$ are generated by columns of heights $1,\ldots,n$. For the second moment use the uniform expansion $(1-1/p)L_p(1,F\times\widetilde F)=1+(|\la_F(p)|^2-1)/p+O_n(p^{-2})$,
from the $n^2$ geometric series of ratio of modulus $1/p$; the linear term has
mean zero, so the mean square is $1+O_n(p^{-2})$, and independence proves both
assertions. Hence $P_y$ is bounded in probability in the two limits, by
\eqref{eq:mass} at fixed primes, continuous approximation and Markov's
inequality.

For fixed $z\ge0$ put
\[
 D_{T,y}(z)=\sum_{y<p\le T^\beta}
  \frac{|\la_F(p)|^2-1}{p}e^{-z\log p/\log T}.
\]
By \eqref{eq:var} and Chebyshev's inequality, for each $\eta>0$,
$\lim_{y\to\infty}\limsup_{T\to\infty}
\mathbb P_h(|D_{T,y}(z)|>\eta)=0$.
For fixed $y,z$ the finite product in \eqref{eq:sigma} may be evaluated
at one with relative error $o_{T\to\infty}(1)$ uniformly in $F$, by
\eqref{eq:sat}. Mertens' prime product formula gives
\[
 \frac1{\log T}\prod_{p\le y}(1-1/p)^{-1}
 \exp\Big(\sum_{y<p\le T^\beta}1/p\Big)
 = e^{\gamma_{\rm E}}\beta\big(1+O(1/y)+o_{T\to\infty}(1)\big),
\]
by comparison with the product up to $T^\beta$, the discarded logarithm
being $O(\sum_{p>y}p^{-2})$. For fixed $y,z,\beta$ we also have
\[
 \sum_{y<p\le T^\beta}\frac{e^{-z\log p/\log T}-1}{p}
 \longrightarrow\int_0^\beta(e^{-zv}-1)\frac{\dd v}{v}.
\]
On $v\ge\ep'$ this follows from the reciprocal-prime Mertens formula and
step-function approximation. Below $\ep'$ use $|e^{-zv}-1|\le zv$ and
$\sum_{p\le x}(\log p)/p\ll\log(2x)$, and then let $\ep'\downarrow0$.
Thus the transform divided by $P_y(F)$ is
\[
 \big(H_\beta(z)+O_{\beta,z}(1/y)+o_{T\to\infty}(1)\big)e^{D_{T,y}(z)},
 \qquad H_\beta(z)=e^{\gamma_{\rm E}}\beta
 \exp\Big(\int_0^\beta(e^{-zv}-1)\frac{\dd v}{v}\Big),
\]
where the $o_{T\to\infty}(1)$ is for fixed $y,\beta,z$ and is uniform in
$F$. The tightness of $P_y$ in the iterated order, proved above using
\eqref{eq:local}, hence makes the difference of the transform and
$P_y(F)H_\beta(z)$ tend to zero in probability in that order.
The latter is the transform of $P_y(F)\rho(t/\beta)\dd t$:
Since $\rho(t)\le\rho(t-1)/t$ for $t>1$, all moments of $\rho$ are finite. If
$R(z)=\int_0^\infty e^{-zt}\rho(t)\dd t$, the same equation and Fubini's
theorem give $-R'(z)=R(z)(1-e^{-z})/z$, determining $R$ up to $R(0)$. Since $zR(z)\to1$ and
$\int_0^z(1-e^{-v})\dd v/v=\log z+\gamma_{\rm E}+o(1)$ as $z\to\infty$, the
latter by integration by parts from
$\int_0^\infty e^{-v}\log v\dd v=\Gamma'(1)=-\gamma_{\rm E}$, we have
$R(0)=e^{\gamma_{\rm E}}$, and scaling proves the claim.

At $z=0$ the transform estimate and the tightness of $P_y$ bound the two
total masses in probability in the same iterated order. Approximate $V(t)$
uniformly on $t\ge0$ by a polynomial in $e^{-t}$, using the continuous
extension by zero at $e^{-t}=0$. The error in the difference of integrals
is at most the uniform approximation error times the sum of the masses.
For each fixed polynomial, apply the iterated transform estimate at its
finitely many integer arguments. Choosing a large mass bound and then a
small approximation error proves \eqref{eq:smooth} in the stated order.

\subsection{Regions and denominators}\label{sec:regions}
Define the individual proportions by
\[
 U_{S,T}=N_0(T,F)/N(T,F),\qquad U_{D,T}=N_{\rm d}(T,F)/N(T,F).
\]
To pass from normalized means to pooled counts, write
$N(T,F)=2\mathcal M(1+e_{F,T})$ by \eqref{eq:count}, where
$\mathcal M=nT\log T/(2\pi)$ and $|e_{F,T}|\ll 1/\log T$ uniformly for
bounded $t/T$. For either of the nonnegative weights in
Theorem~\ref{thm:main}, denote its normalized mean by $\langle\cdot\rangle$.
The two proportions
$\langle(1+e_{F,T})U_{i,T}\rangle/\langle1+e_{F,T}\rangle$ and
$\langle U_{i,T}\rangle$ differ by at most
$2\sup_F|e_{F,T}|/(1-\sup_F|e_{F,T}|)$, since $0\le U_{i,T}\le1$.
The mass asymptotics in \eqref{eq:harm} and \eqref{eq:weyl} ensure the
required positive denominators for all sufficiently large $T$.

For a compact regular region $\Omega$, take upper and lower nonnegative
continuous permutation-invariant cutoffs of $\1_\Omega$ with compact
regular support and integrals tending to $\omega_\infty(\Omega)>0$.
Distance to $\Omega$ and to its complement gives such cutoffs by compactness
and the null-boundary condition. The numerator is bounded below by the lower
cutoff's numerator and the denominator above by the upper cutoff's mass.
Thus the two mass laws transfer every lower bound independent of the
weight to this region. If a natural region meets walls, apply
\eqref{eq:weyl} to the entire region for the denominator and use only
lower regular cutoffs for the numerator. The walls are a finite union of
hyperplanes and have zero $\omega_\infty$-measure, so the lower cutoffs
still exhaust its mass. Finally the pooled fraction across the available
reflection sectors is a convex combination of the separate fractions,
with weights proportional to the denominators. This preserves all lower
bounds that hold uniformly in the sectors, including a strict comparison
with a uniform positive margin at fixed $n$.

\section{The limiting distribution of the Rankin--Selberg coefficients and natural proportions}\label{sec:profiles}
We determine the limiting distribution of the coefficients of $\RS$ on the
logarithmic scale and deduce the natural bounds.

\subsection{The second moment of \texorpdfstring{$L(1,F,\Ad)$}{L(1,F,Ad)}}
\begin{lemma}\label{lem:ui}
For each fixed $n\ge4$ one has $\E_h \Ld^2\ll 1$.
\end{lemma}
\begin{proof}
Put $\sigma=1+1/\log T$. We first prove
$\E_h[(L(\sigma,F\times\widetilde F)/\zeta(\sigma))^2]\ll1$ by comparing short
polynomials in the characters with their Haar means. Fix $0<\eta<1/2$ and
suppose $\prod_l M_l^l\le T^\eta$ and $\prod_l N_l^l\le T^\eta$. Then
$\det\iota(M)=\prod_l M_l^{n-l}\le T^{(n-1)\eta}$, and the same holds for $N$.
The integral diagonal entries being positive, the factor before the power of
$T$ in \eqref{eq:cut} is at most $T^{2(n-1)\eta}$, and all cuts are excluded, since $i(n-i)\ge n-1$, for a sufficiently small localization
exponent. The localized trace over the full spectrum is then its diagonal. The full positive spectrum majorizes the cuspidal harmonic measure
with a fixed multiplier majorizing the spectral weight, as in the proof of
\eqref{eq:var}. Uniformly for polynomials $\mathcal Q$ in the characters
supported on indices with $\prod_l M_l^l\le T^\eta$, this proves
\begin{equation}\label{eq:ui-1}
 \E_h|\mathcal Q|^2\ll \E_0|\mathcal Q|^2.
\end{equation}
For a partition of size $k$, the contragredient character after reduction
by the determinant has size at most $(n-1)k$, with entries $\lambda_1-\lambda_{n+1-j}$. By the Littlewood--Richardson rule
the partitions in $|s_\lambda|^2$ have size at most $nk$ after removal of
full columns, so $\prod_l M_l^l\le p^{nk}$ for every resulting index at $p$. For
$|\sum_i\alpha_{i,F}(p)^j|^2$ the analogous bound is $p^{nj}$, by the expansion
into hooks in the proof of \eqref{eq:hook}.

Choose $B>1$ with $B(1-\theta_n)<1$ and set $Y=(\log T)^B$. Let $L_{\le Y}$ be the
Euler product of $\RS$ over $p\le Y$; its Dirichlet coefficients are
nonnegative. At $s=\sigma-\theta_n$, \eqref{eq:sat} gives
\[
 |\alpha_{i,F}(p)\overline{\alpha_{k,F}(p)}p^{-s}|
 \le p^{1-2\theta_n-s}=p^{-\theta_n-1/\log T}\le p^{-\theta_n}.
\]
Thus the local logarithms are bounded in absolute value by
$n^2\sum_{j\ge1}p^{-j\theta_n}/j\ll_n p^{-\theta_n}$. Summing over $p\le Y$
and bounding by the sum over all integers up to $Y$ gives
$\log L_{\le Y}(\sigma-\theta_n)\ll_n Y^{1-\theta_n}=o(\log T)$. Discarding the
terms $m>T^{\eta/n}$ in the series of $L_{\le Y}(\sigma)$ changes it by at
most
\[
 T^{-\eta\theta_n/n}L_{\le Y}(\sigma-\theta_n)
 =T^{-\eta\theta_n/n+o(1)}.
\]
The full and truncated series at $\sigma$ are both bounded by
$L_{\le Y}(\sigma-\theta_n)$ by nonnegativity, so their squares differ by
$T^{-\eta\theta_n/n+o(1)}$. The Cauchy identity
$r_F(p^k)=\sum_{|\lambda|=k}|s_\lambda(\alpha)|^2$ shows that every index in
the term at $m$ of the truncated sum satisfies
$\prod_l M_l^l\le m^n\le T^\eta$. Apply \eqref{eq:ui-1} after multiplying by
$\prod_{p\le Y}(1-p^{-\sigma})$; on the Haar torus the positive sum is at
most the full product. With $U_p$ independent Haar elements of $\SU(n)$ the
Euler factors satisfy
\[
 (1-p^{-\sigma})L_p(\sigma,F\times\widetilde F)
 =1+(|\tr U_p|^2-1)p^{-\sigma}+O_n(p^{-2\sigma}),
\]
so each mean square is $1+O_n(p^{-2})$, and independence gives
\begin{equation}\label{eq:ui-2}
 \E_h\left[\left(\prod_{p\le Y}(1-p^{-\sigma})L_p(\sigma,F\times\widetilde F)\right)^2\right]
 \ll1.
\end{equation}

Split the medium primes $Y<p\le T^v$, with $v>0$ fixed and small, into the
$O(\log\log T)$ blocks $P<p\le\min(P^2,T^v)$ starting at $P=Y$. Choose a fixed $J$ with
$2\theta_n(J+1)>1$. For $j\le J$ consider the centered variables
\[
 X_{p,j}=\frac{|\sum_i\alpha_{i,F}(p)^j|^2-
               \E_0|\tr U_p^j|^2}{j p^{j\sigma}}.
\]
Under Haar measure they are independent, real, of mean zero and bounded by
$c'_np^{-j}$, with $c'_n$ depending only on $n$. The exponential inequality for bounded variables (bound the
exponential by its chord and use the mean zero) gives $\E_0\exp(t\sum_p X_{p,j})\le\exp(c'_nt^2/P)$ for
real $t$, since $\sum_{p>P}p^{-2j}\ll1/P$. Optimizing the tail bounds and integrating gives
$\E_0|\sum_p X_{p,j}|^{2k}\le(c'_nk/P)^k$. Take
$k=\lfloor\eta\log T/(4nj\log P)\rfloor$, with $v$ small enough that $k\ge2$.
Every index in the expansion of $(\sum_p X_{p,j})^k$ satisfies
$\prod_l M_l^l\le P^{2njk}\le T^\eta$, so this moment bound holds also for $\E_h$ by \eqref{eq:ui-1}. Markov's inequality at level $(\log\log T)^{-2}$ gives an
exceptional probability $\ll(c'_nk(\log\log T)^4/P)^k\ll T^{-c_n}$ with $c_n>0$,
since $\log P\ge B\log\log T$, $\log k\le\log\log T+O(1)$ and
$k\log P\gg_n\log T$. The union over blocks and $j$ has polynomially small probability. Outside it the centered sums add up to $O(1)$; the Haar means are one for
$j=1$ and at most $n^2$ for $j\ge2$, so their contribution from the medium
primes minus the logarithm of the zeta function is $o(1)$. Powers $j>J$ contribute at most
$n^2\sum_{p>Y}\sum_{j>J}p^{-2j\theta_n}/j=o(1)$ by \eqref{eq:sat}. For primes $p>T^v$ the
positive Euler logarithm is at most
$(v\log T)^{-1}(-L'/L)(\sigma,F\times\widetilde F)\ll_{n,v}1$ by
\eqref{eq:block-logderivative}, and subtracting the logarithm of the zeta function only
lowers it. Outside the exceptional event the normalized products over medium and large
primes are thus bounded. On the exceptional event,
$L(\sigma,F\times\widetilde F)/\zeta(\sigma)=O_\ep(T^\ep)$ for every fixed
$\ep>0$: integrate the upper bound of \eqref{eq:block-logderivative}
for $F$ between $\sigma$ and $1+\ep'$, use Li's bound as in the proof of
\eqref{eq:long}, and choose $\ep'$ small. With $\ep<c_n/4$ the exceptional
event contributes $o(1)$ to the second moment, and \eqref{eq:ui-2} controls
its complement. Finally choose a fixed nonnegative smooth $V$ of mass one
supported in $(n(n-1)/2,\infty)$. The positive sum \eqref{eq:long} gives
\[
 \Ld+o(1)=\frac1{\log T}\sum_m\frac{r_F(m)}m V\Big(\frac{\log m}{\log T}\Big)
 \ll_V \frac{L(\sigma,F\times\widetilde F)}{\log T}\ll
 \frac{L(\sigma,F\times\widetilde F)}{\zeta(\sigma)},
\]
which proves the lemma.
\end{proof}

\subsection{The limiting density}
Fix $\alpha\in[\fa,\fa_1]$, with $\alpha=3$ for $n=4$, and put
$\mathcal L=n(n-1)/(2\alpha)$. By \eqref{eq:mass} the local distributions tend to independent Haar
measures and $\E_h\Ld\to\zeta(2)\cdots\zeta(n)$. Under
this independent Haar law, divide each factor of $P_y$ by its positive Haar
mean. The resulting positive martingale is bounded in $L^2$ by \eqref{eq:local},
and the products of the means tend to $\zeta(2)\cdots\zeta(n)$, so $P_y$
converges almost surely and in $L^2$ to a variable $P_\infty$ of mean
$\zeta(2)\cdots\zeta(n)$, positive because the variances of the centered linear terms of
$\log P_y$ and its uniform $O(p^{-2})$ tails are summable. Define positive
measures
\[
 M_T=\frac1{\alpha\log T}\sum_m\frac{r_F(m)}m\delta_{\log m/(\alpha\log T)},\quad
 \mathsf b_T=\sum_{T^\alpha<p<T^{2\fa_1}}\frac{|\lambda_F(p)|^2}p\delta_{\log p/(\alpha\log T)},
\]
the latter of bounded mass by \eqref{eq:det}. Let $\sigma_T$ be the
pushforward of $\sigma_{F,T,y}/\alpha$ under $u\mapsto u/\alpha$, where
the prime cutoff in \eqref{eq:sigma} is $T^\beta$. A test $V(t)$ of
$\sigma_T$ corresponds to $V(u/\alpha)/\alpha$ in \eqref{eq:smooth};
its approximating integral is $P_y(F)\int V(t)\rho(\alpha t/\beta)\dd t$.

Start with any sequence of heights tending to infinity. Choose
$0<\beta_j<\alpha$ increasing to $\alpha$, so every $\beta_j<\fa_1$.
Fix a countable test family $(V_\ell)$ dense in the compactly supported
continuous tests in the uniform norm on each compact support, including
compactly supported continuous majorants of $\1_{[0,k]}$ for every integer
$k\ge1$. At the fixed exponent $\beta_j$, use \eqref{eq:smooth} to choose
$y_j\ge j$, increasing and including at least the first $j$ primes, so that
for each of the first $j$ rescaled tests the upper limit of the probability
of an error greater than $1/j$ is less than $2^{-j-1}/j$.
With $\beta_j,y_j$ now fixed, take $T_j$ sufficiently far along the given
sequence, with $T_j>T_{j-1}$ and $y_j<T_j^{\beta_j}$, so that the probability
of any of these $j$ errors is at most $2^{-j}$. Also take $T_j$ large enough
that the joint law of $P_{y_j}(F)$ and the first $j$ local multisets is
within $1/j$ in bounded-Lipschitz distance of the law of the corresponding
tuple under independent Haar measures. This is possible by \eqref{eq:mass}
and continuity of $P_{y_j}$ at the finitely many primes up to $y_j$.
Use the sum of the bounded coordinate metrics on this tuple, so that
projection to a shorter tuple cannot enlarge the distance.

Under Haar, $P_{y_j}\to P_\infty$ in $L^2$ on the same probability space
as the local variables. Also, for each $\ell$,
$\int V_\ell(t)\rho(\alpha t/\beta_j)\dd t\to\int V_\ell(t)\rho(t)\dd t$
by uniform convergence of the densities on compact subsets of $[0,\infty)$.
Thus the approximation at $T_j$ gives joint convergence in distribution
of any finite list of tests of $\sigma_{T_j}$ and fixed local variables to
the corresponding tests of $P_\infty\rho(t)\dd t$ and the Haar variables.
The majorants give tightness of the masses on every compact interval;
together with the dense tests this gives joint convergence for the vague
topology on measures and the product topology on the local variables.
In the following we work along this subsequence, writing $T,\beta,y$ for
$T_j,\beta_j,y_j$.

The omitted terms of the Euler logarithm define a positive measure $\mathsf m_T$
with masses $|\sum_i\alpha_{i,F}(p)^j|^2/(jp^j)$ at $j\log p/(\alpha\log T)$,
and exactly
\begin{equation}\label{eq:profile-3}
 M_T=\sigma_T*\sum_{j\ge0}\mathsf m_T^{*j}/j!,\qquad \mathsf m_T^{*0}=\delta_0.
\end{equation}
For fixed $x>0$ set $\sigma_x=1+x/(2\alpha\log T)$, which belongs to
$(1,2]$ for all sufficiently large $T$. Since $\mathsf m_T$ uses only
omitted terms, the nonnegative series in \eqref{eq:block-logderivative}
for the single block $F$ gives
\begin{equation}\label{eq:profile-logderivative}
 \int t e^{-xt/2}\mathsf m_T(\dd t)
 \le \frac{1}{\alpha\log T}(-L'/L)(\sigma_x,F\times\widetilde F)\ll_x 1.
\end{equation}
Here each atom at $t=k\log p/(\alpha\log T)$ contributes the factor
$(\log p)p^{-k\sigma_x}/(\alpha\log T)$ times its squared power sum,
and $\|\Im\mu\|\ll T$ on the support. This bounds the masses on compact
intervals away from zero and gives, for $B\ge1$,
\[
 \int_{(B,\infty)} e^{-xt}\mathsf m_T(\dd t)\ll_x e^{-xB/2}.
\]
On $[0,1-\ep]$ the omitted powers with $j\ge2$ have expected mass
$O(\sum_{p>y,j\ge2}p^{-j}/j)=o(1)$ by \eqref{eq:hook}; no first powers are
omitted once $\beta/\alpha>1-\ep$. Fix $\ep>0$ small enough that
$\alpha(1+\ep)<n$ and $\alpha(1+\ep)<2\fa_1$. The same higher-power bound
holds on $[1-\ep,1+\ep]$, while \eqref{eq:tilt} bounds the expected
first-power mass there by $O(\ep)+o(1)$. In degree four we may take
$\ep<1/6$, so the prime mean here only uses primes below $T^{7/2}$ and the
higher powers are below $T^4$. This does not restrict the separate
variance estimate as $\beta$ tends to $3$; the averaged diagonal estimate
\eqref{eq:avdiag} uses \eqref{eq:one4} when $2\beta>7/2$.

By continuous majorants and Markov's inequality, the compact masses of
$\mathsf m_T$ are tight, and all limits are supported on $[1,\infty)$.
Shrinking the neighborhood of $1$ after taking the height limit shows that
there is no atom at $1$. The masses of $\mathsf b_T$ on compact subwindows
are bounded by \eqref{eq:det}, $\Ld$ is tight by Lemma~\ref{lem:ui}, and the
proportions lie in $[0,1]$. Pass to a further subsequence on which these
variables converge jointly with $\sigma_T$ and the fixed-prime data. Write
$\mathsf U_S$ and $\mathsf U_D$ for the limits of the two proportions,
$\mathsf m$ for the limit of $\mathsf m_T$, and $\mathsf b$ for the
restriction of the limit of $\mathsf b_T$ to $(1,2\fa_1/\alpha)$. Since
$y<T^\beta$ and $\beta<\alpha$, every first power in $\mathsf b_T$ occurs in
$\mathsf m_T$. Testing with continuous nonnegative functions supported
inside $(1,2\fa_1/\alpha)$ gives $\mathsf m\ge\mathsf b$.
The identity \eqref{eq:profile-3} passes to the limit, because the masses of compact intervals are bounded in probability, finite convolutions are continuous for compactly
supported test functions on measures on the half-line, and the tail of the
series is bounded by the tail of the exponential series of the mass of a compact interval.
Let $\mathsf d$ be the limit of $\Ld$ divided by
$P_\infty$. The limit of $M_T$ is then $P_\infty\Phi(t)\dd t$, where, using \eqref{eq:long} on $(\mathcal L,\infty)$,
\begin{equation}\label{eq:profile-4}
 \Phi=\rho*\sum_{j\ge0}\mathsf m^{*j}/j!,\qquad \Phi(t)=\mathsf d\ (t>\mathcal L),
 \qquad \Phi(t)\ge\rho(t),
\end{equation}
with $\Phi$ right-continuous, of locally finite variation by convolution with
the Dickman function extended by zero to $t<0$. Since $\E_h\Ld^2\ll1$ by Lemma~\ref{lem:ui}, the first
moments of $\Ld$ converge along the subsequence. Under the probability law with density
$P_\infty/(\zeta(2)\cdots\zeta(n))$ relative to the limiting joint law along the
subsequence, with expectation $\E_*$, we therefore have $\E_*\mathsf d=1$ and
\begin{equation}\label{eq:profile-5}
 \begin{gathered}
  \frac{\E_h[\Ld N_0(T,F)/N(T,F)]}{\E_h\Ld}\longrightarrow\E_*(\mathsf d\mathsf U_S),\\
  \E_*\mathsf U_i\ge c_i(1+\delta_n),\qquad
  \E_*\mathsf b(\dd t)=\dd t/t\quad (1<t<2\fa_1/\alpha),
 \end{gathered}
\end{equation}
and likewise with $N_{\rm d}(T,F)$ and $\mathsf U_D$; here $i=S,D$.
For the ratio in \eqref{eq:profile-5}, both $\Ld$ and its products with
the two proportions are uniformly integrable, since the proportions lie
in $[0,1]$ and Lemma~\ref{lem:ui} bounds the second moment of $\Ld$. Thus the
limiting expectation of the numerator is $\E[P_\infty\mathsf d\mathsf U_i]$
under the limiting harmonic law, and \eqref{eq:mass} gives the denominator.
For the harmonic inequalities first use \eqref{eq:weightedzero} at a fixed
local cutoff, then let the cutoff grow under the limiting law; the local
products converge to $P_\infty$ in $L^1$. For the mean and the mixed
inequalities, first apply \eqref{eq:tilt} and \eqref{eq:weightedzero} on
compact subwindows of $(1,2\fa_1/\alpha)$ with a fixed local weight. The
expected measures without a local weight converge vaguely to $\dd t/t$ by
\eqref{eq:tilt} and continuous approximation. Compact masses are bounded
by \eqref{eq:det}, so this is the mean measure of the limiting unweighted
$\mathsf b$ under the limiting harmonic law. Consequently fixed interior
endpoints have no atoms almost surely. This justifies taking the limit
of the window integrals with the fixed local weight and then replacing
it by $P_\infty$ in $L^1$, again using the deterministic mass bound.
Continuous test functions follow by partitioning interior intervals,
and open intervals follow by exhaustion. By
Section~\ref{sec:regions}, bounds for $\E_*(\mathsf d\mathsf U_S)$ and
$\E_*(\mathsf d\mathsf U_D)$ on every further subsequence bound
$\kappa_n(h)$ and $\kappa_n^{\rm d}(h)$. Letting $t\downarrow\mathcal L$
in \eqref{eq:profile-4} gives $\mathsf d\ge\rho(\mathcal L)>0$.
Define for $\Re z>0$
\begin{equation}\label{eq:profile-6}
 \Upsilon(z)=z\int_0^\infty \Phi(t)e^{-zt}\dd t
 =\exp\left(\int_1^\infty e^{-zt}(\mathsf m(\dd t)-\dd t/t)\right),
\end{equation}
by the transform of a convolution and the identity
\[
 z\int_0^\infty\rho(t)e^{-zt}\dd t=\exp\Big(-\int_1^\infty e^{-zt}\frac{\dd t}{t}\Big),
\]
which follows by differentiating its logarithm with the integral equation
and normalizing at real $z\to\infty$. The exponent converges absolutely, uniformly on $\Re z\ge x>0$, so
$\Upsilon$ has no zeros there and a bounded inverse. Since $\Phi=1$ below $1$ and $\Phi=\mathsf d$
above $\mathcal L$, integration by parts gives
$\Upsilon(z)=1+\int_{[1,\mathcal L]}e^{-zt}\,\dd \Phi(t)$, an entire function
with $\Upsilon(0)=\mathsf d$.
\begin{lemma}\label{lem:dbound}
$\rho(\mathcal L)\le \mathsf d\le2^\mathcal L$.
\end{lemma}
\begin{proof}
For fixed $\Re z>0$ the function
$e^{-\mathcal L w}\Upsilon(\bar z-w)/\Upsilon(z+w)$ is bounded and analytic on
$\Re w>0$, by the support $[1,\mathcal L]$ of the signed measure and the
bounded inverse in \eqref{eq:profile-6}, and it has modulus one on the
imaginary axis. The maximum principle for bounded functions on a half-plane
bounds its modulus by one, and differentiating the logarithm of the modulus
at $w=0^+$ gives $\Re(\Upsilon'/\Upsilon)(z)\ge-\mathcal L/2$. Therefore
$q=\Upsilon'/(\mathcal L \Upsilon+\Upsilon')$ is analytic with modulus at most
one. Also $e^zq(z)$ is bounded, since as $\Re z\to\infty$ the support of the
measure gives $\Upsilon=1+O(e^{-\Re z})$ and $\Upsilon'=O(e^{-\Re z})$. The
maximum principle on $\Re z\ge\ep$, with $\ep\downarrow0$, gives
$|q(z)|\le e^{-\Re z}$. On the positive real axis this gives
$\Upsilon'(x)/\Upsilon(x)=\mathcal L q(x)/(1-q(x))\ge-\mathcal L e^{-x}/(1+e^{-x})$,
and integrating from zero to infinity with $\Upsilon(0)=\mathsf d>0$ and
$\Upsilon(\infty)=1$ gives $\log \mathsf d\le \mathcal L\log2$.
\end{proof}

\subsection{Natural bounds for \texorpdfstring{$n\ge5$}{n >= 5}}
Let $n\ge5$ and $\alpha\in[n-2,n-3/2]$. For $Q=P_y$ the form of
\eqref{eq:reciprocal} at the endpoint gives
\[
 \limsup_T\E_h[P_yN(T,F)/N_{\rm d}(T,F)]\le C_{1+\delta_n}(f_D)\lim_T\E_h P_y.
\]
For fixed $y$ pass to the joint limit with $\min(R,N(T,F)/N_{\rm d}(T,F))$ ($R$ when $N_{\rm d}(T,F)=0$),
then let $R\to\infty$ by monotone convergence. Fatou's
lemma as $y\to\infty$ and \eqref{eq:local} give, after division by
$\zeta(2)\cdots\zeta(n)$,
\begin{equation}\label{eq:rec-7}
 \E_*(1/\mathsf U_D)\le C_{1+\delta_n}(f_D)< C_n,\qquad
 C_n=\begin{cases}1.266832&n=5,\\1.262958&n\ge6,\end{cases}
\end{equation}
where the last inequality follows by substituting the coefficients of $f_D$
in \eqref{eq:C1}, scaling the square norm by $1/(1+\delta_n)$ and the distance
integral by $1+\delta_n$, and adding $p_n(f_D)\delta_n^2$.

By \eqref{eq:profile-5}, $\E_* \mathsf b(\dd t)=\dd t/t$ on $1<t<(2n-3)/\alpha$. On
$1<t<(2n-3)/(2\alpha)$, $\mathsf b(\dd t)=\dd t/t$ almost surely. Indeed, for a
continuous compactly supported test function there, its sum against $\mathsf b_T$ minus its integral against $\dd t/t$ is, up to $o(1)$ by Mertens' theorem, a partial sum of \eqref{eq:var} with a fixed exponent below
$n-3/2$ and lower primes tending to infinity. A countable dense set of test
functions determines the measure, and the absolutely continuous change of
law preserves the identity. On $(2n-3)/(2\alpha)<t<(2n-3)/\alpha$,
\eqref{eq:weightedzero} with fixed local products, on finer and finer
intervals, and then the limiting product give
\begin{equation}\label{eq:newnat-5}
 \E_*[\mathsf U_i \mathsf b(\dd t)]\ge q_i(X(\alpha t)/n)\frac{\dd t}{t} ;
\end{equation}
for this passage we use the deterministic bound on compact ranges in
\eqref{eq:det} and the $L^1$ convergence of the local products.

Let $\varsigma(t)=-\rho'(t)/\rho(t)$ for $t>1$ and $\varsigma(t)=0$ for $0<t<1$.
On $(1,2)$, $\varsigma(t)=1/[t(1-\log t)]$ is strictly increasing. The
integral equation gives for $t>1$
\[
 \varsigma(t)^{-1}=\int_0^1\exp\left(-\int_{t-1}^{t-1+s}\varsigma(v)\dd v\right)\dd s,
\]
and for $t>2$, by differentiation,
\[
 \varsigma'(t)=\varsigma(t)^2\int_0^1\exp\left(-\int_{t-1}^{t-1+s}\varsigma(v)\dd v\right)
            (\varsigma(t-1+s)-\varsigma(t-1))\dd s.
\]
The right derivative at $2$ is positive, and at a first zero of the
continuous derivative on $(2,\infty)$ the integral would be positive, since
$\varsigma$ is strictly increasing on the preceding unit interval. Thus $\varsigma$
increases, with an upward jump at $1$, and $\log\rho$ is concave. For integers
$1\le j\le \mathcal L$ put $v_j=\min((2n-3)/\alpha,\mathcal L/j)$ and
\begin{equation}\label{eq:newnat-6}
\begin{split}
 D_j&=\int_1^{\min(v_j,(2n-3)/(2\alpha))}\rho(\mathcal L-jt)^{1/j}\frac{\dd t}{t},\\
 J_{i,j}&=\int_{(2n-3)/(2\alpha)}^{v_j}\rho(\mathcal L-jt)^{1/j}
 q_i(X(\alpha t)/n)\frac{\dd t}{t},\\
 W_j&=\int_1^{v_j}\rho(\mathcal L-jt)^{1/j}\frac{\dd t}{t} ,
\end{split}
\end{equation}
with integrals over empty intervals equal to zero, and let
$Y_j=\int_{(1,v_j)}\rho(\mathcal L-jt)^{1/j}\mathsf b(\dd t)$. The concavity of
$\log\rho$ gives
\[
 \rho\Big(\mathcal L-\sum_{k=1}^j t_k\Big)
 \ge\prod_{k=1}^j\rho(\mathcal L-jt_k)^{1/j}
 \qquad(1<t_k<v_j).
\]
Keeping these tuples in \eqref{eq:profile-4} and letting the argument
decrease to $\mathcal L$, dominated convergence on these bounded regions gives
\[
 \mathsf d\ge \rho(\mathcal L)+\sum_{j=1}^{\lfloor \mathcal L\rfloor}Y_j^j/j!.
\]
Put $z=\E_*\mathsf U_i$. Since $\mathsf b(\dd t)=\dd t/t$ on $(1,(2n-3)/(2\alpha))$ almost surely, \eqref{eq:newnat-5} and
\eqref{eq:newnat-6} give $\E_*[\mathsf U_iY_j]\ge z D_j+J_{i,j}$,
and Jensen's inequality for the probability with density $\mathsf U_i/z$ gives
\[
 \E_*[\mathsf U_iY_j^j]\ge
 \frac{(zD_j+J_{i,j})^j}{z^{j-1}}.
\]
Since $z\in[c_i(1+\delta_n),1]$, we obtain
\begin{equation}\label{eq:newnat-7}
 \kappa_n(h)\ge
 \min_{c_S(1+\delta_n)\le z\le1}
 \left\{\rho(\mathcal L)z+\sum_{j=1}^{\lfloor \mathcal L\rfloor}
 \frac{(zD_j+J_{S,j})^j}{j!z^{j-1}}\right\},
\end{equation}
and the same bound with $D$ in place of $S$ holds for $\kappa_n^{\rm d}(h)$.
For distinct zeros and each $j\ge2$,
\eqref{eq:rec-7}, H\"older's inequality and the concavity of the power
$1/(j-1)$ give
\[
 \E_*Y_j\le (\E_*[\mathsf U_DY_j^j])^{1/j}
                 (\E_*\mathsf U_D^{-1/(j-1)})^{(j-1)/j},
 \qquad \E_*[\mathsf U_DY_j^j]\ge W_j^j/C_n,
\]
so each term with $j\ge2$ of \eqref{eq:newnat-7} for distinct zeros may be
replaced by its maximum with $W_j^j/(C_nj!)$.

Independently of \eqref{eq:newnat-7}, let $0\le m\le\rho(\mathcal L)$. Since
$\mathsf d\in[m,2^\mathcal L]$ by Lemma~\ref{lem:dbound} and $\E_*\mathsf d=1$,
Cauchy--Schwarz gives
\[
 (1-m)^2\le \E_*[(\mathsf d-m)\mathsf U_D]\,\E_*[(\mathsf d-m)/\mathsf U_D],
\]
and the second factor is at most $1-m+(2^\mathcal L-m)(C_n-1)$, since
\[
 \E_*[(\mathsf d-m)/\mathsf U_D]=1-m+
       \E_*[(\mathsf d-m)(1/\mathsf U_D-1)]
 \le1-m+(2^\mathcal L-m)(C_n-1).
\]
It follows that
\begin{equation}\label{eq:newnat-8}
 \kappa_n^{\rm d}(h)\ge
 mc_D(1+\delta_n)+\frac{(1-m)^2}{1-m+(2^\mathcal L-m)(C_n-1)},
\end{equation}
which we use with $m=\rho(\mathcal L)$, or with a lower bound for it.
Taking $\alpha=n-3/2$ and $m=0$ gives
\begin{equation}\label{eq:newnat-9}
 \kappa_n^{\rm d}(h)\ge
 \frac1{1+0.27\cdot2^{n(n-1)/(2n-3)}}\qquad(n\ge5).
\end{equation}

The functions $q_i(b)$ are nondecreasing for $0\le b\le1$: for the
polynomial densities the derivative of the numerator is
$\int f_S^2/b^2-\iint |v-w|f_S(v)f_S(w)\dd v\dd w-0.004389>0$, and the same
with $f_D$ and $0.037314$, by \eqref{eq:C1}; for
$f_b$ it follows from the decrease of $C_b(f_b)$ in $b$. Moreover $c_D(1+\delta_n)>1/C_n$, by the rational computation listed in
Section~\ref{sec:statements}. In
\eqref{eq:newnat-8} put $x=1-m$; the second summand equals
$x^2/(C_nx+(C_n-1)(2^{\mathcal L}-1))$, and its derivative in $x$ is at most
$1/C_n$, because with $B=C_nx+(C_n-1)(2^{\mathcal L}-1)$,
\[
 1/C_n-(2xB-C_nx^2)/B^2=(B-C_nx)^2/(C_nB^2)\ge0.
\]
Since $c_D(1+\delta_n)>1/C_n$, the right side of \eqref{eq:newnat-8} is increasing
in $m$ for $m<1$, and it is decreasing in $2^{\mathcal L}$.

For $n\ge64$ we prove a simpler bound for simple zeros. Take
$\alpha=n-3/2$, $t_0=7/5$, $s=t_0-1/\log n>1$ and
$j=\lfloor\mathcal L/t_0\rfloor\ge1$. The window $[s,t_0]$ lies in
$(1,2\fa_1/\alpha)$ and in the $j$th convolution window up to its
endpoints. By \eqref{eq:profile-5} those endpoints carry no mass. For the
mixed short numerator one can use \eqref{eq:off} on this range: on a
fixed prime subwindow $[T^u,T^v]$, any bandwidth $b'$ strictly below
$(2\fa-v)/n$ gives comparable indices at most $T^{v+nb'}$, within
$T^{2\fa}$ by a fixed power. The normalization still uses
\eqref{eq:tilt}, whose diagonal prime bound is \eqref{eq:avdiag}.
On $[s,t_0]$,
\[
 X((n-3/2)t)/n\ge(2n-4-(n-3/2)t_0)/n
 =3/5-19/(10n)\ge73/128,
\]
so $q_S(b)\ge2-C_b(f_b)$ and the decrease of $C_b(f_b)$ in $b$ give
$q_S(X((n-3/2)t)/n)\ge2-128/73-(73/128)/3>1/20$, and the integral over that
interval is at least $1/(28\log n)$. Keeping only the term with $j$ primes in
\eqref{eq:newnat-7}, and using $z^{j-1}\le1$ and the decrease of $\rho$, we
get
\[
 \kappa_n(h)\ge
 \rho(\mathcal L-js)\frac{(1/(28\log n))^j}{j!}.
\]
The integral equation gives, for $x>1$,
$\rho(x)=x^{-1}\int_{x-1}^x\rho(v)\dd v\ge\rho(x-1/2)/(2x)$, and iterating
until the argument is at most one requires at most $2x$ steps, so
$\rho(x)\ge(2x)^{-2x}$. Now $x=\mathcal L-js<t_0+j/\log n$ and $2x\le n$,
since $j\le n/2$ and $n\ge64$, so $\rho(x)\ge n^{-2t_0}e^{-2j}$, which is also
true for $x\le1$. Using $e^{-2}>1/8$, $j!\le(n/2)^j$ and
$j\le \mathcal L/t_0\le(n+1)/(2t_0)$, we conclude
\begin{equation}\label{eq:newnat-10}
 \kappa_n(h)\ge
 n^{-14/5}(112n\log n)^{-5(n+1)/14}\qquad(n\ge64).
\end{equation}

\subsection{The strict rank comparison}\label{sec:rankbound}
It remains to prove the first bound for simple zeros; first let $n\ge32$. Substituting the coefficients of $f_S$ in \eqref{eq:C1} and using
\eqref{eq:simple} with $b=8/7$ gives $c_S(8/7)>0.73889578$. We have
\[
 \frac{n(n-1)}{2n-3}=\frac n2+\frac{n}{2(2n-3)}\le\frac n2+\frac34
 \qquad(n\ge6).
\]
For real $x\ge16$ put
\[
 \Xi(x)=(x-1)\log\Big(\frac{x\log(2x)}2\Big),\qquad G(x)=e^{-\Xi(x)},
\]
so that $G(n/2)=(4/(n\log n))^{(n-2)/2}$. We prove
\begin{equation}\label{eq:rho-rank}
 \rho(x+3/4)>\tfrac1{10}G(x)\qquad(x\ge16).
\end{equation}
Since $\rho$ is decreasing, keeping only the first term in
\eqref{eq:newnat-7} with $\alpha=n-3/2$ then suffices for $n\ge32$, because
$0.73889578/10>1/24$.

We first show that
\begin{equation}\label{eq:subsolution}
 \int_0^1 G(x-t)\dd t>(x+3/4)G(x)\qquad(x\ge17).
\end{equation}
Write $y=x-1\ge16$ and $\varkappa=\log(2y)$. Differentiation gives
\begin{align*}
 \Xi'(y)&=\varkappa+\log \varkappa-\log 4+(1-1/y)(1+1/\varkappa),\\
 \Xi''(y)&=\frac{1+1/\varkappa}{y}+\frac{1+1/\varkappa}{y^2}
          -\frac{1-1/y}{y\varkappa^2}>0 ,
\end{align*}
and $\varkappa>3$, so $\Xi'>0$. As $y\ge16$, $\varkappa/y<1/4$ (by monotonicity
and $\log32<4$) and $3(\varkappa+1)\le y$ (true at $16$, and $1-3/y>0$). Thus
\[
 \frac{e^{\Xi'(y)}}{y}
 =\frac{e\varkappa}{2}\exp\Big(\frac1\varkappa-\frac{1+1/\varkappa}{y}\Big)
 >\frac43\Big(\varkappa+\frac23\Big),
\]
by $e>8/3$ and $e^v\ge1+v$. On the other hand $\log(\varkappa/4)\le \varkappa/4-1$
gives $\Xi'(y)\le 5\varkappa/4+1/\varkappa$, so
\begin{align*}
 \frac{1+(y+7/4)\Xi'(y)}{y}
 &\le\frac{5\varkappa}{4}+\frac1{16}+\frac13+
      \frac74\Big(\frac5{16}+\frac1{48}\Big)
 =\frac{5\varkappa}{4}+\frac{47}{48}
 <\frac43\Big(\varkappa+\frac23\Big),
\end{align*}
the last inequality by $\varkappa>3$. It follows that
$(e^{\Xi'(y)}-1)/\Xi'(y)>y+7/4=x+3/4$. By the monotonicity of $\Xi'$,
$\Xi(x)-\Xi(x-t)\ge t\Xi'(y)$ for $0\le t\le1$, and integrating
$G(x-t)/G(x)\ge e^{t\Xi'(y)}$ proves \eqref{eq:subsolution}.

If \eqref{eq:rho-rank} holds on $[16,17]$, it holds for all $x\ge16$:
otherwise, at the first point $x>17$ of equality, the integral identity for
$\rho$ and \eqref{eq:subsolution} give
\[
 (x+3/4)\rho(x+3/4)
 =\int_0^1\rho(x+3/4-t)\dd t
 >\frac1{10}\int_0^1G(x-t)\dd t
 >\frac{x+3/4}{10}G(x),
\]
a contradiction.

For the initial interval and the ranks $5\le n\le31$ we use rational lower
bounds for $\rho$. Define $L_j=10^{40}$ for $0\le j\le1000$ and,
for $1000<j\le18000$,
\[
 L_j=\left\lfloor\frac{\sum_{k=j-999}^{j-1}L_k}{j-1}\right\rfloor .
\]
The integral equation and a right endpoint sum give
$L_j/10^{40}\le\rho(j/1000)$ by induction, after moving the last endpoint to the
left side before rounding down. For $z>1$ let
\[
 \ell(z)=2\sum_{j=0}^{31}
 \frac{1}{2j+1}\Big(\frac{z-1}{z+1}\Big)^{2j+1}<\log z,
\]
which follows by integrating the geometric series for $2/(1-t^2)$ from zero
to $(z-1)/(z+1)$; in particular $5\ell(2)>3.46$. For $k=0,\ldots,9$ put
$x_k=16+k/10$. On $[x_k,x_k+1/10]$ use the right endpoint for the decreasing
function $\rho(x+3/4)$ and the left endpoint for the decreasing function
$G(x)$. Since $\log(2x_k)\ge\log32>3.46$, the ten rational inequalities
\[
 \Big(\frac{10 L_{16850+100k}}{10^{40}}\Big)^{10}
 \Big(\frac{346 x_k}{200}\Big)^{150+k}>1
 \qquad(0\le k\le9)
\]
give \eqref{eq:rho-rank} on the initial interval after taking tenth roots.
For the ranks $5\le n\le31$ it suffices that
\[
 \Big(\frac{24L_{\lceil1000\,n(n-1)/(2n-3)\rceil}}{10^{40}}\,c_S(1+\delta_n)\Big)^2
 \Big(\frac{n\ell(n)}4\Big)^{n-2}>1
 \qquad(5\le n\le31),
\]
with $c_S(1+\delta_n)$ replaced by the rational lower bound obtained from
\eqref{eq:C1},
since $\ell(n)<\log n$, all quantities are positive, and taking square roots
proves the corollary.

\subsection{Evaluation of the natural bounds for \texorpdfstring{$n\ge5$}{n >= 5}}\label{sec:profile-numerics}
For the two printed degree-five natural constants take $\alpha=7/2$,
so that $\mathcal L=20/7$. In \eqref{eq:newnat-7} keep only its
zero-prime term. In \eqref{eq:newnat-8} use $m=0.06538$, which is
less than $\rho(20/7)$, and use $V_0=7.2458>2^{20/7}$ in the
denominator. Together with $c_S(287/255)\ge0.73505953$,
$c_D(287/255)\ge0.87021302$ and $C_5=1.266832$, this gives,
respectively, the rational lower bounds
\[
 m\cdot0.73505953,\qquad
 m\cdot0.87021302+
 \frac{(1-m)^2}{1-m+(V_0-m)(1.266832-1)},
\]
which are greater than $0.04805296$ and $0.36332568$.
For the Dickman comparison, write
\[
 \rho(20/7)=1-\log(20/7)+
 \int_0^{3/10}\frac{\log((1+w)/(1-w))}{1-w}\dd w .
\]
This follows by integrating the delay equation from $2$ and
substituting $w=1-2/t$. Bound the logarithm in the subtracted term
above by the first $40$ terms of $2\sum_{j\ge0}u^{2j+1}/(2j+1)$,
$u=(20/7-1)/(20/7+1)$, plus $2u^{81}/(81(1-u^2))$. Bound the integral
below by retaining $0\le j\le15$ of the same logarithm series at $w$
and $0\le k\le19$ of the geometric series. The resulting lower
bound exceeds $0.06538$. The other comparison follows by
$7.2458^7>2^{20}$. The bounds for $c_i$ use the same rational
comparisons as the harmonic entries. This degree-five certificate
does not use numerical quadrature of the positive-prime terms.

\subsection{The case \texorpdfstring{$n=4$}{n = 4}}
Take $n=4$, $\alpha=3$ and $\mathcal L=2$. The measure $\mathsf b$ is supported on
$(1,2)$, and we regard it as a measure on $[1,2]$. By \eqref{eq:profile-4},
$\mathsf m\ge\mathsf b$ and positivity, keeping the terms of the convolution with zero and
one factors and letting $t\downarrow2$ gives
\[
 \mathsf d\ge\rho(2)+\mathsf m([1,2])\ge\rho(2)+\mathsf b([1,2]),
\]
since the Dickman factor in the term with one factor tends to one on $[1,2]$
(dominated convergence, $\mathsf m$ being locally finite). By \eqref{eq:profile-5}, $\E_* \mathsf b([1,2])=\log2$ and
$\E_*\mathsf d=1$. Since $\rho(2)=1-\log2$, equality holds almost surely in
both inequalities, and $\mathsf m|_{[1,2]}=\mathsf b$; in particular the measure $\mathsf m$ has
no atoms at the endpoints. With $B=\mathsf b([1,2])$,
\begin{equation}\label{eq:fourprofile}
 \mathsf d=1-\log2+B,\qquad
 \Phi(t)=\begin{cases}
 1&0<t<1,\\
 1-\log t+\mathsf b([1,t])&1<t<2,\\
 \mathsf d&t>2 ,
 \end{cases}
\end{equation}
where the middle formula holds because no convolution of two measures
supported on $[1,\infty)$ contributes below two.

By \eqref{eq:profile-6}, the negative logarithmic derivative of
$\int_0^\infty \Phi(t)e^{-zt}\dd t$ is the Laplace transform of the positive
measure equal to $\dd t$ on $(0,1)$ and to $t\mathsf m(\dd t)$ on $[1,\infty)$:
differentiating the factor $1/z$ gives the transform of Lebesgue measure on
the half-line, and the derivative of the exponent in \eqref{eq:profile-6}
subtracts its restriction above one and adds the stated measure there. By
the uniqueness of Laplace transforms, for almost all $t>0$,
\[
 t\Phi(t)=\int_{[0,t]}\Phi(t-u)
 \left(\1_{(0,1)}(u)\dd u+u\mathsf m(\dd u)\right).
\]
For $t>4$ keep $u\le2$, where $\Phi(t-u)=\mathsf d>0$, so that
$t\mathsf d\ge \mathsf d(1+\int_1^2 u \mathsf b(\dd u))$. Letting $t\downarrow4$ through
the set of full measure gives
\begin{equation}\label{eq:fourrenewal}
 \int_1^2 t\,\mathsf b(\dd t)\le3.
\end{equation}

For $i=S,D$ define the finite positive measure
$\gamma_i(\dd t)=\E_*[(1-\mathsf U_i)\mathsf b(\dd t)]$. Then
\begin{gather*}
 \gamma_i\le\dd t/t,\qquad
 \int_1^2 t\gamma_i(\dd t)\le3(1-c_i(17/16)),\\
 \E_*[\mathsf d\mathsf U_i]\ge 1-(1-\log2)(1-c_i(17/16))-\gamma_i([1,2]),
\end{gather*}
the first two by \eqref{eq:profile-5} and \eqref{eq:fourrenewal}, and the
last by \eqref{eq:fourprofile}, $\E_*\mathsf d=1$ and $\E_*\mathsf U_i\ge c_i(17/16)$.
For a measure of mass $m$ dominated by $\dd t/t$ on $[1,2]$ the least possible
first moment is $e^m-1$. To see this, subtract the restriction of $\dd t/t$ to $[1,e^m]$
and integrate the difference against $t-e^m$, which is nonnegative by the sign
of the difference of the measures on each side. Consequently
$\gamma_S([1,2])\le\log(4-3c_S(17/16))$ and
\begin{equation}\label{eq:four-natural-S}
 \kappa_4(h)\ge 1-(1-\log2)(1-c_S(17/16))-\log(4-3c_S(17/16)).
\end{equation}
For distinct zeros, \eqref{eq:weightedzero} with the additional prime
weight, applied on finer and finer intervals in $(3,6)$ and with the weight
of the local product, gives
\[
 \E_*[\mathsf U_D \mathsf b(\dd t)]\ge q_D(1-t/2)\dd t/t\qquad(1<t<2).
\]
For this passage, given a sufficiently short fixed subwindow with
exponents $3<u'<v'<6$, take $b'<(4+u'/3-v')/4$. Then one can choose
$\max(1,v'+4b'-4)<s'<u'/3<2$ in \eqref{eq:two4}. As both window
endpoints tend to $3t$, the limiting bandwidth is $1-t/2$. Take the
height limit, remove the taper, and approach the bandwidth endpoint
before shrinking each window. In the integral needed at $v=41/25$ only
mixed numerator exponents in $(3,123/25)$ are required, whereas the
prime mean for the saturation argument uses $(3,6)$.
Here $q_D(b)\ge1/C_b(f_b)\ge b-b^3/3$ for $0<b\le1/2$, since $C_b(f_b)\le 1/b+b/3$ and
$1/(1+x)\ge1-x$ for $x\ge0$. Expanding this polynomial at $b=1-t/2$ gives
\[
 \gamma_D(\dd t)\le g_D(t)\dd t,\qquad
 g_D(t)=\frac{1}{3t}+\frac{t}{4}-\frac{t^2}{24}.
\]
For $1<v<2$ write $1=t/v+(1-t/v)$ in the integral for the mass; the first
moment bound controls the first term, and discarding the nonpositive part of
the second above $v$ and bounding the rest by $g_D$ gives
\begin{equation}\label{eq:four-natural-D}
 \kappa_4^{\rm d}(h)\ge 1-(1-\log2)(1-c_D(17/16))
 -\frac{3(1-c_D(17/16))}{v}-\int_1^v(1-t/v)g_D(t)\dd t.
\end{equation}
For $v=41/25$ the integral is evaluated using
\begin{equation}\label{eq:four-D-integral}
 \int_1^v(1-t/v)g_D(t)\dd t
 =\frac{\log v-(v-1)/v}{3}+\frac{v^2-1}{8}
  -\frac{v^3-1}{12v}-\frac{v^3-1}{72}+\frac{v^4-1}{96v}.
\end{equation}
Both lower bounds increase in the respective $c_i(17/16)$: the
derivatives are $1-\log2+3/(4-3c_S(17/16))$ and
$1-\log2+3/v$. With $c_S(17/16)>7112542491/10^{10}$ and
$c_D(17/16)>8576228024/10^{10}$, obtained by substitution in \eqref{eq:C1},
\eqref{eq:simple} and \eqref{eq:distinct} with the upper rational bound for
$\pi$, these bounds exceed $0.28747331$ and $0.63094645$. The logarithms are
bounded rationally by $u=(v-1)/(v+1)$ and the first $100$ terms of
$2\sum_{j\ge0}u^{2j+1}/(2j+1)$, with the positive tail bounded by
$2u^{201}/(201(1-u^2))$, and likewise for the other rational arguments of the
logarithm.
\subsection{Proofs of the introductory results}

\begin{proof}[Proof of Theorem~\ref{thm:intro}]
Take $P=1$ in \eqref{eq:weightedzero}. Substitution at the three bandwidth
endpoints gives the harmonic entries. For completeness, if $a_j$ are the
cosine coefficients of $f_i$, use the square norm $1+\sum_j a_j^2/2$
and the distance integral $1/3+R/\pi^2$, where by \eqref{eq:C1}
$R=\sum_j((-1)^ja_j-a_j^2/4)/j^2<0$ for both rows. The enclosure
\[
 3.141592653589793<\pi<3.141592653589794
\]
follows from $\pi=16\arctan(1/5)-4\arctan(1/239)$ using $28$ and $10$
terms, respectively, of the alternating arctangent series and the first
omitted term. The identity follows from the double-angle formula, since
$\tan(4\arctan(1/5))=120/119$ and
$4\arctan(1/5)-\arctan(1/239)\in(0,\pi/2)$ has tangent one.
Substituting the upper endpoint for $\pi$ gives a rational upper bound
for $C_b(f_i)$ and hence a rational lower bound for $c_i(b)$.
The following are lower evaluations in percent, rounded down:
\[
\begin{array}{c|rr}
 n &100c_S(1+\delta_n)&100c_D(1+\delta_n)\\ \hline
 4&71.125424911755&85.762280242196\\
 5&73.505953375955&87.021302417915\\
 \ge6&73.889578817040&87.185787071551
\end{array}
\]
The natural degree-four and
degree-five comparisons are \eqref{eq:four-natural-S},
\eqref{eq:four-natural-D} and the estimates in
Section~\ref{sec:profile-numerics}. Both natural estimates are strictly
positive in every degree by \eqref{eq:profile-5} and
$\mathsf d\ge\rho(\mathcal L)>0$. The region argument just proved gives
all conclusions in the required regions.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rank}]
Apply the strict comparison of Section~\ref{sec:rankbound}, followed by
\eqref{eq:newnat-9} and, for $n\ge64$, \eqref{eq:newnat-10}. The strict
comparison has a positive margin depending only on $n$, so it remains
strict upon passage to the region and pooling of the sectors.
\end{proof}

The question whether the harmonic constants remain valid for the natural
proportions is open. In the corresponding transfer argument the remaining
input would be that, for each fixed $r>0$, the regular harmonic probability
that the pole-removed completed self Rankin--Selberg function has a zero
within $r/\log T$ of $1$ tends to zero. None of the estimates proved here
requires this input.


\begin{thebibliography}{99}

\bibitem{AF} L.~Alp\"oge and R.~Furman, \emph{More than two thirds of the zeta
zeros are simple and on the critical line}, preprint (2026), arXiv:2608.13637.

\bibitem{BB} V.~Blomer and F.~Brumley, \emph{On the Ramanujan conjecture over
number fields}, Ann. of Math. (2) \textbf{174} (2011), 581--605.

\bibitem{BHM} V.~Blomer, G.~Harcos and P.~Maga, \emph{Analytic properties of
spherical cusp forms on $\GL(n)$}, J. Anal. Math. \textbf{140} (2020),
483--510.

\bibitem{BlN} V.~Blomer, \emph{Density theorems for $\GL(n)$}, Invent. Math.
\textbf{232} (2023), 683--711.

\bibitem{BM} V.~Blomer and S.~H. Man, \emph{Bounds for Kloosterman sums on
$\GL(n)$}, Math. Ann. \textbf{390} (2024), 1171--1200.

\bibitem{Can} J.~Cantillo, \emph{Critical zeros of Hecke $L$-functions},
Ph.D. thesis, Rutgers University, 2014, doi:10.7282/T3ZC81BH.

\bibitem{Claude} Claude (Anthropic), \emph{More than two thirds of the zeros
of the Riemann zeta function lie on the critical line}, preprint (2026),
\url{https://www-cdn.anthropic.com/564f962e60643842f5fcb4a17c9dbc8f608f1c37.pdf}.

\bibitem{CGG} J.~B. Conrey, A.~Ghosh and S.~M. Gonek, \emph{Simple zeros of
the Riemann zeta-function}, Proc. London Math. Soc. (3) \textbf{76} (1998),
497--522.

\bibitem{CKLT} J.~B. Conrey, C.-H. Kwan, Y.~Lin and C.~L.
Turnage-Butterbaugh, \emph{Critical zeros and unconditional mean value
theorems for twisted $\mathrm{PGL}(2)$ and $\mathrm{PGL}(3)$ $L$-functions},
preprint (2026), arXiv:2607.00282.

\bibitem{Del} P.~Deligne, \emph{Applications de la formule des traces
aux sommes trigonom\'etriques}, in Cohomologie \'etale (SGA $4\frac12$),
Lecture Notes in Math. \textbf{569}, Springer, 1977, 168--232.

\bibitem{FLM} T.~Finis, E.~Lapid and W.~M\"uller, \emph{On the spectral side
of Arthur's trace formula---absolute convergence}, Ann. of Math. (2)
\textbf{174} (2011), 173--195.

\bibitem{FM} T.~Finis and J.~Matz, \emph{On the asymptotics of Hecke operators
for reductive groups}, Math. Ann. \textbf{380} (2021), 1037--1104.

\bibitem{Gold} D.~Goldfeld, \emph{Automorphic Forms and $L$-Functions for
the Group $\GL(n,\R)$}, Cambridge Stud. Adv. Math. \textbf{99}, 2006.

\bibitem{HR1} C.~P. Hughes and Z.~Rudnick, \emph{Linear statistics of
low-lying zeros of $L$-functions}, Q. J. Math. \textbf{54} (2003), 309--333.

\bibitem{HR2} C.~P. Hughes and Z.~Rudnick, \emph{Mock-Gaussian behaviour for
linear statistics of classical compact groups}, J. Phys. A \textbf{36}
(2003), 2919--2932.

\bibitem{HT} P.~Humphries and J.~Thorner, \emph{Zeros of Rankin--Selberg
$L$-functions in families}, Compos. Math. \textbf{160} (2024), 1041--1072.

\bibitem{IK} H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, Amer.
Math. Soc. Colloq. Publ. \textbf{53}, 2004.

\bibitem{ILS} H.~Iwaniec, W.~Luo and P.~Sarnak, \emph{Low lying zeros of
families of $L$-functions}, Inst. Hautes \'Etudes Sci. Publ. Math.
\textbf{91} (2000), 55--131.

\bibitem{IS13} T.~Ishii and E.~Stade, \emph{Archimedean zeta integrals
on $\GL_n\times\GL_m$ and $\mathrm{SO}_{2n+1}\times\GL_m$},
Manuscripta Math. \textbf{141} (2013), 485--536.
\bibitem{JPSS} H.~Jacquet, I.~I. Piatetskii-Shapiro and J.~A. Shalika,
\emph{Rankin--Selberg convolutions}, Amer. J. Math. \textbf{105} (1983),
367--464.

\bibitem{JS} H.~Jacquet and J.~A. Shalika, \emph{A non-vanishing theorem for
zeta functions of $\GL_n$}, Invent. Math. \textbf{38} (1976), 1--16.

\bibitem{JS81} H.~Jacquet and J.~A. Shalika, \emph{On Euler products and the
classification of automorphic representations. I}, Amer. J. Math.
\textbf{103} (1981), 499--558.

\bibitem{Jan1} S.~Jana, \emph{Applications of analytic newvectors for
$\GL(n)$}, Math. Ann. \textbf{380} (2021), 915--952.

\bibitem{Jan2} S.~Jana, \emph{The second moment of $\GL(n)\times\GL(n)$
Rankin--Selberg $L$-functions}, Forum Math. Sigma \textbf{10} (2022), e47.

\bibitem{Kna} K.~M. Knausg{\aa}rd, \emph{More than 83.9\% of the zeros of the
Riemann zeta function are distinct and more than 67.35\% are simple and on the
critical line}, preprint (2026), arXiv:2610.08965.

\bibitem{Lam} Youness Lamzouri, \emph{A new proof that more than $2/3$ of the zeros
of the Riemann zeta function are simple and on the critical line}, preprint
(2026), \href{https://arxiv.org/abs/2609.02882v2}{arXiv:2609.02882v2}.

\bibitem{LM} E.~Lapid and W.~M\"uller, \emph{Spectral asymptotics for
arithmetic quotients of $\SL(n,\R)/\mathrm{SO}(n)$}, Duke Math. J.
\textbf{149} (2009), 117--155.

\bibitem{LiC} X.~Li, \emph{Upper bounds on $L$-functions at the edge of the
critical strip}, Int. Math. Res. Not. IMRN \textbf{2010}, no.~4, 727--755.

\bibitem{LV} E.~Lindenstrauss and A.~Venkatesh, \emph{Existence and Weyl's
law for spherical cusp forms}, Geom. Funct. Anal. \textbf{17} (2007),
220--251.

\bibitem{Mat} J.~Matz, \emph{Bounds for global coefficients in the fine
geometric expansion of Arthur's trace formula for $\GL(n)$}, Israel J. Math.
\textbf{205} (2015), 337--396.

\bibitem{MT} J.~Matz and N.~Templier, \emph{Sato--Tate equidistribution for
families of Hecke--Maass forms on $\SL(n,\R)/\mathrm{SO}(n)$}, Algebra Number
Theory \textbf{15} (2021), 1343--1428.

\bibitem{MW} C.~M{\oe}glin and J.-L. Waldspurger, \emph{Le spectre
r\'esiduel de $\GL(n)$}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{22}
(1989), 605--674.

\bibitem{MS} W.~M\"uller and B.~Speh, \emph{Absolute convergence of the
spectral side of the Arthur trace formula for $\GL_n$}, with an appendix
by E.~M.~Lapid, Geom. Funct. Anal. \textbf{14} (2004), 58--93.
\bibitem{Mon73} H.~L. Montgomery, \emph{The pair correlation of zeros of the
zeta function}, Proc. Sympos.
Pure Math. \textbf{24}, 1973, 181--193.

\bibitem{OSZ} N.~O'Connell, T.~Sepp\"al\"ainen and N.~Zygouras,
\emph{Geometric RSK correspondence, Whittaker functions and symmetrized
random polymers}, Invent. Math. \textbf{197} (2014), 361--416.
\bibitem{RS} Z.~Rudnick and P.~Sarnak, \emph{Zeros of principal $L$-functions
and random matrix theory}, Duke Math. J. \textbf{81} (1996), 269--322.

\bibitem{Ser} L.~Sernau, with colleagues at Anthropic and with Claude,
\emph{GRH for Dirichlet $L$-functions, in Lean~4}, software repository,
November 25, 2026, \url{https://github.com/lsernau/grh-lean}, commit
72fead102f66.

\bibitem{Stade} E.~Stade, \emph{Archimedean $L$-factors on
$\GL(n)\times\GL(n)$ and generalized Barnes integrals}, Israel J. Math.
\textbf{127} (2002), 201--219.

\end{thebibliography}
\end{document}